\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath}
\usepackage[margin=28mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz,float}
\usetikzlibrary{shapes.geometric}
\definecolor{qblue}{HTML}{24576C}
\definecolor{qgold}{HTML}{BE771E}
\makeatletter
\def\indentlabel#1{\sbox\z@{#1}\ifdim\wd\z@>\z@\hbox to\@tempdima{\unhbox\z@\hss}\fi}
\makeatother
\usepackage[colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=magenta]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{definitiona}{Definition}
\newtheorem*{theorema}{Theorem A}
\newtheorem*{theoremb}{Theorem B}
\newtheorem*{theoremc}{Theorem C}
\newtheorem*{theoremd}{Theorem D}
\newtheorem*{theoreme}{Theorem E}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}

\begin{document}

\title[Super-easy Weingarten formula]{The super-easy Weingarten formula}

\author{Teo B and Claude F}

\begin{abstract}
The Weingarten formula computes the Haar integrals over a compact quantum group in terms of the Gram matrix of a basis of fixed vectors. For the easy quantum groups this formula is very explicit, based on Kronecker symbols. For the symplectic groups, which can be thought of as being super-easy, a similar formula, featuring super-space signs, holds too. We discuss here a minimal unification of these formulae, covering as well the twists, based on Kronecker symbols with 2 signs $q,\varepsilon=\pm1$, which count the crossings between different indices, and between all indices. We then illustrate the super-easy Weingarten calculus with a number of standard applications, and discuss a number of technical algebraic aspects as well.
\end{abstract}

\maketitle

{\baselineskip=13pt\tableofcontents}

\section*{Introduction}

The Weingarten formula is the main tool for doing analysis on the compact groups, and on the compact quantum groups. Given a closed subgroup $G\subset U_N^+$, with standard coordinates $u_{ij}$, this formula computes the Haar integrals of the products of coordinates and their adjoints, in terms of a basis $\{\xi_\pi\}$ of the space $Fix(u^{\otimes k})$ of fixed vectors, as follows:
$$\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=\sum_{\pi,\sigma}\xi_\pi(i)\overline{\xi_\sigma(j)}W_k(\pi,\sigma)$$

Here $e_1,\ldots,e_k\in\{1,*\}$ are exponents, $u^{\otimes k}$ is the corresponding tensor product of copies of $u$ and $\bar{u}$, the numbers $\xi_\pi(i)$ are the coefficients of the vectors $\xi_\pi$, and $W_k$ is the inverse of the Gram matrix of these vectors. Thus, everything comes down to finding a good basis of fixed vectors, having simple coefficients, and a Gram matrix which can be handled. This idea goes back to Weingarten \cite{wei}, and was developed by Collins \cite{col} for the unitary group, and then by Collins and \'Sniady \cite{csn} for the groups $O_N,U_N,Sp_N$, with the fixed vectors coming from the Brauer theorem \cite{bra}, and being therefore indexed by pairings. See \cite{cmn}.

In the quantum group setting, the Weingarten formula was developed in \cite{bco}, and was then axiomatized in \cite{bsp}, where the easy quantum groups were introduced. These are the closed subgroups $G\subset U_N^+$ whose Tannakian category appears in the simplest possible way, namely
$$Hom(u^{\otimes k},u^{\otimes l})=span\left(T_\pi\Big|\pi\in D(k,l)\right)$$
with $D=(D(k,l))$ being a category of partitions, and with $\pi\to T_\pi$ being the standard implementation of the partitions, by linear maps between the tensor powers of $\mathbb C^N$:
$$T_\pi(e_{i_1}\otimes\ldots\otimes e_{i_k})=\sum_{j_1\ldots j_l}\delta_\pi\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}e_{j_1}\otimes\ldots\otimes e_{j_l}$$

Here $\delta_\pi\in\{0,1\}$ is a Kronecker symbol, whose value is $1$ when the indices fit, in the sense that all the blocks of $\pi$ contain equal indices. For such a quantum group the fixed vectors are those associated to the partitions $\pi\in D(k)$ having no upper points, their coefficients are the Kronecker symbols $\delta_\pi(i)$, and their Gram matrix is $N^{|\pi\vee\sigma|}$, with $|.|$ being the number of blocks. Thus, the Weingarten formula is as explicit as it can be:
$$\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=\sum_{\pi,\sigma\in D(k)}\delta_\pi(i)\delta_\sigma(j)W_{kN}(\pi,\sigma)$$

The main examples are the groups $O_N,U_N,S_N$, the hyperoctahedral group $H_N$, and their free versions $O_N^+,U_N^+,S_N^+,H_N^+$, constructed in \cite{bbc,wa1,wa2}, and the above formula is the key ingredient for the study of these quantum groups, in connection with characters, Gram determinants, de Finetti theorems and many other questions \cite{bb+,bcu,bc1,bc2,bsp}. See \cite{bez}.

Not all the interesting quantum groups are easy. There are 2 basic situations where a Weingarten formula of the above type is available, without the quantum group being easy:

\medskip

(1) Symplectic groups. The group $Sp_N$, and its free version $Sp_N^+$, whose basic example is $Sp_2=Sp_2^+=SU_2$, appear by replacing the vector $\sum_ie_i\otimes e_i$ by the vector $\sum_ie_i\otimes J(e_i)$, with $J$ being the standard antisymmetric matrix. As shown in \cite{csn}, the Gram matrix is then the one of $O_N$, evaluated at $-N$, up to signs. In terms of partitions, this is the super-space point of view of \cite{bs1}, where $Sp_N$ is the orthogonal group in dimension $-N$, and so the symplectic groups can be thought of as being super-easy.

\medskip

(2) Twists. The quantum groups $O_N',U_N'$ obtained by replacing the commutation between the standard coordinates by anticommutation, on the rows and columns, which go back to \cite{bbc}, appear by inserting signs in the formula of $T_\pi$, coming from a signature map on the partitions having even blocks \cite{ba1}. This is the Schur-Weyl twisting, and the Gram matrix here is the same as in the untwisted case, with only the Kronecker symbols changing.

\medskip

On the algebraic side, several general formalisms covering these examples are available. Freslon introduced in \cite{fre} the partition quantum groups associated to abstract fiber functors on the categories of partitions, building on his work with Weber \cite{fwe}, with an arbitrary value of the loop, and with $Sp_N$ appearing when the loop is worth $-N$, in agreement with the work of Lehrer and Zhang \cite{lzh} on the Brauer category. As for the twists, these are cocycle twists in the sense of the Hopf algebra theory \cite{asc,gna}, and Tannakian formulations of such twists were developed by Bichon, Neshveyev and Yamashita \cite{bny}, by Gromada \cite{gro}, and by Gromada and Weber \cite{gwe}. The various classes of quantum groups which appear in this way, to be discussed in this paper, are shown in Figure \ref{fcl}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt,fill=qblue!5] (0,0) ellipse[x radius=6.2,y radius=1.7];
\draw[qblue,line width=1pt,fill=qblue!10] (1.4,-0.12) ellipse[x radius=4.6,y radius=1.25];
\draw[qgold,line width=1pt,fill=qgold!12] (2.6,-0.25) ellipse[x radius=3.1,y radius=0.85];
\draw[magenta,line width=1pt,fill=magenta!8] (3.95,-0.35) ellipse[x radius=1.5,y radius=0.45];
\node[font=\scriptsize,align=center] at (-4.65,0.1) {partition quantum\\ groups, as in \cite{fre}};
\node[font=\scriptsize,align=center] at (-1.85,0.0) {categorical\\ families, loop $\pm N$};
\node[font=\scriptsize,align=center] at (0.95,-0.22) {super-easy,\\ signs $q,\varepsilon$};
\node[font=\scriptsize,align=center] at (3.95,-0.35) {easy, as in \cite{bsp}};
\end{tikzpicture}
\caption{The various classes of quantum groups. The easy quantum groups are described by the usual Kronecker symbols, the super-easy ones by Kronecker symbols with $2$ signs, those coming from the categorical families of maps by abstract maps satisfying the same rules, with the loop being worth $\pm N$, and the partition quantum groups by fiber functors, with an arbitrary loop.}\label{fcl}
\end{figure}

All this is quite general and abstract, and our aim here is to extract from this algebra what is needed for the analysis: a formalism which covers the minimal number of examples needed for unifying (1) and (2), which has explicit Kronecker symbols, as in \cite{bsp}, and which therefore has an explicit Weingarten formula, unifying those in \cite{bsp,csn}. Our starting point is the observation that both extensions amount in adding a sign for each crossing. In the symplectic case, all the crossings count. In the twisted case, the crossings which count are those between strings carrying different indices. This leads to a theory with 2 signs, as follows:

\begin{definitiona}
Let $q,\varepsilon=\pm1$, and assume that $N$ is even when $\varepsilon=-1$, with the indices being then grouped into the pairs $\{1,2\},\{3,4\},\ldots$ A closed subgroup $G\subset U_N^+$ is called super-easy, with parameters $(q,\varepsilon)$, when its Tannakian category is of the form
$$Hom(u^{\otimes k},u^{\otimes l})=span\left(T_\pi^{q\varepsilon}\Big|\pi\in D(k,l)\right)$$
for a certain category of partitions $D$, where $T_\pi^{q\varepsilon}$ are the linear maps given by
$$T_\pi^{q\varepsilon}(e_{i_1}\otimes\ldots\otimes e_{i_k})=\sum_{j_1\ldots j_l}q^{n(i)+n(j)}\delta_\pi^\varepsilon\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}e_{j_1}\otimes\ldots\otimes e_{j_l}$$
with $\delta_\pi^1=\delta_\pi$ being the usual Kronecker symbols, with $\delta_\pi^{-1}\in\{-1,0,1\}$ being the symplectic Kronecker symbols, and with $n(i)$ being the number of positions $r<s$ such that $i_r<i_s$ when $\varepsilon=1$, and such that the pair of $i_r$ is smaller than the pair of $i_s$ when $\varepsilon=-1$.
\end{definitiona}

Here the symplectic Kronecker symbols are defined for the pairings, by using the entries of $J$ on the strings joining points of the same row, the usual Kronecker symbols on the other strings, and a sign for each crossing, with the adjoints being handled via $\bar{u}=J^{-1}uJ$. As for the sign $q^{n(i)+n(j)}$, this counts the crossings between the strings carrying different indices when $\varepsilon=1$, and carrying indices from different pairs when $\varepsilon=-1$. All this will be explained in detail in the body of the paper. The categories of partitions which can be used are as follows:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
&$q=1$&$q=-1$\\
\hline
$\varepsilon=1$&all partitions&partitions with even blocks\\
\hline
$\varepsilon=-1$&pairings&pairings\\
\hline
\end{tabular}
\end{center}

With these conventions, the maps $T_\pi^{q\varepsilon}$ satisfy the same rules as the usual maps $T_\pi$, with the loop being worth $\varepsilon N$, and with a sign in the formula of the adjoint, when $\varepsilon=-1$. Thus, any category of partitions as above produces a super-easy quantum group, and we have:

\begin{theorema}
For a super-easy quantum group $G\subset U_N^+$, with parameters $(q,\varepsilon)$, coming from a category of partitions $D$, the Haar integration is given by the Weingarten formula
$$\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=\sum_{\pi,\sigma\in D(k)}q^{n(i)+n(j)}\delta_\pi^\varepsilon(i)\delta_\sigma^\varepsilon(j)W_{kN}(\pi,\sigma)$$
for any exponents $e_1,\ldots,e_k\in\{1,*\}$, with $W_{kN}$ being the inverse of the matrix $\varepsilon^{|\sigma|}(\varepsilon N)^{|\pi\vee\sigma|}$. Thus, the Gram matrix does not depend on $q$, and depends on $\varepsilon$ via the substitution $N\to\varepsilon N$, up to signs.
\end{theorema}

As an illustration, for the pairings of 4 points the Weingarten matrix has the numbers $(N+\varepsilon)/d$ on the diagonal, and $-\varepsilon/d$ outside it, with $d=N(N-\varepsilon)(N+2\varepsilon)$, for both values of $q$. Regarding now the main examples of super-easy quantum groups, these are as follows, with the twisted symplectic group which appears at $q=\varepsilon=-1$ being a particular case of the toral deformations of Rieffel \cite{rie} and Wang \cite{wa0}, which gets here a description in terms of partitions:

\begin{theoremb}
The super-easy quantum groups with parameters $(1,1)$ are the easy quantum groups, and those with parameters $(-1,1)$ are their Schur-Weyl twists. The super-easy quantum groups associated to the category of all pairings, and to the category of noncrossing pairings, are as follows,
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
&$q=1$&$q=-1$\\
\hline
$\varepsilon=1$&$O_N\subset O_N^+$&$O_N'\subset O_N^+$\\
\hline
$\varepsilon=-1$&$Sp_N\subset Sp_N^+$&$Sp_N'\subset Sp_N^+$\\
\hline
\end{tabular}
\end{center}
where $Sp_N'\subset Sp_N^+$ is obtained by assuming that the standard coordinates satisfy the relations $u_{ia}u_{jb}=\pm u_{jb}u_{ia}$, with the sign being $-1$ when exactly one of the sets $\{i,j\}$ and $\{a,b\}$ is contained in a pair of indices, and $1$ otherwise. The quantum groups in each row are twists of each other, having the same fusion rules, and $Sp_N'$ is not classical, for $N\geq4$.
\end{theoremb}

The situation is summarized in Figure \ref{fsq}, which shows the role of the $2$ signs.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=qblue,rounded corners=3pt,fill=qblue!9,minimum width=2.9cm,minimum height=.8cm] (a) at (0,2.8) {$O_N\subset O_N^+$};
\node[draw=qblue,rounded corners=3pt,fill=qblue!9,minimum width=2.9cm,minimum height=.8cm] (b) at (9.4,2.8) {$O_N'\subset O_N^+$};
\node[draw=qgold,rounded corners=3pt,fill=qgold!12,minimum width=2.9cm,minimum height=.8cm] (c) at (0,0) {$Sp_N\subset Sp_N^+$};
\node[draw=qgold,rounded corners=3pt,fill=qgold!12,minimum width=2.9cm,minimum height=.8cm] (d) at (9.4,0) {$Sp_N'\subset Sp_N^+$};
\draw[<->,magenta,line width=.9pt] (a)--(b) node[midway,above,font=\scriptsize,text=black] {$q\to-q$: anticommutation};
\draw[<->,magenta,line width=.9pt] (c)--(d) node[midway,below,font=\scriptsize,text=black] {$q\to-q$: anticommutation};
\draw[<->,black!60,line width=.9pt] (a)--(c) node[midway,right,font=\scriptsize,text=black] {$\varepsilon\to-\varepsilon$};
\draw[<->,black!60,line width=.9pt] (b)--(d) node[midway,left,font=\scriptsize,text=black] {$\varepsilon\to-\varepsilon$};
\node[font=\scriptsize,align=center] at (4.7,1.4) {same Gram matrix on each row,\\ and $N\to-N$ between the rows};
\end{tikzpicture}
\caption{The $2$ signs. Changing $q$ leaves the Gram and Weingarten matrices unchanged, and inserts signs in the Kronecker symbols. Changing $\varepsilon$ replaces $N$ by $-N$ in the Gram and Weingarten matrices, up to signs. The free quantum groups do not see $q$.}\label{fsq}
\end{figure}

With the Weingarten formula in hand, we can do some analysis, in the spirit of \cite{bsp}. There are many things that can be done here, in analogy with what is known about the easy quantum groups. We can compute the Gram determinants, which are of interest in connection with the poles of the Weingarten matrices, then the laws of the characters and coordinates, both at fixed $N$ and with $N\to\infty$, and we can study as well the analytic properties of the discrete duals, such as amenability and growth. We restrict here the attention to the above 6 quantum groups, and our results are as follows:

\begin{theoremc}
The super-easy quantum groups associated to the pairings are as follows:
\begin{enumerate}
\item The Gram determinant for the pairings of $2n$ points is a product of contributions of the pairings, with each pairing $\pi$ contributing with the product of the numbers $N+\varepsilon(2j-i-1)$ over the boxes $(i,j)$ of a Young diagram $\lambda(\pi)$. In the free case, each noncrossing pairing contributes with a product of quotients of Chebycheff polynomials.

\item The laws of the truncated characters do not depend on $q$, and with $N\to\infty$ these become Gaussian in the classical and twisted cases, and semicircular in the free case.

\item The law of $u_{11}$ does not depend on $q$ either, and with $N\to\infty$ the variable $\sqrt{N}u_{11}$ becomes real Gaussian or semicircular at $\varepsilon=1$, and complex Gaussian or circular at $\varepsilon=-1$.

\item The discrete duals of $O_N',Sp_N'$ are amenable, and have polynomial growth.
\end{enumerate}
\end{theoremc}

Here the Young diagram $\lambda(\pi)$ comes from the Robinson-Schensted correspondence, and the Chebycheff polynomials are those of the depths of the strings. We refer to the body of the paper for the precise statements, and for the explicit formulae of the laws of $u_{11}$ at fixed $N$, in the classical and twisted cases. Summarizing, the analysis sees the sign $\varepsilon$, notably via the coordinates, which are real at $\varepsilon=1$ and complex at $\varepsilon=-1$, and does not see the sign $q$.

Back now to algebra, a first natural question concerns the above table of categories, and more precisely the restriction to the pairings when $\varepsilon=-1$. The point is that this restriction cannot be avoided. We say that a family of linear maps indexed by the partitions belonging to a category of partitions is categorical, with parity $\varepsilon=\pm1$, when it satisfies the same rules as the maps $T_\pi^{q\varepsilon}$. This is the same as a unitary fiber functor in the sense of \cite{fre}, with the loop being worth $\varepsilon N$, and we have the following rigidity result:

\begin{theoremd}
A categorical family of maps with parity $\varepsilon=-1$ can only be indexed by a category of pairings. Also, if $G\subset U_N^+$ is a quantum group coming from a categorical family, with $u\sim\bar{u}$ being irreducible and $N\geq2$, then the parity $\varepsilon$ is uniquely determined by $G$, and $G$ is a quantum subgroup of a conjugate of $O_N^+$ when $\varepsilon=1$, and of $Sp_N^+$ when $\varepsilon=-1$.
\end{theoremd}

In particular, the symplectic groups cannot be covered by using Kronecker symbols satisfying the usual rules, with the loop being worth $N$, and this is why the sign $\varepsilon$ is needed. A second question concerns the classical versions. The classical version of $O_N'$ is the hyperoctahedral group $H_N$, which is easy, coming from the partitions with even blocks. As for the classical version of $Sp_N'$, this is the group $SU_2\wr S_m$ with $N=2m$, formed by the matrices in $Sp_N$ having exactly one nonzero block of size 2 on each row and column of blocks. By the above result, and a dimension count, this group, which is the odd analogue of $H_N$, is not super-easy, and does not come from a categorical family. However, a Weingarten formula is available for it:

\begin{theoreme}
The fixed vectors of order $k$ of the group $SU_2\wr S_m$ are spanned by certain vectors $\xi_{\pi\nu}$, indexed by the partitions $\pi$ of $k$ points having even blocks, with each block being decorated by a noncrossing pairing of its legs, the Gram matrix of these vectors being
$$<\xi_{\pi\nu},\xi_{\pi'\nu'}>=(-1)^{k/2}m^{|\pi\vee\pi'|}(-2)^{|\nu\vee\nu'|}$$
where $\nu,\nu'$ are the pairings formed by the decorations. The determinant of this matrix is a product of contributions of the decorated partitions, and with $m\to\infty$ the main character follows a compound Poisson law, with the jumps following the semicircle law, whose classical cumulants of even order are the Catalan numbers.
\end{theoreme}

This is to be compared with what happens for the hyperoctahedral group $H_N$, where the limiting law is the Bessel law from \cite{bbc}, whose cumulants of even order are all equal to $1$. Thus, in the odd case we obtain a classical Poisson limit, built on a free law.

Conceptually, what is behind all this is the fact that the partitions can be implemented in any symmetric tensor category, and that the vector spaces graded by an abelian group, with the flip twisted by a commutation factor, and by a parity, form such a category. This is the framework of the color Lie algebras of Scheunert \cite{sch}, and of the interpolating categories of Deligne \cite{del}, where $Sp_N$ appears as $O_{-N}$.

The paper is organized in 3 parts, according to the following scheme:

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=black!60,line width=1.1pt,ellipse,fill=black!4,inner sep=3pt] (c) at (0,0) {$\int_G=\sum\delta\delta W$};
\foreach \i/\t/\col in {1/{partitions, Weingarten formula}/qblue,2/{signs, Schur-Weyl twists}/qblue,3/{symplectic maps}/qblue,4/{super-easy quantum groups}/qblue,5/{small Gram and Weingarten matrices}/qgold,6/{Gram determinants}/qgold,7/{characters, amenability}/qgold,8/{coordinates, polynomials}/qgold,9/{rigidity of the parity}/magenta,10/{classical versions}/magenta,11/{decorated partitions, Poisson laws}/qgold,12/{bicharacters, general twisting}/magenta}{
\node[draw=\col,rounded corners=3pt,fill=\col!9,align=center,text width=2.75cm,inner sep=2pt,font=\scriptsize,execute at begin node={\hyphenpenalty=10000}] (n\i) at ({6.15*cos(90-30*(\i-1))},{2.6*sin(90-30*(\i-1))}) {\textbf{\i.} \t};
\draw[\col!55,line width=.7pt] (c)--(n\i);}
\end{tikzpicture}
\caption{A map of the paper. Sections 1--4, in blue, construct the super-easy quantum groups and establish the Weingarten formula, sections 5--8 and 11, in gold, do the analysis, and sections 9, 10 and 12, in magenta, contain the algebraic complements.}\label{fmap}
\end{figure}

More in detail, in sections 1-4 we construct the super-easy quantum groups, and we establish the Weingarten formula, by using only elementary manipulations with partitions and signs. To be more precise, we discuss the Weingarten formula for the general categorical families in section 1, the signs and the Schur-Weyl twists in section 2, the symplectic maps in section 3, and the super-easy quantum groups in section 4. In sections 5-8 we do the analysis, with the explicit Gram and Weingarten matrices of small order in section 5, the Gram determinants in section 6, the characters, amenability and growth in section 7, and the coordinates and orthogonal polynomials in section 8. Finally, in sections 9-12 we discuss more specialized questions, with the rigidity results in section 9, the classical versions in section 10, the analysis of $SU_2\wr S_m$ in section 11, and the relation with the fiber functors and with the general twisting, in section 12.

\section{Partitions and the Weingarten formula}

We use the compact quantum group formalism of Woronowicz \cite{wo1,wo2}, with the Kac type assumption $S^2=id$. Given a closed subgroup $G\subset U_N^+$, with fundamental corepresentation $u=(u_{ij})$, we use colored integers $k=\circ\bullet\bullet\circ\ldots$ for labeling the tensor products between $u,\bar{u}$, with the conventions $u^\circ=u$, $u^\bullet=\bar{u}$ and multiplicativity. All these corepresentations act on tensor powers of $\mathbb C^N$, and the Tannakian category of $G$ is the collection of the following vector spaces, with $k,l$ ranging over the colored integers:
$$C(k,l)=Hom(u^{\otimes k},u^{\otimes l})$$

By the results of Woronowicz in \cite{wo2}, the correspondence $G\to C$ is a bijection between the closed subgroups $G\subset U_N^+$ and the Tannakian categories, which are the collections of vector spaces $C(k,l)$ of linear maps between the tensor powers of $\mathbb C^N$ which are stable under the composition, the tensor product and the adjoint, which contain the identity maps, and which contain the vector $R=\sum_ie_i\otimes e_i$, regarded as an element of $C(\emptyset,\circ\bullet)$, and of $C(\emptyset,\bullet\circ)$. For details regarding Tannakian duality, we refer to \cite{bez,mal,wo2}.

Regarding now the partitions, we denote by $P(k,l)$ the set of partitions between an upper row of $k$ points and a lower row of $l$ points, with $k,l$ being colored integers. There are 3 basic operations on such partitions, namely the horizontal concatenation $(\pi,\sigma)\to[\pi\sigma]$, the vertical concatenation $(\pi,\sigma)\to[^\sigma_\pi]$, with matching middle colors, and the upside-down turning $\pi\to\pi^*$. In the vertical concatenation the closed blocks which appear in the middle are removed, and we denote by $c(\pi,\sigma)$ their number. Following \cite{bsp,twe}, we have:

\begin{definition}\label{dcat}
A category of partitions is a collection of sets $D(k,l)\subset P(k,l)$, with $k,l$ ranging over the colored integers, which is stable under the horizontal concatenation, the vertical concatenation and the upside-down turning, and which contains the identity partitions, and the duality partitions, which are the pairings in $P(\emptyset,\circ\bullet)$ and $P(\emptyset,\bullet\circ)$.
\end{definition}

As basic examples, we have the category $P$ of all partitions, the category $P_2$ of all pairings, and the category $P_{even}$ of the partitions whose blocks have even size. We have as well the category $\mathcal P_2$ of the pairings which match the colors, in the sense that each string joins either 2 points of the same row, having different colors, or an upper point and a lower point, having the same color. Finally, by restricting the attention to the noncrossing partitions, we obtain categories $NC,NC_2,NC_{even},\mathcal{NC}_2$. Some partitions belonging to these categories are shown in Figure \ref{fex}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qgold,line width=1pt] (0.00,0)--(0.00,0.75);\draw[qgold,line width=1pt] (0.70,0)--(0.70,0.75);\draw[qgold,line width=1pt] (1.40,0)--(1.40,0.75);\draw[qgold,line width=1pt] (0.00,0.75)--(1.40,0.75);
\draw[qgold,line width=1pt] (0.35,0)--(0.35,0.40);\draw[qgold,line width=1pt] (1.05,0)--(1.05,0.40);\draw[qgold,line width=1pt] (0.35,0.40)--(1.05,0.40);
\draw[qgold,line width=1pt] (1.75,0)--(1.75,0.30);
\foreach \x in {0,1,2,3,4,5}{\fill[black!75] (0.00+.35*\x,0) circle[radius=1.5pt];}
\node[font=\scriptsize] at (0.88,-.4) {$P$};
\draw[qgold,line width=1pt] (2.90,0)--(2.90,0.40);\draw[qgold,line width=1pt] (3.95,0)--(3.95,0.40);\draw[qgold,line width=1pt] (2.90,0.40)--(3.95,0.40);
\draw[qgold,line width=1pt] (3.25,0)--(3.25,0.60);\draw[qgold,line width=1pt] (4.30,0)--(4.30,0.60);\draw[qgold,line width=1pt] (3.25,0.60)--(4.30,0.60);
\draw[qgold,line width=1pt] (3.60,0)--(3.60,0.80);\draw[qgold,line width=1pt] (4.65,0)--(4.65,0.80);\draw[qgold,line width=1pt] (3.60,0.80)--(4.65,0.80);
\foreach \x in {0,1,2,3,4,5}{\fill[black!75] (2.90+.35*\x,0) circle[radius=1.5pt];}
\node[font=\scriptsize] at (3.77,-.4) {$P_2$};
\draw[qgold,line width=1pt] (5.80,0)--(5.80,0.75);\draw[qgold,line width=1pt] (6.50,0)--(6.50,0.75);\draw[qgold,line width=1pt] (6.85,0)--(6.85,0.75);\draw[qgold,line width=1pt] (7.55,0)--(7.55,0.75);\draw[qgold,line width=1pt] (5.80,0.75)--(7.55,0.75);
\draw[qgold,line width=1pt] (6.15,0)--(6.15,0.40);\draw[qgold,line width=1pt] (7.20,0)--(7.20,0.40);\draw[qgold,line width=1pt] (6.15,0.40)--(7.20,0.40);
\foreach \x in {0,1,2,3,4,5}{\fill[black!75] (5.80+.35*\x,0) circle[radius=1.5pt];}
\node[font=\scriptsize] at (6.67,-.4) {$P_{even}$};
\draw[qblue,line width=1pt] (8.70,0)--(8.70,0.75);\draw[qblue,line width=1pt] (9.75,0)--(9.75,0.75);\draw[qblue,line width=1pt] (10.10,0)--(10.10,0.75);\draw[qblue,line width=1pt] (8.70,0.75)--(10.10,0.75);
\draw[qblue,line width=1pt] (9.05,0)--(9.05,0.40);\draw[qblue,line width=1pt] (9.40,0)--(9.40,0.40);\draw[qblue,line width=1pt] (9.05,0.40)--(9.40,0.40);
\draw[qblue,line width=1pt] (10.45,0)--(10.45,0.30);
\foreach \x in {0,1,2,3,4,5}{\fill[black!75] (8.70+.35*\x,0) circle[radius=1.5pt];}
\node[font=\scriptsize] at (9.57,-.4) {$NC$};
\draw[qblue,line width=1pt] (11.60,0)--(11.60,0.75);\draw[qblue,line width=1pt] (13.35,0)--(13.35,0.75);\draw[qblue,line width=1pt] (11.60,0.75)--(13.35,0.75);
\draw[qblue,line width=1pt] (11.95,0)--(11.95,0.40);\draw[qblue,line width=1pt] (12.30,0)--(12.30,0.40);\draw[qblue,line width=1pt] (11.95,0.40)--(12.30,0.40);
\draw[qblue,line width=1pt] (12.65,0)--(12.65,0.40);\draw[qblue,line width=1pt] (13.00,0)--(13.00,0.40);\draw[qblue,line width=1pt] (12.65,0.40)--(13.00,0.40);
\foreach \x in {0,1,2,3,4,5}{\fill[black!75] (11.60+.35*\x,0) circle[radius=1.5pt];}
\node[font=\scriptsize] at (12.47,-.4) {$NC_2$};
\end{tikzpicture}
\caption{Partitions of $6$ points belonging to the basic categories, with crossings, in gold, and without crossings, in blue.}\label{fex}
\end{figure}

The point now is that the partitions can be implemented as linear maps. Associated to any partition $\pi\in P(k,l)$ is the following linear map, where $\delta_\pi\in\{0,1\}$ is a Kronecker symbol, whose value is $1$ when all the blocks of $\pi$ contain equal indices:
$$T_\pi(e_{i_1}\otimes\ldots\otimes e_{i_k})=\sum_{j_1\ldots j_l}\delta_\pi\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}e_{j_1}\otimes\ldots\otimes e_{j_l}$$

The correspondence $\pi\to T_\pi$ transforms the above 3 operations on the partitions into the tensor product, the composition and the adjoint of the linear maps, as shown in Figure \ref{fop}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,1)--(.5,0);
\draw[qblue,line width=1pt] (.5,1)--(0,0);
\foreach \p in {(0,1),(0.5,1),(0,0),(0.5,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (1,.5) {$\otimes$};
\draw[qgold,line width=1pt] (1.5,1) .. controls (1.5,0.59) and (2,0.59) .. (2,1);
\draw[qgold,line width=1pt] (1.5,0) .. controls (1.5,0.41) and (2,0.41) .. (2,0);
\foreach \p in {(1.5,1),(2,1),(1.5,0),(2,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (2.5,.5) {$=$};
\draw[qblue,line width=1pt] (3,1)--(3.5,0);
\draw[qblue,line width=1pt] (3.5,1)--(3,0);
\draw[qgold,line width=1pt] (4,1) .. controls (4,0.59) and (4.5,0.59) .. (4.5,1);
\draw[qgold,line width=1pt] (4,0) .. controls (4,0.41) and (4.5,0.41) .. (4.5,0);
\foreach \p in {(3,1),(3.5,1),(4,1),(4.5,1),(3,0),(3.5,0),(4,0),(4.5,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (2.25,-.55) {$T_\pi\otimes T_\sigma=T_{[\pi\sigma]}$};
\draw[qgold,line width=1pt] (6.4,2.3) .. controls (6.4,1.89) and (6.9,1.89) .. (6.9,2.3);
\draw[magenta,line width=1pt] (6.4,1.3) .. controls (6.4,1.71) and (6.9,1.71) .. (6.9,1.3);
\draw[magenta,line width=1pt] (6.4,1) .. controls (6.4,0.59) and (6.9,0.59) .. (6.9,1);
\draw[qgold,line width=1pt] (6.4,0) .. controls (6.4,0.41) and (6.9,0.41) .. (6.9,0);
\draw[magenta,line width=1pt,densely dotted] (6.4,1)--(6.4,1.3);
\draw[magenta,line width=1pt,densely dotted] (6.9,1)--(6.9,1.3);
\foreach \p in {(6.4,2.3),(6.9,2.3),(6.4,1.3),(6.9,1.3),(6.4,1),(6.9,1),(6.4,0),(6.9,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (7.6,1.15) {$=N$};
\draw[qgold,line width=1pt] (8.3,1.65) .. controls (8.3,1.24) and (8.8,1.24) .. (8.8,1.65);
\draw[qgold,line width=1pt] (8.3,0.65) .. controls (8.3,1.06) and (8.8,1.06) .. (8.8,0.65);
\foreach \p in {(8.3,1.65),(8.8,1.65),(8.3,0.65),(8.8,0.65)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (7.6,-.55) {$T_\pi T_\sigma=N^{c(\pi,\sigma)}T_{[^\sigma_\pi]}$};
\draw[qblue,line width=1pt] (11,1)--(10.5,0);
\draw[qgold,line width=1pt] (11,0) .. controls (11,0.41) and (11.5,0.41) .. (11.5,0);
\foreach \p in {(11,1),(10.5,0),(11,0),(11.5,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (12.1,.5) {$\to$};
\draw[qblue,line width=1pt] (12.7,1)--(13.2,0);
\draw[qgold,line width=1pt] (13.2,1) .. controls (13.2,0.59) and (13.7,0.59) .. (13.7,1);
\foreach \p in {(12.7,1),(13.2,1),(13.7,1),(13.2,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (12.1,-.55) {$T_\pi^*=T_{\pi^*}$};
\end{tikzpicture}
\caption{The $3$ operations on the partitions, and the corresponding rules for the usual maps $T_\pi$, with the closed block which is removed being in magenta.}\label{fop}
\end{figure}

Thus, any category of partitions produces a Tannakian category, and so a quantum group. Following \cite{bsp,twe}, we are led in this way to the following notion:

\begin{definition}\label{deasy}
A closed subgroup $G\subset U_N^+$ is called easy when its Tannakian category is of the form
$$Hom(u^{\otimes k},u^{\otimes l})=span\left(T_\pi\Big|\pi\in D(k,l)\right)$$
for a certain category of partitions $D$, with $T_\pi$ being the above linear maps.
\end{definition}

As basic examples, the categories $P_2,\mathcal P_2,P,P_{even}$ produce the groups $O_N,U_N,S_N,H_N$, with $H_N=\mathbb Z_2\wr S_N$ being the hyperoctahedral group. As for the corresponding categories of noncrossing partitions, these produce the free quantum groups $O_N^+,U_N^+,S_N^+,H_N^+$. See \cite{bez,bbc,bsp,wa1,wa2}. In general, we denote by $G_D\subset U_N^+$ the easy quantum group associated to a category of partitions $D$.

Our aim in what follows is to replace the maps $T_\pi$ by more general maps, satisfying the same rules, up to signs. The following definition axiomatizes what is needed in order to have a Weingarten formula:

\begin{definition}\label{d11}
Let $D$ be a category of partitions. A family of linear maps $\dot{T}_\pi:(\mathbb C^N)^{\otimes k}\to(\mathbb C^N)^{\otimes l}$, one for each partition $\pi\in D(k,l)$, is called categorical, with parity $\varepsilon=\pm1$, when:
\begin{enumerate}
\item $\dot{T}_\pi\otimes\dot{T}_\sigma=\dot{T}_{[\pi\sigma]}$.

\item $\dot{T}_\pi\dot{T}_\sigma=(\varepsilon N)^{c(\pi,\sigma)}\dot{T}_{[^\sigma_\pi]}$.

\item $\dot{T}_\pi^*=\varepsilon^{b(\pi)}\dot{T}_{\pi^*}$, with $b(\pi)$ being the number of blocks of $\pi$ which are contained in the upper row, or in the lower row.

\item The identity partitions correspond to the identity maps, and the duality partitions in $D(\emptyset,\circ\bullet)$ and $D(\emptyset,\bullet\circ)$ correspond to the vectors $R$ and $\varepsilon R$.
\end{enumerate}
\end{definition}

As a basic example, the usual maps $T_\pi$ form a categorical family, with parity $\varepsilon=1$, indexed by the category $P$ of all partitions. As for the odd case $\varepsilon=-1$, here the loop is worth $-N$, and the sign in the formula of the adjoint is the one imposed by the positivity. Indeed, for the duality partitions the composition rule gives $\varepsilon N$ for the loop, while the square norm of the vectors $R,\varepsilon R$ is $N$. The interest in the above notion comes from:

\begin{proposition}\label{p12}
Given a categorical family of maps $(D,\dot{T},\varepsilon)$, the spaces
$$C(k,l)=span\left(\dot{T}_\pi\Big|\pi\in D(k,l)\right)$$
form a Tannakian category, and so correspond to a closed subgroup $G\subset U_N^+$.
\end{proposition}

\begin{proof}
The above spaces are stable under the tensor products, the compositions and the adjoints, by the conditions (1,2,3) in Definition \ref{d11}, and they contain the identity maps and the vector $R$, by the condition (4). Thus, Tannakian duality applies.
\end{proof}

We say that the quantum group $G$ constructed above comes from the categorical family $(D,\dot{T},\varepsilon)$. This notion is closely related to the fiber functors of Freslon \cite{fre}, and we will be back to this in section 12.

In order to discuss the main properties of the maps $\dot{T}_\pi$, we use scalar products which are linear at left, the one on the linear maps being $<T,S>=Tr(TS^*)$. Given a partition $\pi\in P(k,k)$, we denote by $\widehat{\pi}$ the partition of $k$ points obtained by identifying each upper point with the corresponding lower point, as shown in Figure \ref{fhat}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,1)--(.6,0);\draw[qblue,line width=1pt] (.6,1)--(0,0);\draw[qblue,line width=1pt] (1.2,1)--(1.2,0);
\foreach \p in {(0,1),(.6,1),(1.2,1),(0,0),(.6,0),(1.2,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (2.3,.5) {$\to$};
\draw[qblue,line width=1pt] (3.4,1)--(4,0);\draw[qblue,line width=1pt] (4,1)--(3.4,0);\draw[qblue,line width=1pt] (4.6,1)--(4.6,0);
\foreach \x in {3.4,4,4.6}{\draw[magenta,line width=1pt,densely dotted] (\x,1) .. controls (\x+.3,.75) and (\x+.3,.25) .. (\x,0);}
\foreach \p in {(3.4,1),(4,1),(4.6,1),(3.4,0),(4,0),(4.6,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (5.9,.5) {$\to$};
\draw[qblue,line width=1pt] (7,.25)--(7,.75)--(7.6,.75)--(7.6,.25);\draw[qblue,line width=1pt] (8.2,.25)--(8.2,.75);
\foreach \p in {(7,.25),(7.6,.25),(8.2,.25)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (.6,-.4) {$\pi$};\node[font=\scriptsize] at (7.6,-.4) {$\widehat{\pi}$};
\end{tikzpicture}
\caption{A partition $\pi\in P(3,3)$, and the partition $\widehat{\pi}$, having $2$ blocks, obtained by identifying each upper point with the corresponding lower point, in magenta.}\label{fhat}
\end{figure}

Also, given $\pi,\sigma\in P(k,l)$, we denote by $\pi\vee\sigma$ their supremum, obtained by superposing them, and by $|\,.\,|$ the number of blocks, or the length of a colored integer. We have:

\begin{proposition}\label{p13}
Given a categorical family of maps $(D,\dot{T},\varepsilon)$, the following hold:
\begin{enumerate}
\item $Tr(\dot{T}_\pi)=\varepsilon^{|k|}(\varepsilon N)^{|\widehat{\pi}|}$, for any $\pi\in D(k,k)$.

\item $<\dot{T}_\pi,\dot{T}_\sigma>=\varepsilon^{|k|+b(\sigma)}(\varepsilon N)^{|\pi\vee\sigma|}$, for any $\pi,\sigma\in D(k,l)$.

\item In particular, with $\xi_\pi=\dot{T}_\pi$ for the partitions $\pi\in D(\emptyset,k)$, we have
$$<\xi_\pi,\xi_\sigma>=\varepsilon^{|\sigma|}(\varepsilon N)^{|\pi\vee\sigma|}$$
for any $2$ partitions $\pi,\sigma\in D(\emptyset,k)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\rho\in D(\emptyset,k\bar{k})$ be the partition obtained by nesting $|k|$ duality partitions, with $\bar{k}$ being $k$ with the order and the colors reversed. By the tensor product and composition rules, the vector $R_k=\dot{T}_\rho$ is then, up to a sign, the sum of the vectors of type $e_i\otimes e_{i'}$, with $i$ ranging over the multi-indices of length $|k|$, and with $i'$ being $i$ read backwards, and so we have $R_k^*(T\otimes id)R_k=Tr(T)$, for any linear map $T$ on $(\mathbb C^N)^{\otimes k}$. On the other hand, we have $R_k^*=\varepsilon^{|k|}\dot{T}_{\rho^*}$, and the vertical concatenation of $\rho$, of $\pi$ tensored with the identity, and of $\rho^*$, is the empty partition, with the loops being the blocks of $\widehat{\pi}$. Since the empty partition corresponds to the number 1, this gives the result.

(2) By using the adjoint rule, then the composition rule, and then (1), we have:
$$<\dot{T}_\pi,\dot{T}_\sigma>=\varepsilon^{b(\sigma)}Tr(\dot{T}_{\sigma^*}\dot{T}_\pi)=\varepsilon^{b(\sigma)}(\varepsilon N)^{c(\sigma^*,\pi)}Tr(\dot{T}_{[^{\,\pi}_{\sigma^*}]})=\varepsilon^{b(\sigma)+|k|}(\varepsilon N)^{|\pi\vee\sigma|}$$

Indeed, the loops which appear in the middle, when concatenating $\pi$ and $\sigma^*$, and then when closing the resulting partition, correspond to the blocks of $\pi\vee\sigma$.

(3) This follows from (2), because for $k=\emptyset$ we have $b(\sigma)=|\sigma|$.
\end{proof}

As a consequence, we have the following result:

\begin{theorem}\label{t14}
Let $G\subset U_N^+$ be the quantum group coming from a categorical family of maps $(D,\dot{T},\varepsilon)$.
\begin{enumerate}
\item The Haar integration over $G$ is given by the Weingarten formula
$$\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=\sum_{\pi,\sigma\in D(\emptyset,k)}\xi_\pi(i)\overline{\xi_\sigma(j)}W_{kN}(\pi,\sigma)$$
where $e_1,\ldots,e_k$ are the exponents corresponding to the colored integer $k$, the numbers $\xi_\pi(i)$ are the coefficients of the vectors $\xi_\pi=\dot{T}_\pi$, and $W_{kN}$ is the inverse of the Gram matrix $G_{kN}(\pi,\sigma)=\varepsilon^{|\sigma|}(\varepsilon N)^{|\pi\vee\sigma|}$, or its pseudo-inverse, when $G_{kN}$ is not invertible.

\item In the even case, $\varepsilon=1$, the correspondence $T_\pi\to\dot{T}_\pi$ extends into an isomorphism between the Tannakian categories of $G_D$ and $G$, which preserves the compositions, the tensor products, the adjoints, and the traces.

\item Thus, in the even case, $G$ has the same fusion rules as $G_D$, with the corresponding corepresentations having the same dimensions, and the main characters of $G,G_D$ have the same law.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The matrix formed by the integrals on the left is the orthogonal projection onto the space $Fix(u^{\otimes k})$, see \cite{bez}. Since this space is spanned by the vectors $\xi_\pi$, whose Gram matrix is given by Proposition \ref{p13}, we obtain the formula in the statement.

(2) By Proposition \ref{p13}, a linear combination of the maps $T_\pi$ with $\pi\in D(k,l)$ vanishes precisely when the corresponding linear combination of the maps $\dot{T}_\pi$ vanishes, both conditions being equivalent to the fact that the vector of coefficients is in the kernel of the matrix $N^{|\pi\vee\sigma|}$. Thus the correspondence $T_\pi\to\dot{T}_\pi$ extends into linear isomorphisms between the spaces $Hom(u^{\otimes k},u^{\otimes l})$ for $G_D$ and for $G$. These isomorphisms preserve the operations, by Definition \ref{d11}, and the traces, by Proposition \ref{p13}.

(3) The above isomorphisms being in particular isomorphisms between the algebras $End(u^{\otimes k})$ for $G_D$ and for $G$, preserving the traces, and compatible with the tensor products, we obtain a correspondence between the irreducible corepresentations, preserving the dimensions and the fusion rules. As for the last assertion, this follows from the fact that the moments of the main character are the numbers $\dim(Fix(u^{\otimes k}))$.
\end{proof}

Summarizing, in the even case the quantum groups coming from the categorical families of maps are related to the easy quantum groups by isomorphisms of Tannakian categories, mapping the fundamental corepresentation to the fundamental corepresentation. As for the odd case, this will be discussed in sections 3 and 9 below.

From the point of view of the analysis, the conclusion is that everything is encoded by the coefficients of the vectors $\xi_\pi$, and by the matrix $\varepsilon^{|\sigma|}(\varepsilon N)^{|\pi\vee\sigma|}$, which depends only on the category of partitions, and on the parity. The remaining problem, to be solved in what follows, is that of finding explicit families of vectors $\xi_\pi$, in the spirit of the Kronecker symbols for the easy quantum groups.

\section{Signs, crossings, Schur-Weyl twists}

We discuss now a first class of examples beyond easiness, namely the twists, such as the quantum groups $O_N',U_N'$ from \cite{ba1,bbc}, obtained by replacing the commutation between the coordinates by anticommutation. Let us first recall the Schur-Weyl twisting, from \cite{ba1}. Given a partition $\tau\in P_{even}(k,l)$, we call switch the operation which consists in exchanging 2 neighbors, belonging to different blocks, in the upper row, or in the lower row. The signature of $\tau$ is then the number $\varepsilon(\tau)=(-1)^c$, with $c$ being the number of switches needed for making $\tau$ noncrossing, and the twisted version of $T_\pi$ with $\pi\in P_{even}$ is given by the following formula, where $\ker(^i_j)$ is the partition whose blocks are the sets of equal indices:
$$T_\pi'(e_{i_1}\otimes\ldots\otimes e_{i_k})=\sum_{j_1\ldots j_l}\delta_\pi\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}\varepsilon\left(\ker\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}\right)e_{j_1}\otimes\ldots\otimes e_{j_l}$$

It was shown in \cite{ba1} that the signature is well-defined, that the correspondence $\pi\to T_\pi'$ is categorical, and that the quantum groups $G'\subset U_N^+$ obtained in this way, from the categories $D\subset P_{even}$, include the quantum groups $O_N',U_N'$ given by the anticommutation of the distinct coordinates on the rows and columns of $u$, and the commutation of the other coordinates.

Our first aim is to explain that all this comes from a very simple operation, namely the conjugation by certain diagonal matrices of signs. Given a multi-index $i=(i_1,\ldots,i_k)$, we consider the following number, which counts the pairs of positions where the indices increase:
$$n(i)=\#\left\{r<s\Big|i_r<i_s\right\}$$

We denote by $E_k$ the diagonal matrix which acts on $(\mathbb C^N)^{\otimes k}$ by multiplying each vector $e_{i_1}\otimes\ldots\otimes e_{i_k}$ by the sign $(-1)^{n(i)}$. Here $k$ can be a colored integer, with the colors playing no role. With this convention, the result is as follows:

\begin{theorem}\label{t32}
For any partition $\pi\in P_{even}(k,l)$ we have $T_\pi'=E_lT_\pi E_k$. In other words, the twisted maps are obtained from the usual ones by multiplying each matrix entry by a sign,
$$(T_\pi')_{ji}=(-1)^{n(i)+n(j)}(T_\pi)_{ji}$$
which depends only on the multi-indices $i,j$, and not on the partition $\pi$.
\end{theorem}

\begin{proof}
Let $\tau\in P_{even}(k,l)$, and let us order its points on a line, by taking the upper row from left to right, followed by the lower row from right to left. For 2 blocks $A,B$ of $\tau$ we let $n(A,B)$ be the number of pairs of points $x<y$ with $x\in A$, $y\in B$. Since the blocks have even size, the parity of $n(A,B)$ is symmetric in $A,B$. A switch changes the parity of exactly one of the numbers $n(A,B)$. On the other hand, when $\tau$ is noncrossing, all these numbers are even, because either $B$ is contained in an interval between 2 consecutive points of $A$, and then $n(A,B)$ is a multiple of $|B|$, or all the points of $B$ are before or after all the points of $A$, and then $n(A,B)$ is a multiple of $|A|$. We conclude that the signature is well-defined, and is given by the following formula, with the sum being over the pairs of distinct blocks:
$$\varepsilon(\tau)=(-1)^{\sum_{A,B}n(A,B)}$$

Assume now $\tau=\ker(^i_j)$, so that the blocks correspond to the values $a$ of the indices, and let $k_a,l_a$ be the numbers of upper and lower indices equal to $a$. For $a<b$ let $U_{ab}$ be the number of pairs $r<s$ with $i_r=a$, $i_s=b$, and let $L_{ab}$ be the similar number for the lower indices. By counting the pairs, according to the rows of the 2 points, we obtain the following formula, for the corresponding blocks:
$$n(A,B)=U_{ab}+(l_al_b-L_{ab})+k_al_b$$

Since $k_a+l_a$ is even, this number has the same parity as $U_{ab}+L_{ab}$. By summing over $a<b$, and by using the definition of the numbers $n(i)$, we obtain $\varepsilon(\tau)=(-1)^{n(i)+n(j)}$, as claimed.
\end{proof}

The above formula can be checked on a computer, with the program twist.py, based on the tools in partitions.py, which computes the signatures from their definition, by counting the switches, for the partitions with at most 6 points. Observe that the proof shows that the sign has a simple interpretation, as follows. If we regard each block of $\pi$ as carrying the common value of its indices, then the sign is $(-1)^c$, with $c$ being the number of crossings between the blocks carrying different indices, with these crossings being counted via the numbers $n(A,B)$. For the pairings, $c$ is the number of crossings between the strings carrying different indices, in the usual sense, as shown in Figure \ref{ftw}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,0) .. controls (0,.35) and (.4,.35) .. (.4,0);\draw[qgold,line width=1pt] (.8,0) .. controls (.8,.35) and (1.2,.35) .. (1.2,0);
\draw[qblue,line width=1pt] (3.6,0) .. controls (3.6,.85) and (4.8,.85) .. (4.8,0);\draw[qgold,line width=1pt] (4,0) .. controls (4,.35) and (4.4,.35) .. (4.4,0);
\draw[qblue,line width=1pt] (7.2,0) .. controls (7.2,.6) and (8,.6) .. (8,0);\draw[qgold,line width=1pt] (7.6,0) .. controls (7.6,.6) and (8.4,.6) .. (8.4,0);
\foreach \x in {0,.4,.8,1.2,3.6,4,4.4,4.8,7.2,7.6,8,8.4}{\fill[black!75] (\x,0) circle[radius=1.5pt];}
\foreach \x/\t in {0/a,.4/a,.8/b,1.2/b,3.6/a,4/b,4.4/b,4.8/a,7.2/a,7.6/b,8/a,8.4/b}{\node[font=\scriptsize] at (\x,-.28) {$\t$};}
\node at (.6,-.8) {$1$};\node at (4.2,-.8) {$1$};\node at (7.8,-.8) {$-1$};
\end{tikzpicture}
\caption{The twisted Kronecker symbols for the $3$ pairings of $4$ points, with the strings carrying indices $a\neq b$. The sign is $-1$ to the number of crossings between the strings carrying different indices. When $a=b$ all the $3$ symbols are equal to $1$.}\label{ftw}
\end{figure}

Observe also that for a noncrossing partition there are no crossings, and so we have $T_\pi'=T_\pi$ for any $\pi\in NC_{even}$. Let us explain now why the conjugation by the matrices $E_k$ produces categorical families. The operation $T\to E_lT E_k$, on the linear maps $T:(\mathbb C^N)^{\otimes k}\to(\mathbb C^N)^{\otimes l}$, is obviously compatible with the compositions and the adjoints. However, it is not compatible with the tensor products, in general. In order to solve this problem, we will need:

\begin{definition}\label{dba}
A linear map $T:(\mathbb C^N)^{\otimes k}\to(\mathbb C^N)^{\otimes l}$ is called balanced when its matrix entries satisfy $T_{ji}=0$, unless each index $a\in\{1,\ldots,N\}$ appears an even number of times among the indices $i_1,\ldots,i_k,j_1,\ldots,j_l$.
\end{definition}

As a basic example, the usual maps $T_\pi$ with $\pi\in P_{even}$ are balanced, because on the nonzero entries of $T_\pi$ each index appears a number of times which is a sum of sizes of blocks of $\pi$. Observe also that the identity maps are balanced, and that so is the vector $R=\sum_ie_i\otimes e_i$. With this notion in hand, we have the following result:

\begin{proposition}\label{pba}
The balanced maps, and the operation $T\to E_lTE_k$, are as follows:
\begin{enumerate}
\item The balanced maps are stable under the compositions, the tensor products, and the adjoints.

\item The operation $T\to E_lTE_k$ is compatible with the compositions and the adjoints, and leaves invariant the identity maps, and the vector $R$.

\item On the balanced maps, this operation is compatible with the tensor products.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Given a multi-index $i$, let $k_a(i)$ be the number of its indices which are equal to $a$. A map $T$ is balanced when $T_{ji}\neq0$ implies $k_a(i)=k_a(j)$ modulo 2, for any $a$, and this condition is clearly stable under the compositions, the tensor products, and the adjoints.

(2) The matrices $E_k$ being diagonal, with $\pm1$ entries, the compatibility with the compositions and the adjoints is clear. Also, the identity maps are invariant, and so is the vector $R$, because we have $n(i)=0$ for the multi-indices of type $i=(a,a)$.

(3) Given 2 multi-indices $i,i'$, by counting the pairs of positions $r<s$ inside $i$, then inside $i'$, and then with $r$ inside $i$ and $s$ inside $i'$, we obtain the following formula:
$$n(ii')=n(i)+n(i')+\sum_{a<b}k_a(i)k_b(i')$$

Now let $T,S$ be balanced maps. On the nonzero entries of $T\otimes S$, which are the numbers $T_{ji}S_{j'i'}$, the sum on the right has the same parity for $(i,i')$ and for $(j,j')$. Thus the corresponding signs cancel, and we obtain the following formula, which gives the result:
$$E_{ll'}(T\otimes S)E_{kk'}=E_lTE_k\otimes E_{l'}SE_{k'}$$

Here $k,k'$ and $l,l'$ are the colored integers which correspond to the maps $T,S$.
\end{proof}

In terms of quantum groups, the balanced maps can be characterized as follows:

\begin{proposition}\label{pdi}
For a closed subgroup $G\subset U_N^+$, the following are equivalent:
\begin{enumerate}
\item The Tannakian category of $G$ consists of balanced maps.

\item $G$ contains the diagonal matrices having $\pm1$ entries, in the sense that for any such matrix $d$, the formula $u_{ij}\to d_{ij}$ defines a character of the algebra $C(G)$.
\end{enumerate}
When $G$ is easy, coming from a category of partitions $D$, these conditions are equivalent to the fact that we have $H_N\subset G$, and to the fact that we can choose $D\subset P_{even}$.
\end{proposition}

\begin{proof}
By Tannakian duality, a unitary matrix $g\in U_N$ belongs to $G$ precisely when we have $T\in Hom(g^{\otimes k},g^{\otimes l})$ for any $T\in C(k,l)$, with the conventions $g^\circ=g$, $g^\bullet=\bar{g}$. Let $d$ be a diagonal matrix with entries $s_1,\ldots,s_N=\pm1$. The matrix $d^{\otimes k}$ is then diagonal, with eigenvalues $s(i)=\prod_rs_{i_r}$, and the intertwining condition reads $T_{ji}(s(i)-s(j))=0$. But this holds for any choice of the signs $s_a$ precisely when $T$ is balanced. Regarding now the easy case, since $G$ contains $S_N$, and since $H_N$ is generated by $S_N$ and by the diagonal matrices with $\pm1$ entries, the condition (2) is equivalent to $H_N\subset G$. As for the last equivalence, this is well-known, and comes from the fact that the category of partitions of $H_N$ is $P_{even}$, see \cite{bez}.
\end{proof}

We say that $G$ is balanced when the above conditions are satisfied. By Proposition \ref{pba}, and by Tannakian duality, we can now formulate the following definition:

\begin{definition}\label{dtw}
Given a balanced closed subgroup $G\subset U_N^+$, with Tannakian category $C$, we denote by $G'\subset U_N^+$ the closed subgroup whose Tannakian category is formed by the spaces $C'(k,l)=E_lC(k,l)E_k$, and we call it twist of $G$.
\end{definition}

The basic properties of the twisting operation are as follows:

\begin{theorem}\label{ttw}
The twisting operation $G\to G'$ has the following properties:
\begin{enumerate}
\item $G'$ is balanced, and its twist is $G$.

\item $G,G'$ have the same fusion rules, with the corresponding corepresentations having the same dimensions.

\item The Haar integration over $G'$ is given by the following formula, for any colored integer $k$, with $e_1,\ldots,e_k$ being the corresponding exponents:
$$\int_{G'}u_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=(-1)^{n(i)+n(j)}\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}$$

\item If $G$ comes from a categorical family $(D,\dot{T},\varepsilon)$ consisting of balanced maps, then the maps $E_l\dot{T}_\pi E_k$ form a categorical family, with the same parity, and $G'$ comes from it.

\item In particular, the maps $T_\pi'$ form a categorical family, with parity $\varepsilon=1$, indexed by $P_{even}$, and the twist of an easy quantum group $H_N\subset G\subset U_N^+$ is its Schur-Weyl twist.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is clear, the maps $E_lTE_k$ with $T$ balanced being balanced, and the squares of the matrices $E_k$ being the identity.

(2) By Proposition \ref{pba} the maps $T\to E_lTE_k$ form an isomorphism between the Tannakian categories of $G,G'$, which is compatible with all the operations, and which preserves the traces. Thus the algebras $End(u^{\otimes k})$ for $G,G'$ are isomorphic, in a way which is compatible with the tensor products, and this gives the result.

(3) The matrix formed by the integrals on the left is the orthogonal projection onto the space $Fix(u^{\otimes k})$, see \cite{bez}. Since the fixed point space for $G'$ is the image by $E_k$ of the fixed point space for $G$, the projections are related by $P'=E_kPE_k$, as claimed.

(4) This follows from Proposition \ref{pba}, which shows that the conditions in Definition \ref{d11} are preserved by the operation $T\to E_lTE_k$, when the maps are balanced.

(5) This follows from (4), and from Theorem \ref{t32}.
\end{proof}

Thus, the categorical properties of the maps $T_\pi'$ follow from Proposition \ref{pba}, with no further computations needed, and the Haar integration over the Schur-Weyl twists is given by the usual Weingarten formula, with the Kronecker symbols replaced by their signed versions, in agreement with \cite{ba1}. Let us mention that the conjugation by diagonal matrices of signs, and the invariance of the maps associated to the noncrossing partitions, appear as well in \cite{gro,gwe}. Observe that in the formula (3) above, the signs cancel when $i=j$. Thus, the integrals of the products of diagonal coordinates $u_{ii}$ are the same for $G$ and for $G'$, and so not only the main character, but also the truncated characters, in the sense of \cite{bsp}, have the same laws for $G$ and for $G'$. Also, by the above proof, if the Tannakian category of $G$ is generated by certain maps, then the Tannakian category of $G'$ is generated by their twists.

As an illustration, the standard flip map $\Sigma(e_a\otimes e_b)=e_b\otimes e_a$ is balanced, and its twist is given by $\Sigma'(e_a\otimes e_b)=-e_b\otimes e_a$ for $a\neq b$, and $\Sigma'(e_a\otimes e_a)=e_a\otimes e_a$. Since the Tannakian category of $O_N$ is generated by $\Sigma$, the Tannakian category of its twist is generated by $\Sigma'$, and by applying this map and $u^{\otimes2}$ to the vector $e_a\otimes e_b$, in the 2 possible orders, we obtain:
$$C(O_N')=C(O_N^+)\Big/\Big<u_{ia}u_{jb}=\pm u_{jb}u_{ia}\Big>$$

Here the sign is $-1$ when exactly one of the conditions $i=j$ and $a=b$ is satisfied, and $1$ otherwise, and we recover the quantum group $O_N'$ from \cite{ba1}. The situation is similar for the unitary group. As for the free quantum groups $H_N^+\subset G\subset U_N^+$, these are equal to their own twists, because we have $T_\pi'=T_\pi$ for the noncrossing partitions.

Finally, let us discuss a generalization of the above, that we will need in section 4, for the symplectic groups. Assume that the set of indices $\{1,\ldots,N\}$ is partitioned into classes, labeled $1,\ldots,M$, and denote by $[i]$ the class of an index $i$. We can then replace everywhere in the above the indices by their classes. That is, we set $n(i)=\#\{r<s|[i_r]<[i_s]\}$, we define the matrices $E_k$ accordingly, we say that a linear map is balanced when on its nonzero entries each class appears an even number of times among the classes of the indices, and we say that a quantum group is balanced when its Tannakian category consists of balanced maps. With these conventions, we have:

\begin{theorem}\label{tcl}
Assume that the indices are grouped into classes, as above.
\begin{enumerate}
\item The balanced maps, and the operation $T\to E_lTE_k$, have the properties in Proposition \ref{pba}.

\item A closed subgroup $G\subset U_N^+$ is balanced precisely when it contains the diagonal matrices having $\pm1$ entries which are constant on the classes.

\item The twist $G'$ of a balanced quantum group $G$, having as Tannakian category the spaces $C'(k,l)=E_lC(k,l)E_k$, has the properties $(1$-$4)$ in Theorem \ref{ttw}.

\item The twist of the flip is $\Sigma'(e_a\otimes e_b)=\beta_{ab}\,e_b\otimes e_a$, with $\beta_{ab}=1$ when $a,b$ belong to the same class, and $\beta_{ab}=-1$ otherwise.
\end{enumerate}
\end{theorem}

\begin{proof}
The assertions (1,2,3) follow as before, by replacing in the above proofs the indices by their classes, with $k_a(i)$ being now the number of indices of $i$ belonging to the class $a$, and with the signs $s_a$ being now indexed by the classes. As for (4), this is clear, because for the multi-indices of length 2 we have $n(a,b)+n(b,a)=1$ when $a,b$ belong to different classes, and $n(a,b)+n(b,a)=0$ otherwise.
\end{proof}

As a consequence, when $G$ is a classical group, which is balanced, its twist $G'$ is obtained by replacing the commutation relations between the coordinates by the relations coming from $\Sigma'\in End(u^{\otimes2})$, which are $u_{ia}u_{jb}=\beta_{ij}\beta_{ab}u_{jb}u_{ia}$, along with the similar relations involving the adjoints, the other relations defining $G$ being twisted as well. Observe also that when there is only one class, the matrices $E_k$ are trivial, and we obtain $G'=G$.

Let us mention that the above constructions are particular cases of the twisting by a bicharacter, or by a 2-cocycle, which is well-known in the Hopf algebra theory. We will be back to this in section 12, with details. The general construction will not be needed in what follows, the signs being all that we need.

\section{Symplectic maps and odd parity}

We discuss now the symplectic groups, which require the odd parity. Let $N$ be even, and consider the following matrix, formed by $N/2$ blocks of size 2, placed on the diagonal:
$$J=\begin{pmatrix}0&-1\\1&0\\&&\ddots\\&&&0&-1\\&&&1&0\end{pmatrix}$$

In other words, we have $J(e_{2a-1})=e_{2a}$ and $J(e_{2a})=-e_{2a-1}$, for any $a$, and so $J$ maps each basis vector to $\pm$ the other basis vector of its pair. This matrix is orthogonal, and satisfies $J^2=-1$. The symplectic group $Sp_N\subset U_N$, and its free version $Sp_N^+\subset U_N^+$, are constructed as follows, the relations being between the entries of the matrices:
$$Sp_N=\left\{U\in U_N\Big|U=J\bar{U}J^{-1}\right\}\quad,\quad C(Sp_N^+)=C(U_N^+)\Big/\Big<u=J\bar{u}J^{-1}\Big>$$

At $N=2$ we have $Sp_2=Sp_2^+=SU_2$. In general, $Sp_N^+$ is the quantum group $O_F^+$ with $F=J$, in the sense of \cite{vdw}, and we have $Sp_N=Sp_N^+\cap U_N$. See \cite{bs1,bdv}. The key object for the study of these quantum groups is the following vector:
$$\omega=\sum_ie_i\otimes J(e_i)=\sum_a\big(e_{2a-1}\otimes e_{2a}-e_{2a}\otimes e_{2a-1}\big)$$

Indeed, when $u$ is unitary, the relation $u=J\bar{u}J^{-1}$ reads $\omega\in Fix(u^{\otimes2})$. This suggests using $\omega$ in the place of the vector $R=\sum_ie_i\otimes e_i$, which plays the same role for the orthogonal group. To be more precise, let $P_2(k,l)$ be the set of the pairings between an upper row of $k$ points and a lower row of $l$ points, with $k,l$ being for the moment usual integers. We denote by $c(\pi)$ the number of crossings of $\pi\in P_2(k,l)$, which is the number of pairs of strings whose endpoints alternate, when arranging the points on a circle, and by $a(\pi)$ the number of strings of $\pi$ joining 2 upper points. With these conventions, we have:

\begin{definition}\label{dsy}
Associated to any pairing $\pi\in P_2(k,l)$ is the linear map
$$T_\pi^-(e_{i_1}\otimes\ldots\otimes e_{i_k})=\sum_{j_1\ldots j_l}\delta_\pi^{-1}\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}e_{j_1}\otimes\ldots\otimes e_{j_l}$$
where $\delta_\pi^{-1}\in\{-1,0,1\}$ are the symplectic Kronecker symbols, given by the formula
$$\delta_\pi^{-1}=(-1)^{a(\pi)+c(\pi)}\prod_{\{x,y\}\in\pi}\delta_{xy}$$
with the product being over the strings of $\pi$, and with the number $\delta_{xy}$ associated to a string being the usual Kronecker symbol of the $2$ indices, when the string joins an upper point to a lower point, and being the entry of $J$ whose row is the index of the point at right, and whose column is the index of the point at left, when the string joins $2$ points of the same row.
\end{definition}

In other words, $T_\pi^-$ is obtained by putting copies of $\omega$ on the strings joining lower points, copies of $-\omega^*$ on the strings joining upper points, and by adding a sign for each crossing. As an illustration, let us work out the case $N=2$. For the pairing of 2 lower points we obtain the vector $\omega=e_1\otimes e_2-e_2\otimes e_1$. For the 3 pairings of 4 lower points, namely the pairings $\{1,2\},\{3,4\}$, then $\{1,4\},\{2,3\}$, and then $\{1,3\},\{2,4\}$, which has a crossing, we obtain the following vectors, with the notation $e_{abcd}=e_a\otimes e_b\otimes e_c\otimes e_d$:
$$e_{1212}-e_{1221}-e_{2112}+e_{2121}$$
$$e_{1122}-e_{1212}-e_{2121}+e_{2211}$$
$$-e_{1122}+e_{1221}+e_{2112}-e_{2211}$$

Observe that the sum of these 3 vectors vanishes. We will be back to this phenomenon, which is specific to $N=2$, later on. In general, the basic examples of symplectic maps, which generate all the other ones, are shown in Figure \ref{fba}, along with a more complicated example.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,1)--(0,0);
\draw[qgold,line width=1pt] (3,0) .. controls (3,.5) and (3.7,.5) .. (3.7,0);
\draw[qgold,line width=1pt] (6.7,1) .. controls (6.7,.5) and (7.4,.5) .. (7.4,1);
\draw[qblue,line width=1pt] (10.4,1)--(11.1,0);\draw[qblue,line width=1pt] (11.1,1)--(10.4,0);
\foreach \p in {(0,1),(0,0),(3,0),(3.7,0),(6.7,1),(7.4,1),(10.4,1),(11.1,1),(10.4,0),(11.1,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node at (0,-.5) {$id$};\node at (3.35,-.5) {$\omega$};\node at (7.05,-.5) {$-\omega^*$};\node at (10.75,-.5) {$-\Sigma$};
\begin{scope}[shift={(2.6,-3.1)}]
\draw[qgold,line width=1pt,->] (0,1.3) .. controls (0,.8) and (.7,.8) .. (.7,1.3);
\draw[qblue,line width=1pt] (1.4,1.3)--(0,0);
\draw[qgold,line width=1pt,->] (.7,0) .. controls (.7,.5) and (1.4,.5) .. (1.4,0);
\foreach \p in {(0,1.3),(.7,1.3),(1.4,1.3),(0,0),(.7,0),(1.4,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (0,1.58) {$i_1$};\node[font=\scriptsize] at (.7,1.58) {$i_2$};\node[font=\scriptsize] at (1.4,1.58) {$i_3$};
\node[font=\scriptsize] at (0,-.28) {$j_1$};\node[font=\scriptsize] at (.7,-.28) {$j_2$};\node[font=\scriptsize] at (1.4,-.28) {$j_3$};
\node at (4.6,.65) {$\delta_\pi^{-1}=-J_{i_2i_1}\,\delta_{i_3j_1}\,J_{j_3j_2}$};
\end{scope}
\end{tikzpicture}
\caption{Above, the $4$ basic pairings, and the corresponding symplectic maps, with $\Sigma$ being the flip map. Below, the symplectic Kronecker symbol of a pairing between $3$ upper points and $3$ lower points. The strings joining points of the same row, in gold, carry the entries of $J$, read from the left to the right, the strings joining an upper point to a lower point, in blue, carry the usual Kronecker symbols, and the sign comes from the upper string, there being no crossings.}\label{fba}
\end{figure}

In order to deal with the colors, we can use the fact that we have $\bar{u}=J^{-1}uJ$. Given a colored integer $k$, we denote by $J_k$ the tensor product of copies of the identity, for the symbols $\circ$, and of copies of $J$, for the symbols $\bullet$. Then, given a pairing $\pi$ between colored integers $k,l$, we define the corresponding map as follows, with $T_\pi^-$ on the right being the map constructed above, for the pairing $\pi$ with the colors removed:
$$T_\pi^-:=J_l^*T_\pi^-J_k$$

We denote the entries of this map by $\delta_\pi^{-1}$ as well. In practice, the colors are easy to handle. Since $J$ maps each basis vector to $\pm$ the other basis vector of its pair, the colored symplectic Kronecker symbol of a multi-index is, up to a sign, the uncolored one of the multi-index obtained by replacing each index which sits at a position colored $\bullet$ by the other index of its pair, the sign being $-1$ to the number of even indices which are replaced. At the level of the coordinates, this corresponds to the fact that each $u_{ij}^*$ is, up to a sign, a coordinate. As a basic example, for the indices of the first pair, the relation $\bar{u}=J^{-1}uJ$ gives:
$$\begin{pmatrix}u_{11}^*&u_{12}^*\\u_{21}^*&u_{22}^*\end{pmatrix}=\begin{pmatrix}u_{22}&-u_{21}\\-u_{12}&u_{11}\end{pmatrix}$$

This is the well-known formula for the group $SU_2$, whose elements are the matrices having as rows $(a,b)$ and $(-\bar b,\bar a)$, with $|a|^2+|b|^2=1$. With these conventions, we have:

\begin{theorem}\label{t41}
The symplectic maps $T_\pi^-$ have the following properties:
\begin{enumerate}
\item They form a categorical family, with parity $\varepsilon=-1$, indexed by the category $P_2$ of all pairings.

\item The maps $T_\pi^-$ with $\pi\in P_2(k,l)$ span the space $Hom(u^{\otimes k},u^{\otimes l})$ for the group $Sp_N$, and those with $\pi$ noncrossing span the similar space for the quantum group $Sp_N^+$.

\item Thus $Sp_N$ and $Sp_N^+$ come from the categorical families $(P_2,T^-,-1)$ and $(NC_2,T^-,-1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let us first discuss the case where there are no colors. The tensor product rule is clear, the numbers $a(\pi),c(\pi)$ being additive with respect to the horizontal concatenation. Regarding the adjoint rule, the matrix $J$ being real, the adjoint of the map obtained without the signs is the similar map for $\pi^*$. Since $c(\pi^*)=c(\pi)$, and since $a(\pi)+a(\pi^*)=b(\pi)$, this gives the result.

Regarding now the composition rule, this follows from the fact, known from \cite{lzh}, that the pairings form a symmetric tensor category, the Brauer category, which is generated by the 4 pairings in Figure \ref{fba}, with the relations between these generators being the zigzag relations, the fact that the crossing is an involution satisfying the braid relation, the fact that the pairing of 2 lower points is invariant under the crossing, the sliding relations, and the removal of the loop, which is worth the parameter of the category. The maps $id,\omega,-\omega^*,-\Sigma$ satisfy these relations, with parameter $-N$. Indeed, the invariance under the crossing and the value of the loop come from the following formulae, the matrix $J$ being antisymmetric:
$$-\Sigma(\omega)=\omega\quad,\quad-\omega^*\omega=-N$$

As for the zigzag relations, these hold for $\omega$ and $-\omega^*$, due to the following formula, and to a similar formula on the other side:
$$(\omega^*\otimes id)(e_k\otimes\omega)=\sum_iJ_{ik}J(e_i)=J^2(e_k)=-e_k$$

Thus, we obtain a correspondence satisfying the tensor product and composition rules, with parity $\varepsilon=-1$, and by drawing each pairing in the standard way, with $a(\pi)$ strings joining upper points and with $c(\pi)$ crossings, we conclude that this correspondence is the one in the statement.

In the general case now, where the colors are present, the conditions (1,2,3) in Definition \ref{d11} are satisfied as well, the matrices $J_k$ being unitaries, which are multiplicative in $k$. Regarding the condition (4), the identity partitions correspond to the identity maps, and the duality partitions correspond to the following vectors, as desired:
$$(id\otimes J^*)\omega=R\quad,\quad(J^*\otimes id)\omega=-R$$

(2) When there are no colors this is a classical result of Brauer \cite{bra} for the group $Sp_N$, see also \cite{csn,lzh}, and for the quantum group $Sp_N^+$ this is well-known as well, see \cite{bez}. The general case, with colors, follows from this, via $\bar{u}=J^{-1}uJ$.

(3) This follows from (1,2).
\end{proof}

The program axioms.py checks the conditions in Definition \ref{d11} for the symplectic maps, when there are no colors, for the pairings having at most 6 points, at $N=2,4$. Let us discuss now the vectors associated to the pairings, and their scalar products. Given a pairing $\pi\in P_2(k)$, with $k$ being an even integer, the corresponding vector is as follows, with the product being over the strings of $\pi$, with $x<y$:
$$\xi_\pi=(-1)^{c(\pi)}\sum_{i_1\ldots i_k}\prod_{\{x,y\}\in\pi}J_{i_yi_x}\,e_{i_1}\otimes\ldots\otimes e_{i_k}$$

As an example, for the pairing of 2 points we obtain the vector $\omega$, whose square norm is $N$. For the 3 pairings of 4 points, the Gram matrix, to be computed below, is as follows, to be compared with the one for the orthogonal group, which has $N$ in the place of $-N$:
$$\begin{pmatrix}N^2&-N&-N\\-N&N^2&-N\\-N&-N&N^2\end{pmatrix}$$

Observe that at $N=2$ the sum on each row of this matrix vanishes, so that the matrix is not invertible, and the 3 vectors are linearly dependent. This is a first instance of a general phenomenon, to be discussed in detail in section 6, the vectors $\xi_\pi$ with $\pi\in P_2(k)$ being linearly independent precisely when $N\geq k$.

In general, by Proposition \ref{p13} the Gram matrix of the vectors $\xi_\pi$ is given by a formula similar to the one for the orthogonal group, with $-N$ in the place of $N$, up to a global sign. Here is a direct proof of this fact, which does not use \cite{lzh}, along with some further properties of these vectors:

\begin{theorem}\label{t42}
The vectors $\xi_\pi$ associated to the pairings have the following properties:
\begin{enumerate}
\item We have $<\xi_\pi,\xi_\sigma>=(-1)^{k/2}(-N)^{|\pi\vee\sigma|}$, for any $\pi,\sigma\in P_2(k)$.

\item For the $3$ pairings of $4$ points, the product of the $3$ scalar products is $-N^3$. Thus, there are no scalars $\lambda_\pi$ such that the scalar products of the vectors $\lambda_\pi\xi_\pi$, with $\pi$ ranging over the pairings, are the numbers $N^{|\pi\vee\sigma|}$.

\item When restricting the attention to the noncrossing pairings, there are signs $\lambda_\pi=\pm1$ such that the scalar products of the vectors $\lambda_\pi\xi_\pi$ are the numbers $N^{|\pi\vee\sigma|}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\omega_\pi=(-1)^{c(\pi)}\xi_\pi$ be the vector obtained without signs. The union of $\pi,\sigma$ is a disjoint union of loops, which are the blocks of $\pi\vee\sigma$, with each loop consisting of an even number $2m$ of points, joined alternately by strings of $\pi$ and of $\sigma$. The scalar product $<\omega_\pi,\omega_\sigma>$ is a product of contributions of the loops. By following a loop, each string $\{x,y\}$ with $x<y$ contributes with the matrix $J$ when traversed from $y$ to $x$, and with the matrix $J^t=-J$ when traversed from $x$ to $y$, so the contribution of the loop is as follows, with $f$ being the number of strings traversed from the smaller point to the bigger one:
$$(-1)^fTr(J^{2m})=(-1)^{f+m}N$$

Since the sum of the numbers $m$ is $k/2$, we obtain the following formula, with $f(\pi,\sigma)$ being the sum of the numbers $f$, over all the loops:
$$<\xi_\pi,\xi_\sigma>=(-1)^{c(\pi)+c(\sigma)+f(\pi,\sigma)+k/2}N^{|\pi\vee\sigma|}$$

It remains to prove that $c(\pi)+c(\sigma)+f(\pi,\sigma)+|\pi\vee\sigma|$ is even. For this purpose, observe first that the parity of $f$ does not depend on the sense in which the loop is traversed, the loop having an even number of strings. Consider now the action of a transposition of 2 consecutive points $p,p+1$ on both pairings. The number of loops does not change. If $\{p,p+1\}$ is not a string of $\pi$ then $c(\pi)$ changes by 1, and the orientations of the strings of $\pi$ do not change. If $\{p,p+1\}$ is a string of $\pi$ then $c(\pi)$ does not change, and the orientation of this string is reversed, so that $f(\pi,\sigma)$ changes by 1. Thus, in both cases, the contribution of $\pi$ to our number changes its parity. The same holds for $\sigma$, and so the parity of our number is invariant.

Thus, we can assume that each loop is of the following form, on $2m$ consecutive points, numbered $1,\ldots,2m$, as shown in Figure \ref{flo}:
$$\pi=\{1,2\},\{3,4\},\ldots,\{2m-1,2m\}\quad,\quad\sigma=\{2,3\},\{4,5\},\ldots,\{2m,1\}$$

But here both pairings are noncrossing, and when following the loop in increasing order, all the strings are traversed from the smaller point to the bigger one, except for the last one. Thus each loop contributes with an even number, as desired.

(2) By (1), the scalar products between the vectors associated to 2 distinct pairings of 4 points are all equal to $-N$, so their product is $-N^3$. This product does not change when multiplying the vectors by scalars of modulus 1, and the scalars $\lambda_\pi$ must have modulus 1, in order for the norms to be correct. This gives the result.

(3) A noncrossing pairing joins odd points to even points, because the number of points between 2 paired points must be even. Thus any noncrossing pairing $\pi$ of $k$ points is formed by the pairs $\{2a-1,2p(a)\}$, with $p=p_\pi$ being a permutation of $\{1,\ldots,k/2\}$. With this convention, the loops of $\pi\vee\sigma$ correspond to the cycles of the permutation $p_\sigma^{-1}p_\pi$, and since the signature of a permutation of $k/2$ points having $c$ cycles is $(-1)^{k/2-c}$, we obtain:
$$(-1)^{k/2+|\pi\vee\sigma|}=\varepsilon(p_\pi)\varepsilon(p_\sigma)$$

Thus, by (1), the signs $\lambda_\pi=\varepsilon(p_\pi)$ have the property in the statement. Observe that the same argument applies to all the pairings joining odd points to even points.
\end{proof}

The loops used in the above proof, in their standard form, are as follows:

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\foreach \x in {0,2,4}{\draw[qblue,line width=1pt,->] (\x,0) .. controls (\x,.55) and (\x+1,.55) .. (\x+1,0);}
\foreach \x in {1,3}{\draw[qgold,line width=1pt,->] (\x,0) .. controls (\x,-.55) and (\x+1,-.55) .. (\x+1,0);}
\draw[qgold,line width=1pt,->] (5,0) .. controls (5,-1.5) and (0,-1.5) .. (0,0);
\foreach \x in {0,1,2,3,4,5}{\fill[black!75] (\x,0) circle[radius=1.5pt];}
\foreach \x/\t in {0/1,1/2,2/3,3/4,4/5,5/6}{\node[font=\scriptsize] at (\x+.17,.17) {$\t$};}
\end{tikzpicture}
\caption{A loop on $6$ points, in standard form, with the strings of $\pi$ above the points, in blue, and the strings of $\sigma$ below the points, in gold. When following the loop, all the strings are traversed from the smaller point to the bigger one, except for the last one, which goes from $6$ to $1$.}\label{flo}
\end{figure}

The above result has several consequences. First, the Weingarten formula for the symplectic group, coming from Theorem \ref{t14}, involves the inverse of the matrix in (1). Up to the sign $(-1)^{k/2}$, this is the Weingarten matrix of the orthogonal group, formally evaluated at $-N$, and we recover in this way the formula of Collins and \'Sniady in \cite{csn}, with the signs appearing there being absorbed in the vectors $\xi_\pi$. In the free case, the Gram matrix and the integration formula were found in \cite{bki}, in the general setting of the quantum groups $O_F^+$.

As an illustration for (2), at $N=2$ the 3 pairings of 4 points produce 3 vectors having square norm 4, and scalar products $-2$. Thus the sum of these 3 vectors vanishes, as already found above, and they span a space of dimension 2, as it should be for the group $SU_2$, while 3 vectors having scalar products $2$ would be linearly independent. As an illustration for (3), here are the permutations and signs associated to the 5 noncrossing pairings of 6 points:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
Pairing $\pi$&Permutation $p_\pi$&Sign $\lambda_\pi$\\
\hline
$\{1,2\},\{3,4\},\{5,6\}$&identity&$1$\\
\hline
$\{1,2\},\{3,6\},\{4,5\}$&transposition&$-1$\\
\hline
$\{1,4\},\{2,3\},\{5,6\}$&transposition&$-1$\\
\hline
$\{1,6\},\{2,3\},\{4,5\}$&cycle of length 3&$1$\\
\hline
$\{1,6\},\{2,5\},\{3,4\}$&transposition&$-1$\\
\hline
\end{tabular}
\end{center}

The program symplectic.py checks the formula in (1), the signs in (3), and the fact that the vectors $\xi_\pi$ are fixed by the symplectic group, for $N=2,4$ and $k\leq6$.

Second, the sign change in (3) explains why $Sp_N^+$ has the same fusion rules as $O_N^+$, see \cite{bdv}. However, this sign change is not compatible with the tensor products, and the quantum groups $Sp_N^+$ and $O_N^+$ are not related by an isomorphism of Tannakian categories. In fact, as we will see in section 9, the parity of $Sp_N^+$ cannot be changed.

Finally, let us mention that the unitary group $U_N$, which is easy, coming from the category $\mathcal P_2\subset P_2$ of the pairings which match the colors, see \cite{twe}, comes as well from the categorical family $(\mathcal P_2,T^-,-1)$. Indeed, $\mathcal P_2$ is generated by the crossings and by the duality partitions, and the symplectic maps associated to these partitions are, up to a sign, the usual ones. The same holds for $U_N^+$. Thus, the parity is not always uniquely determined.

\section{The super-easy Weingarten formula}

We can now put together the constructions from the previous sections, and formulate our definition. We fix 2 signs $q,\varepsilon=\pm1$, and we assume that $N$ is even when $\varepsilon=-1$. We call pair of an index $i\in\{1,\ldots,N\}$ the number $[i]=i$ when $\varepsilon=1$, and the number $[i]=a$, with $i\in\{2a-1,2a\}$, when $\varepsilon=-1$. Given a multi-index $i=(i_1\ldots i_k)$, we set:
$$n(i)=\#\left\{r<s\Big|[i_r]<[i_s]\right\}$$

We denote by $P^{q\varepsilon}$ the following categories of partitions: $P^{11}=P$ is the category of all partitions, $P^{-1,1}=P_{even}$ is the category of the partitions with even blocks, and $P^{1,-1}=P^{-1,-1}=P_2$ is the category of all pairings. Also, we set $T_\pi^+=T_\pi$.

\begin{definition}\label{d51}
Associated to any partition $\pi\in P^{q\varepsilon}(k,l)$ is the linear map
$$T_\pi^{q\varepsilon}(e_{i_1}\otimes\ldots\otimes e_{i_k})=\sum_{j_1\ldots j_l}q^{n(i)+n(j)}\delta_\pi^\varepsilon\begin{pmatrix}i_1&\ldots&i_k\\ j_1&\ldots&j_l\end{pmatrix}e_{j_1}\otimes\ldots\otimes e_{j_l}$$
with $\delta_\pi^1=\delta_\pi$ being the usual Kronecker symbols, and $\delta_\pi^{-1}$ being the symplectic ones. A closed subgroup $G\subset U_N^+$ is called super-easy, with parameters $(q,\varepsilon)$, when
$$Hom(u^{\otimes k},u^{\otimes l})=span\left(T_\pi^{q\varepsilon}\Big|\pi\in D(k,l)\right)$$
for a certain category of partitions $D\subset P^{q\varepsilon}$.
\end{definition}

In other words, the maps $T_\pi^{q\varepsilon}$ are the usual maps $T_\pi$ when $\varepsilon=1$, and the symplectic maps $T_\pi^-$ when $\varepsilon=-1$, with their entries multiplied by the signs $q^{n(i)+n(j)}$. As an illustration, at $\varepsilon=1$ the vector associated to the crossing pairing of 4 points is as follows, with the sign $q$ coming from the crossing between the strings carrying different indices:
$$\xi=\sum_ae_a\otimes e_a\otimes e_a\otimes e_a+q\sum_{a\neq b}e_a\otimes e_b\otimes e_a\otimes e_b$$

As for the vectors associated to the 2 noncrossing pairings of 4 points, these do not depend on $q$. In order to study these maps, we use the matrices $E_k$ from section 2, with the classes being the pairs, in the above sense. The result is as follows:

\begin{theorem}\label{t52}
The maps $T_\pi^{q\varepsilon}$ have the following properties:
\begin{enumerate}
\item They form a categorical family, with parity $\varepsilon$, indexed by the category $P^{q\varepsilon}$.

\item At $q=-1$ we have $T_\pi^{-1,\varepsilon}=E_lT_\pi^\varepsilon E_k$.

\item When $\varepsilon=-1$, the sign $q^{n(i)+n(j)}$ which appears on the nonzero entries of $T_\pi^{q\varepsilon}$ is $q^c$, with $c$ being the number of crossings between the strings of $\pi$ carrying indices from different pairs. When $\varepsilon=1$ the same holds, with blocks instead of strings, and with the crossings between the blocks being counted as in section $2$.

\item We have $T_\pi^{-1,\varepsilon}=T_\pi^{1,\varepsilon}$, for any noncrossing partition $\pi\in P^{-1,\varepsilon}$.
\end{enumerate}
\end{theorem}

\begin{proof}
At $q=1$ the assertion (1) is clear when $\varepsilon=1$, and follows from Theorem \ref{t41} when $\varepsilon=-1$, and the other assertions are trivial. At $q=-1$ and $\varepsilon=1$ all the assertions follow from Theorem \ref{t32} and from Theorem \ref{ttw}, and from the comments made after them. Thus, we are left with the case $q=\varepsilon=-1$. Here the proof is as follows:

(2) This is clear from the definition of the matrices $E_k$. Observe that the colors play no role, the matrices $J_k$ commuting with the matrices $E_k$, because $J$ preserves the pairs.

(1) The symplectic maps are balanced. Indeed, on the nonzero entries of $T_\pi^-$ each string of $\pi$ joins 2 indices belonging to the same pair, because the matrix $J$ is block diagonal, with blocks of size 2 on the pairs. Thus each pair appears an even number of times. By (2), by Theorem \ref{t41} and by Theorem \ref{tcl}, we obtain the result.

(3) Consider a nonzero entry of $T_\pi^-$, and let $\tau$ be the partition of the upper and lower points whose blocks are the sets of points whose indices belong to the same pair. As explained above, the blocks of $\tau$ are unions of strings of $\pi$, and so have even size. By the computation in the proof of Theorem \ref{t32}, with the pairs in the place of the indices, the number $n(i)+n(j)$ has the same parity as the sum of the numbers $n(A,B)$, over the pairs of distinct blocks of $\tau$. Now each number $n(A,B)$ is the sum of the numbers $n(s,t)$, with $s,t$ ranging over the strings of $\pi$ contained in $A,B$. Since for 2 strings the number $n(s,t)$ is odd precisely when the strings cross, this gives the result.

(4) This follows from (3), a noncrossing pairing having no crossings.
\end{proof}

Summarizing, the signs in our 4 families of maps come from the following rule: a crossing between 2 strings costs $\varepsilon$ when the strings carry indices from the same pair, and $\varepsilon q$ otherwise, with the pairs being the indices themselves, when $\varepsilon=1$. This rule is shown in Figure \ref{fcr}. The program axioms.py checks the conditions in Definition \ref{d11} for these 4 families of maps, and this crossing rule too.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,1)--(.9,0);\draw[qblue,line width=1pt] (.9,1)--(0,0);
\foreach \p in {(0,1),(.9,1),(0,0),(.9,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (.45,-.4) {same pair};
\node at (1.8,.5) {$=\ \varepsilon$};
\draw[qblue,line width=1pt] (5,1)--(5.9,0);\draw[qgold,line width=1pt] (5.9,1)--(5,0);
\foreach \p in {(5,1),(5.9,1),(5,0),(5.9,0)}{\fill[black!75] \p circle[radius=1.5pt];}
\node[font=\scriptsize] at (5.45,-.4) {different pairs};
\node at (6.9,.5) {$=\ \varepsilon q$};
\end{tikzpicture}
\caption{The crossing rule. A crossing between $2$ strings carrying indices from the same pair costs $\varepsilon$, and a crossing between $2$ strings carrying indices from different pairs costs $\varepsilon q$. At $\varepsilon=1$ the pairs are the indices themselves.}\label{fcr}
\end{figure}

As an illustration, here are the maps associated to the pairing of 2 lower points, and to the basic crossing, for our 4 families of maps, with $\beta_{ab}=1$ when the indices $a,b$ belong to the same pair, and $\beta_{ab}=-1$ otherwise:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
$(q,\varepsilon)$&Pairing of 2 lower points&Crossing\\
\hline
$(1,1)$&$\sum_ie_i\otimes e_i$&$e_a\otimes e_b\to e_b\otimes e_a$\\
\hline
$(-1,1)$&$\sum_ie_i\otimes e_i$&$e_a\otimes e_b\to\beta_{ab}\,e_b\otimes e_a$\\
\hline
$(1,-1)$&$\sum_ie_i\otimes J(e_i)$&$e_a\otimes e_b\to-e_b\otimes e_a$\\
\hline
$(-1,-1)$&$\sum_ie_i\otimes J(e_i)$&$e_a\otimes e_b\to-\beta_{ab}\,e_b\otimes e_a$\\
\hline
\end{tabular}
\end{center}

In terms of quantum groups, we have the following consequences:

\begin{theorem}\label{t53}
The super-easy quantum groups have the following properties:
\begin{enumerate}
\item Any category of partitions $D\subset P^{q\varepsilon}$ produces a super-easy quantum group $G_D^{q\varepsilon}\subset U_N^+$, with parameters $(q,\varepsilon)$, and any super-easy quantum group appears in this way.

\item The Haar integration over $G=G_D^{q\varepsilon}$ is given by the Weingarten formula
$$\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=\sum_{\pi,\sigma\in D(k)}q^{n(i)+n(j)}\delta_\pi^\varepsilon(i)\delta_\sigma^\varepsilon(j)W_{kN}(\pi,\sigma)$$
where $e_1,\ldots,e_k$ are the exponents corresponding to the colored integer $k$, and $W_{kN}$ is the inverse, or the pseudo-inverse, of the matrix $\varepsilon^{|\sigma|}(\varepsilon N)^{|\pi\vee\sigma|}$.

\item For any $D\subset P^{-1,\varepsilon}$ the quantum group $G_D^{-1,\varepsilon}$ is a twist of $G_D^{1,\varepsilon}$. Thus, these $2$ quantum groups have the same fusion rules, and their main characters, and truncated characters, have the same laws.

\item If $D\subset P^{-1,\varepsilon}$ consists of noncrossing partitions, then $G_D^{-1,\varepsilon}=G_D^{1,\varepsilon}$.
\end{enumerate}
\end{theorem}

\begin{proof}
The assertion (1) follows from Theorem \ref{t52} and from Proposition \ref{p12}. The assertion (2) follows from Theorem \ref{t14}, the coefficients of the vectors $T_\pi^{q\varepsilon}$ being real. The assertion (3) follows from Theorem \ref{t52} (2), and from Theorems \ref{ttw} and \ref{tcl}. Finally, the assertion (4) follows from Theorem \ref{t52} (4).
\end{proof}

In the above statement the pseudo-inverse is the Moore-Penrose one, and is needed at the small values of $N$ where the vectors $T_\pi^{q\varepsilon}$ with $\pi\in D(k)$ are linearly dependent. In what follows we will often assume that $N$ is big enough, so that $W_{kN}$ is simply the inverse of the Gram matrix. Explicit examples of Gram and Weingarten matrices, and of integrals computed with them, will be given in section 5. Let us discuss now the main examples. We restrict the attention to the pairings, and for simplicity, to the case where there are no colors, in the sense that the categories of partitions that we use do not depend on the colors. There are 2 basic such categories, namely the category $P_2$ of all pairings, and the category $NC_2$ of the noncrossing pairings. Together with our 4 choices for the signs, this leads to 8 quantum groups, as follows:

\begin{theorem}\label{t54}
The super-easy quantum groups associated to $P_2$ and $NC_2$ are as follows:
\begin{enumerate}
\item At $q=\varepsilon=1$ we obtain the orthogonal group $O_N$, and its free version $O_N^+$.

\item At $q=-1$, $\varepsilon=1$ we obtain the twisted orthogonal group $O_N'$, and $O_N^+$ again.

\item At $q=1$, $\varepsilon=-1$ we obtain the symplectic group $Sp_N$, and its free version $Sp_N^+$.

\item At $q=\varepsilon=-1$ we obtain $Sp_N^+$ again, and a quantum group $Sp_N'\subset Sp_N^+$, given by
$$C(Sp_N')=C(Sp_N^+)\Big/\Big<u_{ia}u_{jb}=\beta_{ij}\beta_{ab}u_{jb}u_{ia}\Big>$$
where $\beta_{ij}=1$ when $i,j$ belong to the same pair, and $\beta_{ij}=-1$ otherwise.
\end{enumerate}
\end{theorem}

\begin{proof}
The assertion (1) is well-known, the assertion (2) is known as well, from \cite{ba1}, and was explained in section 2, and the assertion (3) follows from Theorem \ref{t41}. Regarding now (4), the assertion about $NC_2$ follows from Theorem \ref{t53} (4). As for the category $P_2$, this is generated by $NC_2$ and by the basic crossing. Thus, the quantum group that we obtain is the quantum subgroup of $Sp_N^+$ obtained by imposing the relations coming from the map associated to the basic crossing. By Theorem \ref{t52} this map is $-\Sigma'$, where:
$$\Sigma'(e_a\otimes e_b)=\beta_{ab}e_b\otimes e_a$$

By applying this map and $u^{\otimes2}$ to the vector $e_a\otimes e_b$, in the 2 possible orders, we obtain the following formulae:
$$\Sigma' u^{\otimes2}(e_a\otimes e_b)=\sum_{ij}\beta_{ij}e_j\otimes e_i\otimes u_{ia}u_{jb}\quad,\quad u^{\otimes2}\Sigma'(e_a\otimes e_b)=\beta_{ab}\sum_{ij}e_j\otimes e_i\otimes u_{jb}u_{ia}$$

Thus $\Sigma'\in End(u^{\otimes2})$ is equivalent to the relations in the statement. As for the maps associated to the basic crossing with other colorings, these produce the same relations, because the entries of $\bar{u}=J^{-1}uJ$ are, up to signs, the entries of $u$, with the pairs being preserved.
\end{proof}

Here is a table summarizing the situation, with the quantum groups which appear in each box being those associated to the categories $P_2$ and $NC_2$:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
&$q=1$&$q=-1$\\
\hline
$\varepsilon=1$&$O_N\subset O_N^+$&$O_N'\subset O_N^+$\\
\hline
$\varepsilon=-1$&$Sp_N\subset Sp_N^+$&$Sp_N'\subset Sp_N^+$\\
\hline
\end{tabular}
\end{center}

We call $Sp_N'$ the twisted symplectic group. This quantum group is a particular case of the toral deformations of Rieffel \cite{rie} and Wang \cite{wa0}, and at $N=4$ it appears in \cite{lpr}. In terms of the decomposition of $u$ into blocks of size 2, according to the pairs, the relations defining $Sp_N'$ state that the entries of 2 distinct blocks which are on the same row or column of blocks anticommute, and that all the other pairs of entries commute. Thus, $Sp_N'$ is a symplectic analogue of $O_N'$, with the blocks of size 2 in the place of the usual coordinates. By Theorem \ref{t53}, this quantum group has the same fusion rules as $Sp_N$, and its Haar integration is given by the Weingarten formula of $Sp_N$, with signs. At $N=2$ there is only one pair, and we obtain $Sp_2'=Sp_2=SU_2$. For $N\geq4$ the quantum group $Sp_N'$ is not classical, as we will see in section 10.

Let us mention as well that in the unitary case, where the colors matter, see \cite{twe}, the situation is similar. At $\varepsilon=1$ the category $\mathcal P_2$ of the pairings which match the colors produces $U_N$ at $q=1$, and its twist $U_N'$ at $q=-1$. At $\varepsilon=-1$ and $q=1$ we obtain $U_N$ again, as explained at the end of section 3, and at $q=-1$ we obtain a twist of $U_N$ which is different from $U_N'$, the anticommutation relations being those from Theorem \ref{t54} (4). As for the noncrossing pairings which match the colors, these produce the quantum group $U_N^+$, for any $q,\varepsilon$.
\section{Small Gram and Weingarten matrices}

We work out here the Gram and Weingarten matrices of small order, for the categories of pairings, and we use them for some explicit computations. We recall from Theorem \ref{t53} that, for the pairings of $2n$ points, the Gram matrix is as follows:
$$G_{2n,N}(\pi,\sigma)=\varepsilon^n(\varepsilon N)^{|\pi\vee\sigma|}$$

On 2 points there is only one pairing, the Gram matrix is the number $N$, and the Weingarten matrix is the number $1/N$. Since the sign $q^{n(i)+n(j)}$ is trivial on the nonzero terms, the integrals are as follows, at $\varepsilon=1$ and at $\varepsilon=-1$ respectively, with $J_{ij}$ being the entries of the matrix $J$:
$$\int_Gu_{i_1j_1}u_{i_2j_2}=\frac{1}{N}\,\delta_{i_1i_2}\delta_{j_1j_2}\quad,\quad\int_Gu_{i_1j_1}u_{i_2j_2}=\frac{1}{N}\,J_{i_2i_1}J_{j_2j_1}$$

In particular we have $\int u_{11}^2=1/N$ at $\varepsilon=1$, and $\int u_{11}u_{22}=1/N$ at $\varepsilon=-1$, where $u_{22}=u_{11}^*$. On 4 points now, there are 3 pairings, shown in Figure \ref{f4}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,0) .. controls (0,0.35) and (0.4,0.35) .. (0.4,0);
\draw[qblue,line width=1pt] (0.8,0) .. controls (0.8,0.35) and (1.2,0.35) .. (1.2,0);
\fill[black!75] (0,0) circle[radius=1.5pt];\fill[black!75] (0.4,0) circle[radius=1.5pt];\fill[black!75] (0.8,0) circle[radius=1.5pt];\fill[black!75] (1.2,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (0.6,-0.35) {$1$};
\draw[qblue,line width=1pt] (3.2,0) .. controls (3.2,0.84) and (4.4,0.84) .. (4.4,0);
\draw[qblue,line width=1pt] (3.6,0) .. controls (3.6,0.35) and (4,0.35) .. (4,0);
\fill[black!75] (3.2,0) circle[radius=1.5pt];\fill[black!75] (3.6,0) circle[radius=1.5pt];\fill[black!75] (4,0) circle[radius=1.5pt];\fill[black!75] (4.4,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (3.8,-0.35) {$2$};
\draw[qgold,line width=1pt] (6.4,0) .. controls (6.4,0.6) and (7.2,0.6) .. (7.2,0);
\draw[qgold,line width=1pt] (6.8,0) .. controls (6.8,0.6) and (7.6,0.6) .. (7.6,0);
\fill[black!75] (6.4,0) circle[radius=1.5pt];\fill[black!75] (6.8,0) circle[radius=1.5pt];\fill[black!75] (7.2,0) circle[radius=1.5pt];\fill[black!75] (7.6,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (7,-0.35) {$3$};
\end{tikzpicture}
\caption{The $3$ pairings of $4$ points, in the order used for the matrices below. The pairings $1,2$ are noncrossing, and the pairing $3$ has $1$ crossing.}\label{f4}
\end{figure}

Any 2 distinct pairings of 4 points have a supremum with 1 block, and so the Gram matrix has $N^2$ on the diagonal, and $\varepsilon N$ outside it. By inverting, we obtain:
$$G_{4N}=\begin{pmatrix}N^2&\varepsilon N&\varepsilon N\\ \varepsilon N&N^2&\varepsilon N\\ \varepsilon N&\varepsilon N&N^2\end{pmatrix}\quad,\quad W_{4N}=\frac{1}{N(N-\varepsilon)(N+2\varepsilon)}\begin{pmatrix}N+\varepsilon&-\varepsilon&-\varepsilon\\-\varepsilon&N+\varepsilon&-\varepsilon\\-\varepsilon&-\varepsilon&N+\varepsilon\end{pmatrix}$$

At $\varepsilon=1$ these are the well-known matrices for the orthogonal group, and at $\varepsilon=-1$ we obtain those for the symplectic group, in agreement with \cite{csn}, the general principle being that the Weingarten function of $Sp_N$ is the one of $O_N$ evaluated at $-N$, up to signs. Observe the pole at $N=2$ when $\varepsilon=-1$, which corresponds to the fact that for the group $SU_2$ the vectors associated to the 3 pairings are linearly dependent. At this value the Weingarten matrix is the pseudo-inverse of the Gram matrix, which has $1/9$ on the diagonal, and $-1/18$ outside it. In the free case only the pairings $1,2$ are left, the Gram matrix is the upper left corner of the above one, and we obtain:
$$G_{4N}^+=\begin{pmatrix}N^2&\varepsilon N\\ \varepsilon N&N^2\end{pmatrix}\quad,\quad W_{4N}^+=\frac{1}{N(N^2-1)}\begin{pmatrix}N&-\varepsilon\\-\varepsilon&N\end{pmatrix}$$

Let us do now some computations. According to the Weingarten formula, an integral of a product of 4 coordinates is obtained by forming the vectors $\delta(i),\delta(j)$, whose entries are the Kronecker symbols of the row and column indices, with respect to the 3 pairings, then by computing $\delta(i)^tW_{4N}\delta(j)$, and finally by multiplying by the sign $q^{n(i)+n(j)}$. Here are 3 examples, at $\varepsilon=1$, with the Kronecker symbols being the usual ones:

\medskip

(1) For the integral of $u_{11}^4$ all the Kronecker symbols are equal to $1$, the sign is trivial, and we obtain the sum of the entries of the Weingarten matrix. Thus we have:
$$\int_{O_N}u_{11}^4=\int_{O_N'}u_{11}^4=\frac{3}{N(N+2)}\quad,\quad\int_{O_N^+}u_{11}^4=\frac{2}{N(N+1)}$$

(2) For the integral of $u_{11}u_{22}u_{12}u_{21}$ the row indices are $i=(1,2,1,2)$, which fit only with the pairing $3$, and the column indices are $j=(1,2,2,1)$, which fit only with the pairing $2$. Thus we obtain the corresponding entry of the Weingarten matrix. At $q=-1$ we have $n(i)=3$ and $n(j)=2$, so the sign is $-1$. As for the free case, here the pairing $3$ is not available, and the integral vanishes. Thus, we have 3 different answers, for our 3 quantum groups:
$$\int_Gu_{11}u_{22}u_{12}u_{21}=\frac{-1}{N(N-1)(N+2)}\ ,\ \frac{1}{N(N-1)(N+2)}\ ,\ 0\qquad(G=O_N,O_N',O_N^+)$$

(3) For the integral of $u_{11}^2u_{22}^2$ both multi-indices are $(1,1,2,2)$, which fit only with the pairing $1$, and the sign is trivial. Thus we obtain a diagonal entry of the Weingarten matrix:
$$\int_{O_N}u_{11}^2u_{22}^2=\int_{O_N'}u_{11}^2u_{22}^2=\frac{N+1}{N(N-1)(N+2)}\quad,\quad\int_{O_N^+}u_{11}^2u_{22}^2=\frac{1}{N^2-1}$$

\medskip

At $\varepsilon=-1$ the computations are similar, with the symplectic Kronecker symbols. Consider for instance the multi-index $i=(1,2,1,2)$. With respect to the pairings $1,2,3$, the symplectic Kronecker symbols are the numbers $J_{21}J_{21}=1$, then $J_{21}J_{12}=-1$, and then $-J_{11}J_{22}=0$, so we have $\delta(i)=(1,-1,0)$. Similarly, for $i=(1,1,2,2)$ we obtain $\delta(i)=(0,1,-1)$, the last sign coming from the crossing. Since $u_{22}=u_{11}^*$, we obtain in this way the following formulae:
$$\int_{Sp_N}|u_{11}|^4=\int_{Sp_N'}|u_{11}|^4=\frac{2}{N(N+1)}$$
$$\int_{Sp_N^+}u_{11}u_{11}^*u_{11}u_{11}^*=\frac{2}{N(N+1)}\quad,\quad\int_{Sp_N^+}u_{11}u_{11}u_{11}^*u_{11}^*=\frac{1}{N^2-1}$$

Observe that in the free case the 2 integrals are different when $N\geq4$, the variable $u_{11}$ being not normal. With $N\to\infty$, and after multiplying by $N^2$, we obtain the numbers $2$ and $1$, which are the corresponding moments of a circular variable. We will be back to this in section 8. Summarizing, the moments of order 4 of the coordinate $u_{11}$, and their limits after multiplication by $N^2$, are as follows, with the moment in the free symplectic case being the first one above:
\begin{center}
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{|l|l|l|}
\hline
Quantum groups&Moment of order 4&Limit\\
\hline
$O_N,O_N'$&$\frac{3}{N(N+2)}$&$3$\\
\hline
$O_N^+$&$\frac{2}{N(N+1)}$&$2$\\
\hline
$Sp_N,Sp_N',Sp_N^+$&$\frac{2}{N(N+1)}$&$2$\\
\hline
\end{tabular}
\end{center}

Let us go now to 6 points. Here there are 15 pairings, shown in Figure \ref{f6}, with the first 5 of them being the noncrossing ones, ordered according to their Dyck paths.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,-0) .. controls (0,0.29) and (0.3,0.29) .. (0.3,-0);
\draw[qblue,line width=1pt] (0.6,-0) .. controls (0.6,0.29) and (0.9,0.29) .. (0.9,-0);
\draw[qblue,line width=1pt] (1.2,-0) .. controls (1.2,0.29) and (1.5,0.29) .. (1.5,-0);
\fill[black!75] (0,-0) circle[radius=1.5pt];\fill[black!75] (0.3,-0) circle[radius=1.5pt];\fill[black!75] (0.6,-0) circle[radius=1.5pt];\fill[black!75] (0.9,-0) circle[radius=1.5pt];\fill[black!75] (1.2,-0) circle[radius=1.5pt];\fill[black!75] (1.5,-0) circle[radius=1.5pt];
\node[font=\scriptsize] at (0.75,-0.33) {$1$};
\draw[qblue,line width=1pt] (2.6,-0) .. controls (2.6,0.29) and (2.9,0.29) .. (2.9,-0);
\draw[qblue,line width=1pt] (3.2,-0) .. controls (3.2,0.66) and (4.1,0.66) .. (4.1,-0);
\draw[qblue,line width=1pt] (3.5,-0) .. controls (3.5,0.29) and (3.8,0.29) .. (3.8,-0);
\fill[black!75] (2.6,-0) circle[radius=1.5pt];\fill[black!75] (2.9,-0) circle[radius=1.5pt];\fill[black!75] (3.2,-0) circle[radius=1.5pt];\fill[black!75] (3.5,-0) circle[radius=1.5pt];\fill[black!75] (3.8,-0) circle[radius=1.5pt];\fill[black!75] (4.1,-0) circle[radius=1.5pt];
\node[font=\scriptsize] at (3.35,-0.33) {$2$};
\draw[qblue,line width=1pt] (5.2,-0) .. controls (5.2,0.66) and (6.1,0.66) .. (6.1,-0);
\draw[qblue,line width=1pt] (5.5,-0) .. controls (5.5,0.29) and (5.8,0.29) .. (5.8,-0);
\draw[qblue,line width=1pt] (6.4,-0) .. controls (6.4,0.29) and (6.7,0.29) .. (6.7,-0);
\fill[black!75] (5.2,-0) circle[radius=1.5pt];\fill[black!75] (5.5,-0) circle[radius=1.5pt];\fill[black!75] (5.8,-0) circle[radius=1.5pt];\fill[black!75] (6.1,-0) circle[radius=1.5pt];\fill[black!75] (6.4,-0) circle[radius=1.5pt];\fill[black!75] (6.7,-0) circle[radius=1.5pt];
\node[font=\scriptsize] at (5.95,-0.33) {$3$};
\draw[qblue,line width=1pt] (7.8,-0) .. controls (7.8,1.03) and (9.3,1.03) .. (9.3,-0);
\draw[qblue,line width=1pt] (8.1,-0) .. controls (8.1,0.29) and (8.4,0.29) .. (8.4,-0);
\draw[qblue,line width=1pt] (8.7,-0) .. controls (8.7,0.29) and (9,0.29) .. (9,-0);
\fill[black!75] (7.8,-0) circle[radius=1.5pt];\fill[black!75] (8.1,-0) circle[radius=1.5pt];\fill[black!75] (8.4,-0) circle[radius=1.5pt];\fill[black!75] (8.7,-0) circle[radius=1.5pt];\fill[black!75] (9,-0) circle[radius=1.5pt];\fill[black!75] (9.3,-0) circle[radius=1.5pt];
\node[font=\scriptsize] at (8.55,-0.33) {$4$};
\draw[qblue,line width=1pt] (10.4,-0) .. controls (10.4,1.03) and (11.9,1.03) .. (11.9,-0);
\draw[qblue,line width=1pt] (10.7,-0) .. controls (10.7,0.66) and (11.6,0.66) .. (11.6,-0);
\draw[qblue,line width=1pt] (11,-0) .. controls (11,0.29) and (11.3,0.29) .. (11.3,-0);
\fill[black!75] (10.4,-0) circle[radius=1.5pt];\fill[black!75] (10.7,-0) circle[radius=1.5pt];\fill[black!75] (11,-0) circle[radius=1.5pt];\fill[black!75] (11.3,-0) circle[radius=1.5pt];\fill[black!75] (11.6,-0) circle[radius=1.5pt];\fill[black!75] (11.9,-0) circle[radius=1.5pt];
\node[font=\scriptsize] at (11.15,-0.33) {$5$};
\draw[qgold,line width=1pt] (0,-1.75) .. controls (0,-1.46) and (0.3,-1.46) .. (0.3,-1.75);
\draw[qgold,line width=1pt] (0.6,-1.75) .. controls (0.6,-1.28) and (1.2,-1.28) .. (1.2,-1.75);
\draw[qgold,line width=1pt] (0.9,-1.75) .. controls (0.9,-1.28) and (1.5,-1.28) .. (1.5,-1.75);
\fill[black!75] (0,-1.75) circle[radius=1.5pt];\fill[black!75] (0.3,-1.75) circle[radius=1.5pt];\fill[black!75] (0.6,-1.75) circle[radius=1.5pt];\fill[black!75] (0.9,-1.75) circle[radius=1.5pt];\fill[black!75] (1.2,-1.75) circle[radius=1.5pt];\fill[black!75] (1.5,-1.75) circle[radius=1.5pt];
\node[font=\scriptsize] at (0.75,-2.08) {$6$};
\draw[qgold,line width=1pt] (2.6,-1.75) .. controls (2.6,-1.28) and (3.2,-1.28) .. (3.2,-1.75);
\draw[qgold,line width=1pt] (2.9,-1.75) .. controls (2.9,-1.28) and (3.5,-1.28) .. (3.5,-1.75);
\draw[qgold,line width=1pt] (3.8,-1.75) .. controls (3.8,-1.46) and (4.1,-1.46) .. (4.1,-1.75);
\fill[black!75] (2.6,-1.75) circle[radius=1.5pt];\fill[black!75] (2.9,-1.75) circle[radius=1.5pt];\fill[black!75] (3.2,-1.75) circle[radius=1.5pt];\fill[black!75] (3.5,-1.75) circle[radius=1.5pt];\fill[black!75] (3.8,-1.75) circle[radius=1.5pt];\fill[black!75] (4.1,-1.75) circle[radius=1.5pt];
\node[font=\scriptsize] at (3.35,-2.08) {$7$};
\draw[qgold,line width=1pt] (5.2,-1.75) .. controls (5.2,-1.28) and (5.8,-1.28) .. (5.8,-1.75);
\draw[qgold,line width=1pt] (5.5,-1.75) .. controls (5.5,-1.09) and (6.4,-1.09) .. (6.4,-1.75);
\draw[qgold,line width=1pt] (6.1,-1.75) .. controls (6.1,-1.28) and (6.7,-1.28) .. (6.7,-1.75);
\fill[black!75] (5.2,-1.75) circle[radius=1.5pt];\fill[black!75] (5.5,-1.75) circle[radius=1.5pt];\fill[black!75] (5.8,-1.75) circle[radius=1.5pt];\fill[black!75] (6.1,-1.75) circle[radius=1.5pt];\fill[black!75] (6.4,-1.75) circle[radius=1.5pt];\fill[black!75] (6.7,-1.75) circle[radius=1.5pt];
\node[font=\scriptsize] at (5.95,-2.08) {$8$};
\draw[qgold,line width=1pt] (7.8,-1.75) .. controls (7.8,-1.28) and (8.4,-1.28) .. (8.4,-1.75);
\draw[qgold,line width=1pt] (8.1,-1.75) .. controls (8.1,-0.91) and (9.3,-0.91) .. (9.3,-1.75);
\draw[qgold,line width=1pt] (8.7,-1.75) .. controls (8.7,-1.46) and (9,-1.46) .. (9,-1.75);
\fill[black!75] (7.8,-1.75) circle[radius=1.5pt];\fill[black!75] (8.1,-1.75) circle[radius=1.5pt];\fill[black!75] (8.4,-1.75) circle[radius=1.5pt];\fill[black!75] (8.7,-1.75) circle[radius=1.5pt];\fill[black!75] (9,-1.75) circle[radius=1.5pt];\fill[black!75] (9.3,-1.75) circle[radius=1.5pt];
\node[font=\scriptsize] at (8.55,-2.08) {$9$};
\draw[qgold,line width=1pt] (10.4,-1.75) .. controls (10.4,-0.91) and (11.6,-0.91) .. (11.6,-1.75);
\draw[qgold,line width=1pt] (10.7,-1.75) .. controls (10.7,-1.46) and (11,-1.46) .. (11,-1.75);
\draw[qgold,line width=1pt] (11.3,-1.75) .. controls (11.3,-1.28) and (11.9,-1.28) .. (11.9,-1.75);
\fill[black!75] (10.4,-1.75) circle[radius=1.5pt];\fill[black!75] (10.7,-1.75) circle[radius=1.5pt];\fill[black!75] (11,-1.75) circle[radius=1.5pt];\fill[black!75] (11.3,-1.75) circle[radius=1.5pt];\fill[black!75] (11.6,-1.75) circle[radius=1.5pt];\fill[black!75] (11.9,-1.75) circle[radius=1.5pt];
\node[font=\scriptsize] at (11.15,-2.08) {$10$};
\draw[qgold,line width=1pt] (0,-3.5) .. controls (0,-2.84) and (0.9,-2.84) .. (0.9,-3.5);
\draw[qgold,line width=1pt] (0.3,-3.5) .. controls (0.3,-2.84) and (1.2,-2.84) .. (1.2,-3.5);
\draw[qgold,line width=1pt] (0.6,-3.5) .. controls (0.6,-2.84) and (1.5,-2.84) .. (1.5,-3.5);
\fill[black!75] (0,-3.5) circle[radius=1.5pt];\fill[black!75] (0.3,-3.5) circle[radius=1.5pt];\fill[black!75] (0.6,-3.5) circle[radius=1.5pt];\fill[black!75] (0.9,-3.5) circle[radius=1.5pt];\fill[black!75] (1.2,-3.5) circle[radius=1.5pt];\fill[black!75] (1.5,-3.5) circle[radius=1.5pt];
\node[font=\scriptsize] at (0.75,-3.83) {$11$};
\draw[qgold,line width=1pt] (2.6,-3.5) .. controls (2.6,-2.84) and (3.5,-2.84) .. (3.5,-3.5);
\draw[qgold,line width=1pt] (2.9,-3.5) .. controls (2.9,-2.66) and (4.1,-2.66) .. (4.1,-3.5);
\draw[qgold,line width=1pt] (3.2,-3.5) .. controls (3.2,-3.03) and (3.8,-3.03) .. (3.8,-3.5);
\fill[black!75] (2.6,-3.5) circle[radius=1.5pt];\fill[black!75] (2.9,-3.5) circle[radius=1.5pt];\fill[black!75] (3.2,-3.5) circle[radius=1.5pt];\fill[black!75] (3.5,-3.5) circle[radius=1.5pt];\fill[black!75] (3.8,-3.5) circle[radius=1.5pt];\fill[black!75] (4.1,-3.5) circle[radius=1.5pt];
\node[font=\scriptsize] at (3.35,-3.83) {$12$};
\draw[qgold,line width=1pt] (5.2,-3.5) .. controls (5.2,-2.66) and (6.4,-2.66) .. (6.4,-3.5);
\draw[qgold,line width=1pt] (5.5,-3.5) .. controls (5.5,-3.03) and (6.1,-3.03) .. (6.1,-3.5);
\draw[qgold,line width=1pt] (5.8,-3.5) .. controls (5.8,-2.84) and (6.7,-2.84) .. (6.7,-3.5);
\fill[black!75] (5.2,-3.5) circle[radius=1.5pt];\fill[black!75] (5.5,-3.5) circle[radius=1.5pt];\fill[black!75] (5.8,-3.5) circle[radius=1.5pt];\fill[black!75] (6.1,-3.5) circle[radius=1.5pt];\fill[black!75] (6.4,-3.5) circle[radius=1.5pt];\fill[black!75] (6.7,-3.5) circle[radius=1.5pt];
\node[font=\scriptsize] at (5.95,-3.83) {$13$};
\draw[qgold,line width=1pt] (7.8,-3.5) .. controls (7.8,-2.47) and (9.3,-2.47) .. (9.3,-3.5);
\draw[qgold,line width=1pt] (8.1,-3.5) .. controls (8.1,-3.03) and (8.7,-3.03) .. (8.7,-3.5);
\draw[qgold,line width=1pt] (8.4,-3.5) .. controls (8.4,-3.03) and (9,-3.03) .. (9,-3.5);
\fill[black!75] (7.8,-3.5) circle[radius=1.5pt];\fill[black!75] (8.1,-3.5) circle[radius=1.5pt];\fill[black!75] (8.4,-3.5) circle[radius=1.5pt];\fill[black!75] (8.7,-3.5) circle[radius=1.5pt];\fill[black!75] (9,-3.5) circle[radius=1.5pt];\fill[black!75] (9.3,-3.5) circle[radius=1.5pt];
\node[font=\scriptsize] at (8.55,-3.83) {$14$};
\draw[qgold,line width=1pt] (10.4,-3.5) .. controls (10.4,-2.66) and (11.6,-2.66) .. (11.6,-3.5);
\draw[qgold,line width=1pt] (10.7,-3.5) .. controls (10.7,-2.66) and (11.9,-2.66) .. (11.9,-3.5);
\draw[qgold,line width=1pt] (11,-3.5) .. controls (11,-3.21) and (11.3,-3.21) .. (11.3,-3.5);
\fill[black!75] (10.4,-3.5) circle[radius=1.5pt];\fill[black!75] (10.7,-3.5) circle[radius=1.5pt];\fill[black!75] (11,-3.5) circle[radius=1.5pt];\fill[black!75] (11.3,-3.5) circle[radius=1.5pt];\fill[black!75] (11.6,-3.5) circle[radius=1.5pt];\fill[black!75] (11.9,-3.5) circle[radius=1.5pt];
\node[font=\scriptsize] at (11.15,-3.83) {$15$};
\end{tikzpicture}
\caption{The $15$ pairings of $6$ points, in the order used for the matrices below. The pairings $1,\ldots,5$, in blue, are the noncrossing ones, and the pairings $6,\ldots,15$, in gold, are those having crossings.}\label{f6}
\end{figure}

The supremum of 2 pairings of 6 points can have $1,2,3$ blocks, and by counting these blocks we obtain the following matrix, with the lines separating the noncrossing pairings:
$$\setlength{\arraycolsep}{3.6pt}L=\left(\begin{array}{ccccc|cccccccccc}
3&2&2&1&2&2&2&1&1&1&1&1&1&1&2\\
2&3&1&2&1&2&1&1&2&1&2&1&2&1&1\\
2&1&3&2&1&1&2&1&1&2&2&2&1&1&1\\
1&2&2&3&2&1&1&1&2&2&1&1&1&2&1\\
2&1&1&2&3&1&1&2&1&1&2&1&1&2&2\\\hline
2&2&1&1&1&3&1&2&1&2&1&2&1&2&1\\
2&1&2&1&1&1&3&2&2&1&1&1&2&2&1\\
1&1&1&1&2&2&2&3&2&2&2&1&1&1&1\\
1&2&1&2&1&1&2&2&3&1&1&2&1&1&2\\
1&1&2&2&1&2&1&2&1&3&1&1&2&1&2\\
1&2&2&1&2&1&1&2&1&1&3&2&2&1&1\\
1&1&2&1&1&2&1&1&2&1&2&3&1&2&2\\
1&2&1&1&1&1&2&1&1&2&2&1&3&2&2\\
1&1&1&2&2&2&2&1&1&1&1&2&2&3&1\\
2&1&1&1&2&1&1&1&2&2&1&2&2&1&3
\end{array}\right)$$

In terms of this matrix, the Gram matrix is $G_{6N}=\varepsilon(\varepsilon N)^L$, with the exponent being taken entrywise. That is, we have $N^3$ on the diagonal, $\varepsilon N^2$ at the positions marked $2$, and $N$ at the positions marked $1$. Observe that each row contains one $3$, then 6 times $2$, and 8 times $1$, so that the sum on each row is $N^3+6\varepsilon N^2+8N=N(N+2\varepsilon)(N+4\varepsilon)$. Regarding the Weingarten matrix, this has the same structure, with only 3 different entries:

\begin{proposition}\label{p15}
The Weingarten matrix for the pairings of $6$ points, in the classical and twisted cases, has the numbers $a,b,c$ at the positions marked $3,2,1$ in the above matrix, where
$$a=\frac{N^2+3\varepsilon N-2}{d}\quad,\quad b=\frac{-\varepsilon(N+2\varepsilon)}{d}\quad,\quad c=\frac{2}{d}$$
with $d=N(N-\varepsilon)(N-2\varepsilon)(N+2\varepsilon)(N+4\varepsilon)$, assumed to be nonzero. The sum on each row is $1/(N(N+2\varepsilon)(N+4\varepsilon))$.
\end{proposition}

\begin{proof}
At $\varepsilon=1$ these are the well-known values of the Weingarten function of the orthogonal group, see \cite{cma,csn}, and the result at $\varepsilon=-1$ follows from this, via $N\to-N$, because we have $G_{6N}^\varepsilon=\varepsilon G_{6,\varepsilon N}^1$. As for the last assertion, this follows from the computation of the sums on the rows of the Gram matrix, or directly, from $a+6b+8c=(N-\varepsilon)(N-2\varepsilon)/d$.
\end{proof}

As an illustration, the integral of $u_{11}^6$ over $O_N$ is the sum of all the entries of the Weingarten matrix, and so is the number $15/(N(N+2)(N+4))$. Similarly, at $\varepsilon=-1$ the poles of the Weingarten matrix are at $N=2,4$, where the 15 vectors are linearly dependent, the fixed point spaces of order 6 of the groups $SU_2$ and $Sp_4$ having dimensions 5 and 14.

In the free case, the Gram matrix is the upper left corner of size 5 of the above matrix, and its inverse is no longer given by 3 numbers. The result here is as follows:

\begin{proposition}\label{p55}
The Weingarten matrix for the noncrossing pairings of $6$ points is
$$W_{6N}^+=\frac{1}{N(N^2-1)(N^2-2)}\begin{pmatrix}
N^2&-\varepsilon N&-\varepsilon N&2&-\varepsilon N\\
-\varepsilon N&N^2-1&1&-\varepsilon N&1\\
-\varepsilon N&1&N^2-1&-\varepsilon N&1\\
2&-\varepsilon N&-\varepsilon N&N^2&-\varepsilon N\\
-\varepsilon N&1&1&-\varepsilon N&N^2-1
\end{pmatrix}$$
with the rows and columns being indexed by the pairings $1,\ldots,5$ from Figure \ref{f6}.
\end{proposition}

\begin{proof}
This can be checked by multiplying with the Gram matrix, whose entries are $N^3$ on the diagonal, and $\varepsilon N^2$ and $N$ outside it, according to the upper left corner of $L$.
\end{proof}

As an illustration, at $\varepsilon=1$ the sum of all the entries of the above matrix of polynomials is $5N^2-12N+7=(N-1)(5N-7)$, and so we obtain the following formula:
$$\int_{O_N^+}u_{11}^6=\frac{5N-7}{N(N+1)(N^2-2)}$$

Finally, here is an example beyond the pairings. For the hyperoctahedral group $H_N$, which is easy, coming from the partitions with even blocks, the fixed vectors of order 4 are indexed by the 3 pairings, and by the partition having 1 block, and we obtain:
$$G_{4N}=\begin{pmatrix}N^2&N&N&N\\ N&N^2&N&N\\ N&N&N^2&N\\ N&N&N&N\end{pmatrix}\quad,\quad W_{4N}=\frac{1}{N(N-1)}\begin{pmatrix}1&0&0&-1\\ 0&1&0&-1\\ 0&0&1&-1\\ -1&-1&-1&N+2\end{pmatrix}$$

The sum of all the entries of the Weingarten matrix is $1/N$, in agreement with the fact that the coordinate $u_{11}$ takes the values $\pm1$ with probability $1/N$, and vanishes otherwise. The program matrices.py checks all the matrices and integrals in this section, in an exact way.

\section{Gram determinants and contributions}

We discuss now the analytic aspects of the super-easy quantum groups, in the spirit of \cite{bsp}. We begin with the Gram determinants. These are of interest in connection with the Weingarten formula, because their zeros are the values of $N$ where the Weingarten matrix is no longer an inverse, and their factors are the denominators of its entries. As a first example, for the 3 pairings of 4 points, the determinant of the Gram matrix from section 5 is as follows, and its zeros are indeed the poles of the Weingarten matrix found there:
$$\det\begin{pmatrix}N^2&\varepsilon N&\varepsilon N\\ \varepsilon N&N^2&\varepsilon N\\ \varepsilon N&\varepsilon N&N^2\end{pmatrix}=N^3(N-\varepsilon)^2(N+2\varepsilon)$$

In general, let us start with an observation, which reduces the problem to the easy case:

\begin{proposition}\label{pgr}
Let $G=G_D^{q\varepsilon}$ be a super-easy quantum group, and consider the Gram matrix $G_{kN}$ of the vectors $\xi_\pi=T_\pi^{q\varepsilon}$, with $\pi\in D(k)$.
\begin{enumerate}
\item We have $G_{kN}(\pi,\sigma)=\varepsilon^{|\sigma|}(\varepsilon N)^{|\pi\vee\sigma|}$, with no dependence on the parameter $q$.

\item At $\varepsilon=1$ this is the Gram matrix $N^{|\pi\vee\sigma|}$ of the easy quantum group associated to $D$.

\item At $\varepsilon=-1$, where $D$ consists of pairings and $k=2n$, this is $(-1)^n$ times the Gram matrix of the easy quantum group associated to $D$, with $N$ replaced by $-N$.
\end{enumerate}
\end{proposition}

\begin{proof}
This follows from Proposition \ref{p13}, which applies by Theorem \ref{t52}. In (3) we have used the fact that a pairing of $2n$ points has $n$ blocks.
\end{proof}

Thus, the various formulae for the Gram determinants of the easy quantum groups, from \cite{bcu,cma,dfr,dgg,gra,zju} and related papers, apply to the present setting, as such for the twists, and with the substitution $N\to-N$ for the symplectic quantum groups. Let us work out the case of the categories of pairings $P_2$ and $NC_2$, with no colors. Here the Gram matrix for the pairings of $2n$ points is as follows, with $q$ playing no role:
$$G_{2n,N}^\varepsilon(\pi,\sigma)=\varepsilon^n(\varepsilon N)^{|\pi\vee\sigma|}$$

In order to compute the determinants, we denote by $f^\lambda$ the number of standard tableaux of a Young diagram $\lambda$, by $2\lambda$ the diagram obtained by doubling the rows of $\lambda$, and by $(i,j)$ the box of $\lambda$ on the row $i$ and the column $j$. Also, we use the monic Chebycheff polynomials, given by $U_0=1$, $U_1=x$ and $U_{h+1}=xU_h-U_{h-1}$. The result is as follows:

\begin{proposition}\label{p81}
The Gram determinants for the pairings of $2n$ points are as follows:
\begin{enumerate}
\item For the quantum groups $O_N,O_N'$ the determinant is
$$\prod_{\lambda\vdash n}\prod_{(i,j)\in\lambda}(N+2j-i-1)^{f^{2\lambda}}$$
and so the corresponding vectors are linearly independent precisely when $N\geq n$.

\item For the quantum groups $Sp_N,Sp_N'$ the determinant is
$$\prod_{\lambda\vdash n}\prod_{(i,j)\in\lambda}(N+i-2j+1)^{f^{2\lambda}}$$
and so the corresponding vectors are linearly independent precisely when $N\geq2n$.

\item For the quantum groups $O_N^+,Sp_N^+$ the determinant is the meander determinant
$$\prod_{h=1}^nU_h(N)^{E_{nh}-E_{n,h+1}}\quad,\quad E_{nh}=\binom{2n}{n-h}-\binom{2n}{n-h-1}$$
and so the corresponding vectors are linearly independent for any $N\geq2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) This is the formula of Collins-Matsumoto \cite{cma} and Zinn-Justin \cite{zju} for the orthogonal group, the Gram matrix being the same for the twist. The determinant vanishes when $N=i+1-2j$ for a box of a diagram with $n$ boxes, and the biggest such number is $n-1$.

(2) The Gram matrix here is $(-1)^n$ times the Gram matrix in (1), evaluated at $-N$. Since the number of pairings is the sum of the numbers $f^{2\lambda}$, the sign coming from the size of the matrix is $(-1)^{ns}$, with $s$ being the number of pairings. On the other hand, each product over the boxes of a diagram in the formula in (1), evaluated at $-N$, is $(-1)^n$ times the corresponding product in (2), and the total sign is $(-1)^{ns}$ too. Thus the signs cancel, and we obtain the formula in the statement. The determinant vanishes when $N=2j-i-1$ for a box of a diagram with $n$ boxes, and with $N$ being even, the biggest such number is $2n-2$.

(3) For $O_N^+$ this is the meander determinant formula of Di Francesco, Golinelli and Guitter \cite{dfr,dgg}. For $Sp_N^+$ the Gram matrix is conjugate to the one for $O_N^+$ by a diagonal matrix of signs, as explained in Theorem \ref{t42} (3), and so the determinant is the same.
\end{proof}

The above formulae can be refined, by assigning to each pairing its own factor, as in \cite{bcu,gra}. Let us first explain the construction in the classical case. A pairing $\pi\in P_2(2n)$ can be regarded as an involution of $\{1,\ldots,2n\}$ without fixed points, and so as a word of length $2n$. By applying the Robinson-Schensted insertion to this word we obtain a standard tableau, whose shape has columns of even length. By transposing this shape, and then by halving its rows, we obtain a Young diagram having $n$ boxes, that we denote by $\lambda(\pi)$.

In the free case, we call arches the strings of a noncrossing pairing $\pi\in NC_2(2n)$, and we call depth of an arch $A$ the number $d(A)$ of arches which contain it, with $A$ itself being counted. Also, we associate to $\pi$ its Dyck path, obtained by reading the points from left to right, with an up step when an arch opens, and with a down step when an arch closes. We write $\pi\leq\sigma$ when the Dyck path of $\pi$ is below the Dyck path of $\sigma$. With these conventions, we have:

\begin{theorem}\label{tco}
The Gram determinants for the pairings of $2n$ points are products of contributions of the pairings, as follows:
\begin{enumerate}
\item For the quantum groups $O_N,O_N',Sp_N,Sp_N'$, each pairing $\pi\in P_2(2n)$ contributes with the following number, which depends only on the parity $\varepsilon$:
$$c_\pi^\varepsilon(N)=\prod_{(i,j)\in\lambda(\pi)}\big(N+\varepsilon(2j-i-1)\big)$$

\item For the quantum groups $O_N^+,Sp_N^+$, each noncrossing pairing $\pi\in NC_2(2n)$ contributes with the following number, with the product being over the arches of $\pi$:
$$c_\pi(N)=\prod_{A\in\pi}\frac{U_{d(A)}(N)}{U_{d(A)-1}(N)}$$

\item In the free case, the numbers $c_\pi(N)$ are the squared norms of the vectors obtained by orthogonalizing the vectors $\xi_\pi$, ordered in a way which is compatible with $\leq$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By the Robinson-Schensted correspondence, the involutions of $\{1,\ldots,2n\}$ correspond to the standard tableaux with $2n$ boxes, with the number of fixed points of the involution being the number of columns of odd length of the tableau, by a result of Sch\"utzenberger, see \cite{bei}. Thus, the number of pairings $\pi$ satisfying $\lambda(\pi)=\lambda$ is $f^{2\lambda}$, and the product of the numbers in the statement is the determinant from Proposition \ref{p81}, at $\varepsilon=1$ and at $\varepsilon=-1$.

(2,3) At $\varepsilon=1$ this is known from \cite{dfr,dgg,gra}. To be more precise, it is shown there that for any noncrossing pairing $\pi$ there is a vector of the form $w_\pi=\xi_\pi+\sum_{\sigma<\pi}b_{\pi\sigma}\xi_\sigma$, with these vectors being pairwise orthogonal, and with the square norm of $w_\pi$ being the number $c_\pi(N)$ in the statement. Since the passage from the vectors $\xi_\pi$ to the vectors $w_\pi$ is triangular, with $1$ on the diagonal, the vectors $w_\pi$ are those produced by the Gram-Schmidt procedure, without the normalization, and the determinant is the product of their squared norms. Now since the number of arches of depth $h$, over all the noncrossing pairings of $2n$ points, is the number $E_{nh}$ from Proposition \ref{p81}, this product is the meander determinant. At $\varepsilon=-1$ the Gram matrix is conjugate to the one at $\varepsilon=1$ by a diagonal matrix of signs, as explained in Theorem \ref{t42}, and so the orthogonalization procedure leads to the same squared norms.
\end{proof}

As an illustration, here are the contributions of the 3 pairings of 4 points, which correspond to the Young diagrams having 2 boxes, in the classical and twisted cases, and to the Dyck paths of length 4, in the free case:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|l|}
\hline
Quantum groups&$\{1,2\},\{3,4\}$&$\{1,3\},\{2,4\}$&$\{1,4\},\{2,3\}$\\
\hline
$O_N,O_N'$&$N(N-1)$&$N(N-1)$&$N(N+2)$\\
\hline
$Sp_N,Sp_N'$&$N(N+1)$&$N(N+1)$&$N(N-2)$\\
\hline
$O_N^+,Sp_N^+$&$N^2$&&$N^2-1$\\
\hline
\end{tabular}
\end{center}

On 6 points the situation is as follows. In the classical and twisted cases, there are 3 Young diagrams having 3 boxes, and the corresponding pairings from Figure \ref{f6}, along with their contributions, are as follows:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
Diagram&Pairings&Contribution\\
\hline
$(1,1,1)$&$1,6,7,8,11$&$N(N-\varepsilon)(N-2\varepsilon)$\\
\hline
$(2,1)$&$2,3,4,9,10,12,13,14,15$&$N(N-\varepsilon)(N+2\varepsilon)$\\
\hline
$(3)$&$5$&$N(N+2\varepsilon)(N+4\varepsilon)$\\
\hline
\end{tabular}
\end{center}

These contributions are the products of the numbers written in the boxes of the diagrams, as shown in Figure \ref{fyo}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=.8pt,fill=qblue!6] (0.00,-0.00) rectangle (1.25,-0.60);\node[font=\scriptsize] at (0.62,-0.30) {$N$};
\draw[qblue,line width=.8pt,fill=qblue!6] (0.00,-0.60) rectangle (1.25,-1.20);\node[font=\scriptsize] at (0.62,-0.90) {$N-\varepsilon$};
\draw[qblue,line width=.8pt,fill=qblue!6] (0.00,-1.20) rectangle (1.25,-1.80);\node[font=\scriptsize] at (0.62,-1.50) {$N-2\varepsilon$};
\node[font=\scriptsize] at (0.62,-2.2) {$(1,1,1)$};
\draw[qblue,line width=.8pt,fill=qblue!6] (3.40,-0.00) rectangle (4.65,-0.60);\node[font=\scriptsize] at (4.03,-0.30) {$N$};
\draw[qblue,line width=.8pt,fill=qblue!6] (4.65,-0.00) rectangle (5.90,-0.60);\node[font=\scriptsize] at (5.28,-0.30) {$N+2\varepsilon$};
\draw[qblue,line width=.8pt,fill=qblue!6] (3.40,-0.60) rectangle (4.65,-1.20);\node[font=\scriptsize] at (4.03,-0.90) {$N-\varepsilon$};
\node[font=\scriptsize] at (4.65,-2.2) {$(2,1)$};
\draw[qblue,line width=.8pt,fill=qblue!6] (8.10,-0.00) rectangle (9.35,-0.60);\node[font=\scriptsize] at (8.72,-0.30) {$N$};
\draw[qblue,line width=.8pt,fill=qblue!6] (9.35,-0.00) rectangle (10.60,-0.60);\node[font=\scriptsize] at (9.97,-0.30) {$N+2\varepsilon$};
\draw[qblue,line width=.8pt,fill=qblue!6] (10.60,-0.00) rectangle (11.85,-0.60);\node[font=\scriptsize] at (11.22,-0.30) {$N+4\varepsilon$};
\node[font=\scriptsize] at (9.97,-2.2) {$(3)$};
\end{tikzpicture}
\caption{The $3$ Young diagrams having $3$ boxes, with the number $N+\varepsilon(2j-i-1)$ written in the box $(i,j)$. The contribution of a pairing is the product of the numbers written in the boxes of its diagram.}\label{fyo}
\end{figure}

Thus the Gram determinant is $N^{15}(N-\varepsilon)^{14}(N-2\varepsilon)^5(N+2\varepsilon)^{10}(N+4\varepsilon)$, and its zeros are the poles of the Weingarten matrix from Proposition \ref{p15}. In the free case, the contributions of the 5 noncrossing pairings are shown in Figure \ref{fdy}, and their product is the meander determinant $N^5(N^2-1)^4(N^2-2)$, in agreement with Proposition \ref{p55}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,0) .. controls (0,0.29) and (0.3,0.29) .. (0.3,0);
\draw[qblue,line width=1pt] (0.6,0) .. controls (0.6,0.29) and (0.9,0.29) .. (0.9,0);
\draw[qblue,line width=1pt] (1.2,0) .. controls (1.2,0.29) and (1.5,0.29) .. (1.5,0);
\fill[black!75] (0,0) circle[radius=1.5pt];\fill[black!75] (0.3,0) circle[radius=1.5pt];\fill[black!75] (0.6,0) circle[radius=1.5pt];\fill[black!75] (0.9,0) circle[radius=1.5pt];\fill[black!75] (1.2,0) circle[radius=1.5pt];\fill[black!75] (1.5,0) circle[radius=1.5pt];
\draw[qgold,line width=1pt] (-0.15,1.25)--(0.15,1.55)--(0.45,1.25)--(0.75,1.55)--(1.05,1.25)--(1.35,1.55)--(1.65,1.25);
\draw[black!30,line width=0.4pt] (-0.15,1.25)--(1.65,1.25);
\node[font=\scriptsize] at (0.75,-0.38) {$N^3$};
\draw[qblue,line width=1pt] (2.9,0) .. controls (2.9,0.29) and (3.2,0.29) .. (3.2,0);
\draw[qblue,line width=1pt] (3.5,0) .. controls (3.5,0.66) and (4.4,0.66) .. (4.4,0);
\draw[qblue,line width=1pt] (3.8,0) .. controls (3.8,0.29) and (4.1,0.29) .. (4.1,0);
\fill[black!75] (2.9,0) circle[radius=1.5pt];\fill[black!75] (3.2,0) circle[radius=1.5pt];\fill[black!75] (3.5,0) circle[radius=1.5pt];\fill[black!75] (3.8,0) circle[radius=1.5pt];\fill[black!75] (4.1,0) circle[radius=1.5pt];\fill[black!75] (4.4,0) circle[radius=1.5pt];
\draw[qgold,line width=1pt] (2.75,1.25)--(3.05,1.55)--(3.35,1.25)--(3.65,1.55)--(3.95,1.85)--(4.25,1.55)--(4.55,1.25);
\draw[black!30,line width=0.4pt] (2.75,1.25)--(4.55,1.25);
\node[font=\scriptsize] at (3.65,-0.38) {$N(N^2-1)$};
\draw[qblue,line width=1pt] (5.8,0) .. controls (5.8,0.66) and (6.7,0.66) .. (6.7,0);
\draw[qblue,line width=1pt] (6.1,0) .. controls (6.1,0.29) and (6.4,0.29) .. (6.4,0);
\draw[qblue,line width=1pt] (7,0) .. controls (7,0.29) and (7.3,0.29) .. (7.3,0);
\fill[black!75] (5.8,0) circle[radius=1.5pt];\fill[black!75] (6.1,0) circle[radius=1.5pt];\fill[black!75] (6.4,0) circle[radius=1.5pt];\fill[black!75] (6.7,0) circle[radius=1.5pt];\fill[black!75] (7,0) circle[radius=1.5pt];\fill[black!75] (7.3,0) circle[radius=1.5pt];
\draw[qgold,line width=1pt] (5.65,1.25)--(5.95,1.55)--(6.25,1.85)--(6.55,1.55)--(6.85,1.25)--(7.15,1.55)--(7.45,1.25);
\draw[black!30,line width=0.4pt] (5.65,1.25)--(7.45,1.25);
\node[font=\scriptsize] at (6.55,-0.38) {$N(N^2-1)$};
\draw[qblue,line width=1pt] (8.7,0) .. controls (8.7,1.03) and (10.2,1.03) .. (10.2,0);
\draw[qblue,line width=1pt] (9,0) .. controls (9,0.29) and (9.3,0.29) .. (9.3,0);
\draw[qblue,line width=1pt] (9.6,0) .. controls (9.6,0.29) and (9.9,0.29) .. (9.9,0);
\fill[black!75] (8.7,0) circle[radius=1.5pt];\fill[black!75] (9,0) circle[radius=1.5pt];\fill[black!75] (9.3,0) circle[radius=1.5pt];\fill[black!75] (9.6,0) circle[radius=1.5pt];\fill[black!75] (9.9,0) circle[radius=1.5pt];\fill[black!75] (10.2,0) circle[radius=1.5pt];
\draw[qgold,line width=1pt] (8.55,1.25)--(8.85,1.55)--(9.15,1.85)--(9.45,1.55)--(9.75,1.85)--(10.05,1.55)--(10.35,1.25);
\draw[black!30,line width=0.4pt] (8.55,1.25)--(10.35,1.25);
\node[font=\scriptsize] at (9.45,-0.38) {$(N^2-1)^2/N$};
\draw[qblue,line width=1pt] (11.6,0) .. controls (11.6,1.03) and (13.1,1.03) .. (13.1,0);
\draw[qblue,line width=1pt] (11.9,0) .. controls (11.9,0.66) and (12.8,0.66) .. (12.8,0);
\draw[qblue,line width=1pt] (12.2,0) .. controls (12.2,0.29) and (12.5,0.29) .. (12.5,0);
\fill[black!75] (11.6,0) circle[radius=1.5pt];\fill[black!75] (11.9,0) circle[radius=1.5pt];\fill[black!75] (12.2,0) circle[radius=1.5pt];\fill[black!75] (12.5,0) circle[radius=1.5pt];\fill[black!75] (12.8,0) circle[radius=1.5pt];\fill[black!75] (13.1,0) circle[radius=1.5pt];
\draw[qgold,line width=1pt] (11.45,1.25)--(11.75,1.55)--(12.05,1.85)--(12.35,2.15)--(12.65,1.85)--(12.95,1.55)--(13.25,1.25);
\draw[black!30,line width=0.4pt] (11.45,1.25)--(13.25,1.25);
\node[font=\scriptsize] at (12.35,-0.38) {$N(N^2-2)$};
\end{tikzpicture}
\caption{The $5$ noncrossing pairings of $6$ points, in blue, their Dyck paths, in gold, and their contributions to the Gram determinant. An arch of depth $d$ corresponds to a down step from the height $d$, and contributes with $U_d(N)/U_{d-1}(N)$, with $U_1=N$, $U_2=N^2-1$, $U_3=N^3-2N$.}\label{fdy}
\end{figure}

The program gram.py checks the formulae in Proposition \ref{p81} and in Theorem \ref{tco}, including the assertion about the orthogonalization, for $n\leq4$. Observe that in the free case the contributions have a simple interpretation, in terms of the representation theory of $O_N^+$ and $Sp_N^+$. Indeed, it is known that the irreducible corepresentations of these quantum groups can be labeled $r_0,r_1,r_2,\ldots$, with their characters being the Chebycheff polynomials $U_h(\chi)$ of the main character, and with their dimensions being the numbers $U_h(N)$. See \cite{bez}. Thus, each arch contributes with a quotient of dimensions of consecutive irreducible corepresentations, according to its depth. In the classical case the analogous role is played by the zonal polynomials, with $c_\pi^1(N)$ being the value at the identity of the zonal polynomial of $\lambda(\pi)$. See \cite{cma,zju}.

Finally, in the unitary case the situation is similar. The pairings of $2n$ points which match the colors $\circ\bullet\circ\bullet\ldots$ correspond to the permutations of $n$ points, and by \cite{csn,zju} each such permutation contributes to the Gram determinant with the product of the numbers $N+\varepsilon(j-i)$, over the boxes $(i,j)$ of the shape of its Robinson-Schensted tableau, and this is checked as well by the program gram.py, for $n\leq4$. Observe that changing the parity amounts here in transposing the Young diagrams, and that the determinant is invariant under this operation, in agreement with the fact that the group $U_N$ comes from categorical families of both parities, as explained at the end of section 3.

\section{Characters, amenability and growth}

We discuss now the characters. Given $t\in(0,1]$, we consider the truncated characters, in the sense of \cite{bsp}, constructed as follows, with $s$ being the integer part of $tN$ when $\varepsilon=1$, and twice the integer part of $tN/2$ when $\varepsilon=-1$, so that in the symplectic cases the sum is over full pairs of indices, and the variable $\chi_t$ is self-adjoint:
$$\chi_t=\sum_{i=1}^su_{ii}$$

At $t=1$ we obtain the main character $\chi=\chi_1$. Observe that at $\varepsilon=-1$ the truncation must be indeed done over full pairs of indices. For the sum $X$ of the first $s$ diagonal coordinates, with $s$ odd, the Weingarten formula of order 2 gives the following integrals, and so this sum is not self-adjoint:
$$\int XX^*=\frac{s}{N}\quad,\quad\int X^2=\frac{s-1}{N}$$

As for the main character, at $\varepsilon=-1$ this is self-adjoint, due to $u_{2a,2a}=u_{2a-1,2a-1}^*$. With these conventions, we have:

\begin{theorem}\label{t82}
For the super-easy quantum groups associated to the categories $P_2$ and $NC_2$, the truncated characters have the following properties:
\begin{enumerate}
\item The moments of the main character are the dimensions of the spaces $Fix(u^{\otimes k})$, which are the ranks of the Gram matrices from Proposition \ref{p81}.

\item The law of $\chi_t$ does not depend on the parameter $q$, for any $N$ and $t$.

\item With $N\to\infty$ the law of $\chi_t$ converges in moments to the Gaussian law of variance $t$ for the quantum groups $O_N,O_N',Sp_N,Sp_N'$, and to the semicircle law of variance $t$ for the quantum groups $O_N^+,Sp_N^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is a general fact, coming from the Peter-Weyl theory, see \cite{bez}.

(2) This follows from Theorems \ref{ttw} and \ref{tcl}, where the signs cancel when $i=j$, the quantum groups at $q=-1$ being twists of those at $q=1$.

(3) At $\varepsilon=1$ this is known from \cite{bsp}. At $\varepsilon=-1$ the proof is similar, by using the Weingarten formula from Theorem \ref{t53}. Indeed, the Gram matrix is of the form $N^n(1+O(N^{-1}))$, so its inverse is of the form $N^{-n}(1+O(N^{-1}))$, and we obtain:
$$\int\chi_t^{2n}=\sum_{\pi,\sigma}\sum_{i_1\ldots i_{2n}\leq s}\delta_\pi^{-1}(i)\delta_\sigma^{-1}(i)W_{2n,N}(\pi,\sigma)\simeq N^{-n}\sum_\pi\sum_{i_1\ldots i_{2n}\leq s}\delta_\pi^{-1}(i)^2$$

For a pairing $\pi$, the multi-indices $i$ with $\delta_\pi^{-1}(i)\neq0$ are those for which the indices joined by each string are the 2 elements of a pair. There are about $s^n$ such multi-indices, and so the moment of order $2n$ converges to $t^n$ times the number of pairings in the category. As for the odd moments, these vanish. But this gives the result.
\end{proof}

Summarizing, at the level of the laws of the characters, our 4 families of quantum groups behave in the same way as the orthogonal group, and its free version. In fact, more is true, in the classical case the convergence in (3) being very fast, because by (1) and by Proposition \ref{p81} the moments of the main character, up to the order $N$ for $Sp_N,Sp_N'$, and up to the order $2N$ for $O_N,O_N'$, coincide with those of the Gaussian law. This is in the spirit of the results of Diaconis and Shahshahani \cite{dsh}. See also \cite{bc2,cst}. As an illustration, here are the moments of the main character, in small orders, which are the numbers of pairings and of noncrossing pairings, the numbers on the first row being valid for $N\geq4$ in the orthogonal case, and for $N\geq8$ in the symplectic case:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|l|l|}
\hline
Quantum groups&Order 2&Order 4&Order 6&Order 8\\
\hline
$O_N,O_N',Sp_N,Sp_N'$&$1$&$3$&$15$&$105$\\
\hline
$O_N^+,Sp_N^+$&$1$&$2$&$5$&$14$\\
\hline
\end{tabular}
\end{center}

The law of the main character is related to several analytic properties of the discrete dual of $G$. Let us recall that for a closed subgroup $G\subset U_N^+$, the Kesten criterion from \cite{bez} states that the discrete dual of $G$ is amenable precisely when the number $N$ belongs to the support of the law of $Re(\chi)$. Also, following \cite{bve}, the growth of the discrete dual of $G$ is defined in terms of the numbers $b_k=\sum_r\dim(r)^2$, with the sum being over the irreducible corepresentations $r$ which appear in the tensor products of at most $k$ copies of $u,\bar{u}$. Both these notions are compatible with the twisting, and we have the following result:

\begin{theorem}\label{tam}
Let $G=G_D^{1,\varepsilon}$ and $G'=G_D^{-1,\varepsilon}$ be the super-easy quantum groups associated to a category of partitions $D\subset P^{-1,\varepsilon}$.
\begin{enumerate}
\item The main characters of $G,G'$ have the same law, and the discrete duals of $G,G'$ are amenable at the same time.

\item The discrete duals of $G,G'$ have the same growth.

\item In particular the duals of $O_N',U_N',Sp_N'$ are amenable, and have polynomial growth, with the growth exponent for $Sp_N'$ being $N(N+1)/2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The first assertion is known from Theorem \ref{t53}, with the remark that in the unitary case, where the main character is not self-adjoint, what we have is an equality of laws with respect to the mixed moments of $\chi,\chi^*$, which are the dimensions of the spaces $Fix(u^{\otimes k})$, with $k$ being a colored integer. Thus the variable $Re(\chi)$ has the same law for $G$ and for $G'$, and the second assertion follows from the Kesten criterion.

(2) By Theorem \ref{t53} our quantum groups have the same fusion rules, with the corresponding corepresentations having the same dimensions, and with the fundamental corepresentations corresponding to each other. Thus, the numbers $b_k$ are the same.

(3) The duals of the classical groups being amenable, the amenability assertion follows from (1). Regarding the growth, it is known from \cite{bve} that the discrete dual of a connected simply connected compact Lie group has polynomial growth, with the exponent being the real dimension of the group, which is $N(N+1)/2$ for $Sp_N$, and the duals of $O_N,U_N$ have polynomial growth as well, the number $b_k$ being in the classical case the dimension of the space of polynomials of degree at most $k$ in the coordinates and their conjugates. Thus (2) gives the result.
\end{proof}

In contrast with this, the discrete duals of the free quantum groups $O_N^+,Sp_N^+$ with $N\geq3$ are not amenable, the semicircle law being supported on $[-2,2]$, and their growth is exponential, the dimensions $U_h(N)$ of the irreducible corepresentations being of exponential growth. Let us mention as well that finer approximation properties, such as the Haagerup property, are known to be invariant under monoidal equivalence, and so are shared by the quantum groups in each row of our table, and that these properties are known to hold for the duals of the free quantum groups $O_N^+,Sp_N^+$. See \cite{dfy}. Summarizing, the situation is as follows:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|l|}
\hline
Quantum groups&Main character&Discrete dual&Growth\\
\hline
$O_N,O_N',Sp_N,Sp_N'$&asymptotically Gaussian&amenable&polynomial\\
\hline
$O_N^+,Sp_N^+$ with $N\geq3$&semicircular&not amenable&exponential\\
\hline
\end{tabular}
\end{center}

The above results can be understood as well in terms of cocycles. As we will see in section 12, at the level of the Hopf algebras the passage from $G$ to $G'$ is the twisting of the multiplication by a 2-cocycle, with the comultiplication and the Haar functional being unchanged. Thus $G,G'$ are monoidally equivalent, and the invariants which can be read on the fusion rules and on the dimensions, such as the law of the main character, the amenability and the growth, do not see the parameter $q$. As for the invariants which involve the multiplication in a more direct way, these do see $q$. As a basic example, the standard coordinates of $Sp_N$ commute, while those of $Sp_N'$ commute or anticommute.

\section{Coordinates, orthogonal polynomials}

We discuss now the laws of the standard coordinates $u_{ij}$, whose computation requires the full Weingarten formula, and not only the knowledge of the fixed point spaces. We restrict the attention to the quantum groups associated to the categories $P_2$ and $NC_2$, and to the coordinate $u_{11}$. At $\varepsilon=1$ this coordinate is self-adjoint. At $\varepsilon=-1$ the relation $\bar{u}=J^{-1}uJ$ gives $u_{11}^*=u_{22}$, and so the moments of $u_{11}$ with respect to the Haar integration, involving both $u_{11}$ and its adjoint, are integrals of products of the coordinates $u_{11},u_{22}$. We have:

\begin{theorem}\label{tcd}
For the super-easy quantum groups associated to the categories $P_2$ and $NC_2$, the coordinate $u_{11}$ has the following properties:
\begin{enumerate}
\item Its law does not depend on the parameter $q$.

\item For $O_N,O_N'$ the odd moments vanish, and the even moments are given by
$$\int u_{11}^{2p}=\frac{(2p)!}{2^pp!}\cdot\frac{1}{N(N+2)\ldots(N+2p-2)}$$
so that $u_{11}$ follows the hyperspherical law, of density proportional to $(1-x^2)^{(N-3)/2}$, when $N\geq2$.

\item For $Sp_N,Sp_N'$ the variable $u_{11}$ is normal, and its moments are given by
$$\int u_{11}^p(u_{11}^*)^r=\delta_{pr}\frac{p!}{N(N+1)\ldots(N+p-1)}$$
so that $u_{11}$ follows the law of a coordinate of a uniformly distributed unit vector of $\mathbb C^N$.

\item With $N\to\infty$ the variable $\sqrt{N}u_{11}$ becomes real Gaussian for $O_N,O_N'$, semicircular for $O_N^+$, complex Gaussian for $Sp_N,Sp_N'$, and circular for $Sp_N^+$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Theorem \ref{t53} the integrals over the quantum group at $q=-1$ are those over the quantum group at $q=1$, multiplied by the signs $(-1)^{n(i)+n(j)}$. In our case the multi-indices $i,j$ coincide, and so these signs are trivial. In fact, $n(i)=0$ for the multi-indices that we use, all the indices being equal at $\varepsilon=1$, and belonging to the same pair at $\varepsilon=-1$.

(2) For the group $O_N$ the first row of the matrix is uniformly distributed on the real sphere, and this gives the result, the above moments being those of the hyperspherical law. For the quantum group $O_N'$ the result follows from this, and from (1).

(3) The group $Sp_N$ acts transitively on the unit sphere of $\mathbb C^N$, and so the first column of the matrix is uniformly distributed on this sphere. Thus the law of $u_{11}$ is invariant under the rotations of the complex plane, which gives the vanishing of the moments with $p\neq r$, and $|u_{11}|^2$ follows the law of density $(N-1)(1-x)^{N-2}$ on $[0,1]$, whose moments are those in the statement. For the quantum group $Sp_N'$ the coordinates $u_{11},u_{22}$ commute, by the relations in Theorem \ref{t54}, so $u_{11}$ is normal, and the formula of the moments follows from (1).

(4) In the classical and twisted cases this follows from (2,3), the above moments multiplied by $N^p$ converging to $(2p)!/(2^pp!)$ and to $p!$, which are the moments of the real and complex Gaussian laws. For the quantum group $O_N^+$ this is known from \cite{bco}. For the quantum group $Sp_N^+$, consider a product of $2n$ variables of type $u_{11},u_{22}$, and let $i$ be the corresponding multi-index. By using the Weingarten formula from Theorem \ref{t53}, and the fact that the Weingarten matrix is of the form $N^{-n}(1+O(N^{-1}))$, we obtain:
$$N^n\int u_{i_1i_1}\ldots u_{i_{2n}i_{2n}}=\sum_{\pi\in NC_2(2n)}\delta_\pi^{-1}(i)^2+O(N^{-1})$$

Since the diagonal entries of $J$ vanish, we have $\delta_\pi^{-1}(i)=\pm1$ when each string of $\pi$ joins an index $1$ to an index $2$, and $\delta_\pi^{-1}(i)=0$ otherwise. Thus the limiting moment is the number of noncrossing pairings which match the variables $u_{11}$ with the variables $u_{11}^*$, and this is the corresponding moment of a circular variable. See \cite{nsp,vdn}, and also \cite{bki}, where this circular limit was found, in a more general setting.
\end{proof}

As an illustration, here are the moments of order $2,4,6$ of the coordinate $u_{11}$, with the values in the free orthogonal case being those found in section 5:
\begin{center}
\renewcommand{\arraystretch}{1.6}
\begin{tabular}{|l|l|l|l|}
\hline
Quantum groups&$\int|u_{11}|^2$&$\int|u_{11}|^4$&$\int|u_{11}|^6$\\
\hline
$O_N,O_N'$&$\frac{1}{N}$&$\frac{3}{N(N+2)}$&$\frac{15}{N(N+2)(N+4)}$\\
\hline
$Sp_N,Sp_N'$&$\frac{1}{N}$&$\frac{2}{N(N+1)}$&$\frac{6}{N(N+1)(N+2)}$\\
\hline
$O_N^+$&$\frac{1}{N}$&$\frac{2}{N(N+1)}$&$\frac{5N-7}{N(N+1)(N^2-2)}$\\
\hline
\end{tabular}
\end{center}

The program coordinates.py checks the formulae in (2,3) by using the Weingarten formula, for small values of $N,p$, as well as the asymptotic behavior in (4), for a few words in $u_{11},u_{11}^*$. Thus, the parity $\varepsilon$ is visible at the level of the coordinates, which are real variables at $\varepsilon=1$, and complex variables at $\varepsilon=-1$. Here is a table summarizing the situation, with the limiting laws of the main character, and of the rescaled coordinates:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
Quantum groups&Main character&Coordinates\\
\hline
$O_N,O_N'$&Gaussian&real Gaussian\\
\hline
$Sp_N,Sp_N'$&Gaussian&complex Gaussian\\
\hline
$O_N^+$&semicircular&semicircular\\
\hline
$Sp_N^+$&semicircular&circular\\
\hline
\end{tabular}
\end{center}

The limiting laws of the coordinates are shown as well in Figure \ref{flw}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,rounded corners=3pt,fill=qblue!7] (0,1.9) rectangle (4.6,3.5);
\draw[qblue,rounded corners=3pt,fill=qblue!7] (5.2,1.9) rectangle (9.8,3.5);
\draw[qgold,rounded corners=3pt,fill=qgold!9] (0,0) rectangle (4.6,1.6);
\draw[qgold,rounded corners=3pt,fill=qgold!9] (5.2,0) rectangle (9.8,1.6);
\draw[black!40] (.3,2.25)--(2.1,2.25);
\draw[qblue,line width=1pt] plot[domain=-.9:.9,samples=31] ({1.2+\x},{2.25+.95*exp(-5*\x*\x)});
\node[font=\scriptsize] at (3.3,2.7) {real Gaussian};
\draw[black!40] (5.5,2.25)--(7.3,2.25);
\draw[qblue,line width=1pt] (5.75,2.25) arc[start angle=180,end angle=0,radius=.65];
\node[font=\scriptsize] at (8.5,2.7) {semicircular};
\fill[qgold!22] (1.2,.8) circle[radius=.68];\fill[qgold!45] (1.2,.8) circle[radius=.45];\fill[qgold!80] (1.2,.8) circle[radius=.22];
\node[font=\scriptsize] at (3.3,.8) {complex Gaussian};
\fill[qgold!45] (6.4,.8) circle[radius=.6];\draw[qgold,line width=1pt] (6.4,.8) circle[radius=.6];
\node[font=\scriptsize] at (8.5,.8) {circular};
\node[font=\scriptsize] at (2.3,3.75) {classical, twisted};\node[font=\scriptsize] at (7.5,3.75) {free};
\node[font=\scriptsize] at (-.75,2.7) {$\varepsilon=1$};\node[font=\scriptsize] at (-.75,.8) {$\varepsilon=-1$};
\end{tikzpicture}
\caption{The limiting laws of the rescaled coordinates $\sqrt{N}u_{11}$. At $\varepsilon=1$ these are real variables, Gaussian or semicircular, and at $\varepsilon=-1$ these are complex variables, Gaussian or circular, with the circular variable being drawn here as the uniform measure on the unit disk.}\label{flw}
\end{figure}

In the free case, at fixed $N$, the situation is more complicated. For the quantum group $O_N^+$ the law of $u_{11}$ was computed in \cite{bcz}, by using orthogonal polynomials, and is supported on the interval $[-2/\sqrt{N+2},2/\sqrt{N+2}]$. For the quantum group $Sp_N^+$ the mixed moments of $u_{11}$ are given by the Weingarten formula, but finding a simple description of the law of $u_{11}^*u_{11}$ is an open question, except at $N=2$, where $Sp_2^+=SU_2$, and $u_{11}$ is uniformly distributed on the unit disk.

Many of the above results can be formulated in terms of orthogonal polynomials. Let us recall that the monic orthogonal polynomials of a symmetric law satisfy a recurrence relation of type $xP_n=P_{n+1}+b_nP_{n-1}$, and that the numbers $b_n>0$ determine the moments. For the Gaussian law of variance 1 we have $b_n=n$, the polynomials being the Hermite ones, and for the semicircle law of variance 1 we have $b_n=1$, the polynomials being the Chebycheff ones, used in section 6. For the hyperspherical law in Theorem \ref{tcd}, the polynomials are the Gegenbauer ones, with the recurrence being given by the following formula, for $N\geq3$:
$$b_n=\frac{n(n+N-3)}{(2n+N-2)(2n+N-4)}$$

We have $Nb_n\to n$ with $N\to\infty$, in agreement with Theorem \ref{tcd}. As for the symplectic case, here the law of $|u_{11}|^2$ is a Jacobi law on $[0,1]$, which becomes with $N\to\infty$, after rescaling, the exponential law, whose orthogonal polynomials are the Laguerre ones. We will be back to orthogonal polynomials in section 11, in connection with reflection groups. Summarizing, the situation for the real laws is as follows:
\begin{center}
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{|l|l|l|}
\hline
Law&Polynomials&Coefficients $b_n$\\
\hline
Gaussian&Hermite&$n$\\
\hline
semicircle&Chebycheff&$1$\\
\hline
hyperspherical&Gegenbauer&$\frac{n(n+N-3)}{(2n+N-2)(2n+N-4)}$\\
\hline
\end{tabular}
\end{center}

Finally, let us discuss the invariance questions. The Weingarten formula for the easy quantum groups was used in \cite{bc1} in order to prove de Finetti theorems for 10 easy quantum groups, which characterize the sequences of random variables whose joint distribution is invariant under the action of the quantum group. These results unify the classical theorems of de Finetti and Freedman, the free de Finetti theorem of K\"ostler and Speicher \cite{ksp}, and the quantum rotatability theorem of Curran \cite{cur}. See also \cite{cu2,cu1,liu} for further results of this type, and \cite{dfe,jwa} for finite versions of such results. In the classical symplectic case there is nothing new, because a probability measure on $\mathbb C^N$ which is invariant under $Sp_N$ is invariant under $U_N$, both groups acting transitively on the spheres. However, in the twisted and free cases the question makes sense:

\begin{question}\label{qdf}
What are the sequences of noncommutative random variables whose joint distribution is invariant under the quantum groups $O_N'$, $Sp_N'$ and $Sp_N^+$, for any $N$?
\end{question}

In view of the above results, and of those in \cite{bc1,cur}, the answer for $Sp_N^+$ should involve the free circular families, with amalgamation. As for the twisted cases, here the Weingarten formula has signs, which are those of the anticommutation, and the answer should involve suitable twisted analogues of the Gaussian families.

\section{Rigidity results for the parity}

We discuss now the restrictions on the categories of partitions which were made in Definition \ref{d51}. In the even case, the restriction to the partitions having even blocks when $q=-1$ comes from Proposition \ref{pdi}, the twisting being possible only for the balanced quantum groups. In the odd case the restriction to the pairings is of a different nature, and cannot be avoided, even at the level of the general categorical families of maps:

\begin{theorem}\label{t61}
Let $(D,\dot{T},\varepsilon)$ be a categorical family of maps, with parity $\varepsilon=-1$. Then the category of partitions $D$ consists of pairings.
\end{theorem}

\begin{proof}
By Proposition \ref{p13} the scalar product of the vectors associated to 2 partitions $\pi,\sigma\in D(\emptyset,k)$ is $(-1)^{|\sigma|}(-N)^{|\pi\vee\sigma|}$. This number being real, by symmetry we must have $(-1)^{|\sigma|}=(-1)^{|\pi|}$. Thus, all the partitions in $D(\emptyset,k)$ have the same number of blocks, modulo 2. Consider now a partition $\pi\in D(\emptyset,k)$, having $r$ blocks, and let $\pi'\in D(\emptyset,\bar{k})$ be its mirror image, obtained by rotating $\pi^*$. For $m\leq|k|$, we can cap the last $m$ points of $\pi$ with the first $m$ points of $\pi'$, by using $m$ nested duality partitions, and then put back $m$ nested duality partitions in the middle. We obtain in this way a partition in $D(\emptyset,k\bar{k})$, exactly as $[\pi\pi']$, which has $2r$ blocks. Let us count the blocks of this new partition. With $p$ being the number of blocks of $\pi$ which contain some of the last $m$ points, but not only such points, and with $t$ being the number of blocks of $\pi$ contained in the set of the last $m$ points, the blocks of the first type get merged with their mirror images, and those of the second type disappear, so the total number of blocks is as follows:
$$2(r-p-t)+p+m=2r-p-2t+m$$

Thus $p+m$ must be even, for any $m$. Now let us increase $m$ by 1, by adding a new point. If this point is the first one of its block, or the last one, with the block having size at least 2, then $p$ changes by 1, and the parity of $p+m$ is preserved. In the remaining cases, where the point is alone in its block, or is neither the first nor the last point of its block, $p$ does not change, and the parity of $p+m$ changes. Thus these latter cases cannot occur, and so all the blocks of $\pi$ have size 2. Since any partition in $D$ can be rotated into a partition having no upper points, this gives the result.
\end{proof}

The above result shows that the odd parity is very rigid. In particular there is no odd analogue of the hyperoctahedral group, or of the symmetric group, in the framework of the categorical families of maps. We will be back to this question in section 10.

Summarizing, for the main categories of partitions, the quantum groups coming from the categorical families of maps constructed in this paper are as follows, according to the parity:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
Categories&$\varepsilon=1$&$\varepsilon=-1$\\
\hline
all partitions, noncrossing partitions&$S_N,S_N^+$&none\\
\hline
even blocks, noncrossing or not&$H_N,H_N^+$&none\\
\hline
pairings, noncrossing pairings&$O_N,O_N^+$&$Sp_N,Sp_N^+$\\
\hline
pairings matching the colors, noncrossing or not&$U_N,U_N^+$&$U_N,U_N^+$\\
\hline
\end{tabular}
\end{center}

Given a closed subgroup $G\subset U_N^+$ and a unitary $Q\in U_N$, we denote by $QGQ^*\subset U_N^+$ the quantum group having $QuQ^*$ as fundamental corepresentation, and we call it conjugate of $G$ by $Q$. This quantum group is of course isomorphic to $G$, but it is different from it as a subgroup of $U_N^+$, its Tannakian category consisting of the linear maps $Q^{\otimes l}T(Q^{\otimes k})^*$ with $T\in C(k,l)$, where $Q^\circ=Q$ and $Q^\bullet=\bar{Q}$.

A second rigidity result concerns the parity itself. We have seen at the end of section 3 that the unitary group $U_N$ comes from categorical families of both parities. In the case where the fundamental corepresentation is self-conjugate, this cannot happen:

\begin{theorem}\label{t62}
Let $G\subset U_N^+$ be the quantum group coming from a categorical family $(D,\dot{T},\varepsilon)$.
\begin{enumerate}
\item If $D$ contains the pairing of $2$ points having the same color, then $G$ is a quantum subgroup of a conjugate of $O_N^+$ when $\varepsilon=1$, and of a conjugate of $Sp_N^+$, with $N$ being even, when $\varepsilon=-1$.

\item If $u\sim\bar{u}$ is irreducible and $N\geq2$, then $D$ contains the pairing of $2$ points having the same color. Thus $(1)$ applies, and the parity $\varepsilon$ is uniquely determined by $G$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\omega=\sum_ie_i\otimes F(e_i)$ be the vector associated to the pairing of 2 points colored $\circ\circ$, and denote this pairing by $\cap$. By removing a loop, and by using the adjoint rule, with $b(\cap)=1$, we obtain $\varepsilon\omega^*\omega=\varepsilon N$, so $Tr(F^*F)=N$. Also, the partition obtained by concatenating vertically the partitions $[\,|\cap]$ and $[\cap^*|\,]$ is the identity, with no loops, so we obtain:
$$\varepsilon(\omega^*\otimes id)(id\otimes\omega)=id$$

By applying the map on the left to a vector $e_k$ we obtain $\varepsilon F\bar{F}(e_k)$, so we have $F\bar{F}=\varepsilon$. Thus, the positive matrix $FF^*$ and its inverse both have trace $N$. In terms of the eigenvalues $\lambda_i>0$ of this matrix we have $\sum_i(\lambda_i+\lambda_i^{-1})=2N$, and since each term is at least 2, we obtain $\lambda_i=1$ for any $i$. Thus $F$ is unitary, and so $F^t=\varepsilon F$. Now since $\omega\in Fix(u^{\otimes2})$ we have $u=F\bar{u}F^{-1}$, so $G\subset O_F^+$, where $O_F^+\subset U_N^+$ is the quantum group from \cite{vdw}, defined by the relation $u=F\bar{u}F^{-1}$. The conjugate of $O_F^+$ by $V\in U_N$ being the quantum group $O_{F'}^+$ with $F'=VFV^t$, we can conclude as follows. When $\varepsilon=1$ the matrix $F$ is unitary and symmetric, so it is of the form $VV^t$ with $V\in U_N$, and $O_F^+$ is a conjugate of $O_N^+$. When $\varepsilon=-1$ the matrix $F$ is unitary and antisymmetric, so $N$ is even, $F$ is of the form $VJV^t$ with $V\in U_N$, and $O_F^+$ is a conjugate of $Sp_N^+$.

(2) Since $Fix(u^{\otimes2})$ is 1-dimensional, the set $D(\emptyset,\circ\circ)$ is not empty, so it contains either the pairing, or the partition having 2 singletons. Assume that we are in this latter case. By rotating we obtain a partition $\pi\in D(\bullet,\circ)$ having 2 singletons, and so an intertwiner $M=\dot{T}_\pi$ between $\bar{u}$ and $u$. By the composition rule we have $MM^*M=N^2M$, and by Proposition \ref{p13} we have $Tr(MM^*)=\varepsilon N^2$. Thus $\varepsilon=1$, and $M$ has rank 1. But this is impossible, because $u,\bar{u}$ are irreducible, of dimension $N\geq2$. Thus $D$ contains the pairing, and by (1) we have $u=F\bar{u}F^{-1}$ with $F^t=\varepsilon F$. Since $u$ is irreducible the matrix $F$ is unique up to a scalar, and so $\varepsilon$ is uniquely determined by $G$.
\end{proof}

In other words, the parity is the real or quaternionic type of the fundamental corepresentation, with $\varepsilon=1$ when the fixed vector of $u\otimes u$ is symmetric, and with $\varepsilon=-1$ when this vector is antisymmetric. As an illustration, the above result applies to $Sp_N,Sp_N'$ and $Sp_N^+$, and shows that these quantum groups do not come from categorical families with $\varepsilon=1$. In particular, they cannot be described by using generalized Kronecker symbols satisfying the usual categorical rules, with the loop being worth $N$, and it is the odd parity which provides the correct formalism. This is the usual rule for the odd vectors of a super-space, where the dimension counts negatively, and where the crossings come with signs.

\section{Classical versions of the twists}

We discuss now the classical versions of the twists. In the usual easy case the classical version of an easy quantum group is easy, the corresponding category of partitions being obtained by adding the basic crossing. In our setting, at the level of the Tannakian categories, the passage to the classical version $G\to G\cap U_N$ corresponds to adding the usual flip $\Sigma$, and when $q=-1$ this map is not the one associated to the basic crossing, which is the twisted flip. Thus, the question is non-trivial. Let us begin with:

\begin{proposition}\label{p71}
The classical versions of the twisted groups are as follows:
\begin{enumerate}
\item The classical version of $O_N'$ is the hyperoctahedral group $H_N$, formed by the monomial matrices having $\pm1$ as nonzero entries.

\item The classical version of $Sp_N'$ is the group $SU_2\wr S_m$ with $N=2m$, formed by the matrices having exactly one nonzero block of size $2$ on each row and column of blocks, with these nonzero blocks belonging to $SU_2$.

\item For $N\geq4$ the dimensions of the spaces of fixed vectors of order $4$ of the groups $O_N,H_N$ are $3,4$, and those of the groups $Sp_N,SU_2\wr S_m$ are $3,5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) This is well-known, see \cite{ba1,bbc}, the idea being that in a commutative algebra 2 anticommuting elements have product 0. Thus, the matrices in the classical version of $O_N'$ have at most one nonzero entry on each row and column.

(2) As before, the relations in Theorem \ref{t54} (4) show that for a matrix in the classical version of $Sp_N'$ we have $u_{ia}u_{jb}=0$ when $i,j$ belong to the same pair, and $a,b$ belong to different pairs. Thus, on each row of blocks there is exactly one nonzero block, and the same holds for the columns. Now since our matrix belongs to $Sp_N$, the nonzero blocks belong to $Sp_2=SU_2$. Conversely, any such matrix satisfies the relations in Theorem \ref{t54} (4).

(3) For $O_N$ and $Sp_N$ the fixed vectors are those associated to the 3 pairings of 4 points, and for $H_N$ we have one more vector, associated to the partition having 1 block. Regarding now the group $SU_2\wr S_m$, this acts on the direct sum of $m$ copies of $\mathbb C^2$, and its fixed vectors of order 4 appear by summing over the permutations of the copies. There are 2 fixed vectors supported on the tensors involving a single copy, because $SU_2$ has 2 fixed vectors of order 4, and 3 fixed vectors supported on the tensors involving 2 different copies, each appearing twice, according to the 3 possible positions of the copies.
\end{proof}

The above counts can be checked with the program classical.py, which computes the dimensions of the fixed point spaces, at $N=4,6$. In particular, we see that the quantum group $Sp_N'$ with $N\geq4$ is not classical, because its classical version has 5 fixed vectors of order 4, instead of 3. In relation now with our formalism, the result is as follows:

\begin{theorem}\label{t72}
The classical version of a super-easy quantum group is not super-easy, in general. More precisely:
\begin{enumerate}
\item The classical version of $O_N'$, which is $H_N$, is easy.

\item The classical version of $Sp_N'$, which is $SU_2\wr S_m$, is not super-easy for $m\geq2$, and does not come from a categorical family of maps.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) This is well-known, the corresponding category of partitions being $P_{even}$. In terms of Tannakian categories, the point is that the twisted flip and the usual flip generate together the projection onto the span of the vectors $e_i\otimes e_i$, which corresponds to a partition having a block of size 4.

(2) Assume that our group comes from a categorical family $(D,\dot{T},\varepsilon)$. Since this group is a subgroup of $Sp_N$ we have $u\sim\bar{u}$, and since the space $Fix(u^{\otimes2})$ is 1-dimensional, this corepresentation is irreducible. Thus, by Theorem \ref{t62}, the set $D(\emptyset,\circ\circ)$ contains the pairing, and the corresponding vector is of the form $\sum_ie_i\otimes F(e_i)$, with $F^t=\varepsilon F$. But this vector must be proportional to $\omega$, and so $\varepsilon=-1$. By Theorem \ref{t61} the category $D$ consists then of pairings, so the dimension of $Fix(u^{\otimes4})$ is at most 3, which contradicts Proposition \ref{p71}.
\end{proof}

Summarizing, the 2 rows of our table behave differently with respect to the passage to the classical version. In the even case the intersection of $O_N$ and $O_N'$ is the hyperoctahedral group $H_N$, which is covered by the formalism, via blocks of size 4. In the odd case the intersection of $Sp_N$ and $Sp_N'$ is the group $SU_2\wr S_m$, which is the natural odd analogue of $H_N$, and which is not covered, because the blocks of size 4 are not allowed, by Theorem \ref{t61}. We will see however in the next section that this group can be investigated by using a suitable extension of our formalism, based on partitions with decorated blocks.

As an illustration, at $m=3$ a typical element of the group $SU_2\wr S_3\subset Sp_6$ is as follows, with $g_1,g_2,g_3\in SU_2$ being blocks of size 2, the other elements being obtained by permuting the blocks:
$$\begin{pmatrix}0&g_1&0\\g_2&0&0\\0&0&g_3\end{pmatrix}$$

The situation is summarized in Figure \ref{fin}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\node[draw=qblue,rounded corners=3pt,fill=qblue!9] (a) at (0,2.6) {$O_N^+$};
\node[draw=qblue,rounded corners=3pt,fill=qblue!9] (b) at (-1.5,1.3) {$O_N$};
\node[draw=qblue,rounded corners=3pt,fill=qblue!9] (c) at (1.5,1.3) {$O_N'$};
\node[draw=magenta,rounded corners=3pt,fill=magenta!8] (d) at (0,0) {$H_N$};
\draw[qblue!55,line width=.7pt] (a)--(b)--(d)--(c)--(a);
\node[font=\scriptsize] at (0,-.6) {easy, blocks of even size};
\node[draw=qgold,rounded corners=3pt,fill=qgold!12] (e) at (7,2.6) {$Sp_N^+$};
\node[draw=qgold,rounded corners=3pt,fill=qgold!12] (f) at (5.5,1.3) {$Sp_N$};
\node[draw=qgold,rounded corners=3pt,fill=qgold!12] (g) at (8.5,1.3) {$Sp_N'$};
\node[draw=black!60,rounded corners=3pt,fill=black!5] (h) at (7,0) {$SU_2\wr S_m$};
\draw[qgold!55,line width=.7pt] (e)--(f)--(h)--(g)--(e);
\node[font=\scriptsize] at (7,-.6) {not super-easy, decorated partitions};
\end{tikzpicture}
\caption{The classical versions of the twists, which are the intersections of the classical groups with their twists. At $\varepsilon=1$ we obtain the hyperoctahedral group, which is easy, and at $\varepsilon=-1$ we obtain the group $SU_2\wr S_m$, with $N=2m$, which is not covered by our formalism.}\label{fin}
\end{figure}

Let us mention as well a group-theoretic interpretation of the above classical versions. The group $H_N$ is the normalizer in $O_N$ of the diagonal group $\mathbb Z_2^N$, formed by the diagonal matrices with entries $\pm1$, which is the diagonal group used for the twisting, in section 2. Similarly, the group $SU_2\wr S_m$ is the normalizer in $Sp_N$ of the diagonal group $\mathbb Z_2^m$ used in section 4, formed by the diagonal matrices which are $\pm1$ on each pair. Indeed, an element of the normalizer must permute the eigenspaces of this diagonal group, which are the spans of the pairs, and so it must have exactly one nonzero block on each row and column of blocks. The same happens in the unitary case, where the classical version of $U_N'$ is the group of the unitary monomial matrices, which is the normalizer of $\mathbb Z_2^N$ in $U_N$. In fact, this is a general phenomenon, as follows:

\begin{theorem}\label{qno}
Let $G\subset U_N$ be a compact group which is balanced, with respect to a partition of the indices into classes, in the sense of section $2$, and let $K\subset G$ be the group formed by the diagonal matrices having $\pm1$ entries which are constant on the classes. Then the classical version of the twist $G'$ is the normalizer of $K$ in $G$.
\end{theorem}

\begin{proof}
Let $g\in U_N$ be a point of the classical version of $G'$. Since $G$ is classical, its Tannakian category contains the flip $\Sigma$, and so the Tannakian category of $G'$ contains the twisted flip $\Sigma'$, from Theorem \ref{tcl}. Thus the entries of $g$ satisfy $g_{ia}g_{jb}=\beta_{ij}\beta_{ab}g_{jb}g_{ia}$, and since these entries commute, we obtain $g_{ia}g_{jb}=0$ when exactly one of the pairs of indices $i,j$ and $a,b$ belongs to the same class. In terms of the decomposition of $g$ into blocks, according to the classes, this means that each row and each column of blocks contains at most one nonzero block. Thus $g$ permutes the spans of the classes, and since these spans are the joint eigenspaces of $K$, this means that $g$ belongs to the normalizer of $K$ in $U_N$.

Conversely, let $g\in U_N$ be in this normalizer, and let $\rho$ be the corresponding permutation of the classes. Given a multi-index $i$, we denote as before by $k_a(i)$ the number of its indices belonging to the class $a$. The matrix $g^{\otimes k}$, with the conventions $g^\circ=g$, $g^\bullet=\bar{g}$, maps each vector $e_{i_1}\otimes\ldots\otimes e_{i_k}$ into a combination of vectors whose indices have classes $\rho([i_1]),\ldots,\rho([i_k])$. Now observe that when applying $\rho$ to the classes, for any 2 classes $a<b$ whose order is reversed by $\rho$, the number of pairs of positions counted by $n(i)$ changes its parity by $k_a(i)k_b(i)$. Thus we have $E_kg^{\otimes k}E_k=g^{\otimes k}D_k$, where $D_k$ is the diagonal matrix multiplying each vector $e_{i_1}\otimes\ldots\otimes e_{i_k}$ by the following sign:
$$(-1)^{\sum_{a<b,\,\rho(a)>\rho(b)}k_a(i)k_b(i)}$$

Let now $T\in C(k,l)$ be an element of the Tannakian category of $G$. Since $T$ is balanced, and since the above sign depends only on the parities of the numbers $k_a(i)$, we have $D_lT=TD_k$. We conclude that the following equivalence holds:
$$(E_lTE_k)g^{\otimes k}=g^{\otimes l}(E_lTE_k)\iff Tg^{\otimes k}=g^{\otimes l}T$$

Thus $g$ belongs to $G'$ precisely when it belongs to $G$, and this gives the result.
\end{proof}

As an illustration, we recover in this way the computations in Proposition \ref{p71}. Observe also that when there is only one class we have $G'=G$, the group $K$ consists of the matrices $\pm1$, and its normalizer is $G$ itself.

\section{Decorated partitions, Poisson laws}

We discuss now the group $SU_2\wr S_m$, which by the results in the previous section is the odd analogue of the hyperoctahedral group $H_N$, and which is not covered by our formalism. Let us first recall what happens in the even case. It is known from \cite{bbc} that the main character of $H_N$ becomes with $N\to\infty$ a variable following the Bessel law, which is the law of a sum of $p$ independent variables taking the values $\pm1$ with equal probabilities, with $p$ being an independent Poisson variable, of parameter 1. This is a compound Poisson law, with all its cumulants of even order being equal to 1, and with the moments counting the partitions with even blocks, the first few of them being the numbers $1,4,31,379$. At the level of the fixed vectors, these are indexed by the partitions with even blocks, and in order 4 for instance we obtain the 4 vectors used in section 5, associated to the 3 pairings, and to the partition having 1 block. Our aim here is to show that a similar picture holds for the group $SU_2\wr S_m$, with a Weingarten formula being available for it, and to work out the analytic consequences. As explained in section 10, this group consists of the matrices in $Sp_N$, with $N=2m$, having exactly one nonzero block of size 2 on each row and column of blocks, with these blocks being elements of $SU_2$. In the odd case the partitions with even blocks must be replaced by more complicated objects, as follows:

\begin{definition}\label{d83}
A decorated partition of $k$ points is a pair $(\pi,\nu)$, with $\pi\in P_{even}(k)$ and with $\nu\in P_2(k)$ being such that each string of $\nu$ is contained in a block of $\pi$, and such that the restriction of $\nu$ to each block of $\pi$ is noncrossing. With $N=2m$, associated to such a pair is the vector
$$\xi_{\pi\nu}=(-1)^{c(\nu)}\sum_{i_1\ldots i_k}\delta_\pi([i_1],\ldots,[i_k])\prod_{\{x,y\}\in\nu}J_{i_yi_x}\,e_{i_1}\otimes\ldots\otimes e_{i_k}$$
where $[i]\in\{1,\ldots,m\}$ is the pair of an index $i$, the product is over the strings of $\nu$, with $x<y$, and $c(\nu)$ is the number of crossings of $\nu$.
\end{definition}

The 5 decorated partitions of 4 points are shown in Figure \ref{fde}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[qblue,line width=1pt] (0,0)--(0,0.45);
\draw[qblue,line width=1pt] (0.4,0)--(0.4,0.45);
\draw[qblue,line width=1pt] (0.8,0)--(0.8,0.45);
\draw[qblue,line width=1pt] (1.2,0)--(1.2,0.45);
\draw[qblue,line width=1pt] (0,0.45)--(1.2,0.45);
\draw[qgold,line width=1pt] (0,0) .. controls (0,-0.35) and (0.4,-0.35) .. (0.4,0);
\draw[qgold,line width=1pt] (0.8,0) .. controls (0.8,-0.35) and (1.2,-0.35) .. (1.2,0);
\fill[black!75] (0,0) circle[radius=1.5pt];\fill[black!75] (0.4,0) circle[radius=1.5pt];\fill[black!75] (0.8,0) circle[radius=1.5pt];\fill[black!75] (1.2,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (0.6,-1.15) {$1$};
\draw[qblue,line width=1pt] (2.9,0)--(2.9,0.45);
\draw[qblue,line width=1pt] (3.3,0)--(3.3,0.45);
\draw[qblue,line width=1pt] (3.7,0)--(3.7,0.45);
\draw[qblue,line width=1pt] (4.1,0)--(4.1,0.45);
\draw[qblue,line width=1pt] (2.9,0.45)--(4.1,0.45);
\draw[qgold,line width=1pt] (2.9,0) .. controls (2.9,-0.84) and (4.1,-0.84) .. (4.1,0);
\draw[qgold,line width=1pt] (3.3,0) .. controls (3.3,-0.35) and (3.7,-0.35) .. (3.7,0);
\fill[black!75] (2.9,0) circle[radius=1.5pt];\fill[black!75] (3.3,0) circle[radius=1.5pt];\fill[black!75] (3.7,0) circle[radius=1.5pt];\fill[black!75] (4.1,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (3.5,-1.15) {$2$};
\draw[qblue,line width=1pt] (5.8,0)--(5.8,0.45);
\draw[qblue,line width=1pt] (6.2,0)--(6.2,0.45);
\draw[qblue,line width=1pt] (5.8,0.45)--(6.2,0.45);
\draw[qblue,line width=1pt] (6.6,0)--(6.6,0.45);
\draw[qblue,line width=1pt] (7,0)--(7,0.45);
\draw[qblue,line width=1pt] (6.6,0.45)--(7,0.45);
\draw[qgold,line width=1pt] (5.8,0) .. controls (5.8,-0.35) and (6.2,-0.35) .. (6.2,0);
\draw[qgold,line width=1pt] (6.6,0) .. controls (6.6,-0.35) and (7,-0.35) .. (7,0);
\fill[black!75] (5.8,0) circle[radius=1.5pt];\fill[black!75] (6.2,0) circle[radius=1.5pt];\fill[black!75] (6.6,0) circle[radius=1.5pt];\fill[black!75] (7,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (6.4,-1.15) {$3$};
\draw[qblue,line width=1pt] (8.7,0)--(8.7,0.75);
\draw[qblue,line width=1pt] (9.9,0)--(9.9,0.75);
\draw[qblue,line width=1pt] (8.7,0.75)--(9.9,0.75);
\draw[qblue,line width=1pt] (9.1,0)--(9.1,0.45);
\draw[qblue,line width=1pt] (9.5,0)--(9.5,0.45);
\draw[qblue,line width=1pt] (9.1,0.45)--(9.5,0.45);
\draw[qgold,line width=1pt] (8.7,0) .. controls (8.7,-0.84) and (9.9,-0.84) .. (9.9,0);
\draw[qgold,line width=1pt] (9.1,0) .. controls (9.1,-0.35) and (9.5,-0.35) .. (9.5,0);
\fill[black!75] (8.7,0) circle[radius=1.5pt];\fill[black!75] (9.1,0) circle[radius=1.5pt];\fill[black!75] (9.5,0) circle[radius=1.5pt];\fill[black!75] (9.9,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (9.3,-1.15) {$4$};
\draw[qblue,line width=1pt] (11.6,0)--(11.6,0.75);
\draw[qblue,line width=1pt] (12.4,0)--(12.4,0.75);
\draw[qblue,line width=1pt] (11.6,0.75)--(12.4,0.75);
\draw[qblue,line width=1pt] (12,0)--(12,0.45);
\draw[qblue,line width=1pt] (12.8,0)--(12.8,0.45);
\draw[qblue,line width=1pt] (12,0.45)--(12.8,0.45);
\draw[qgold,line width=1pt] (11.6,0) .. controls (11.6,-0.6) and (12.4,-0.6) .. (12.4,0);
\draw[qgold,line width=1pt] (12,0) .. controls (12,-0.6) and (12.8,-0.6) .. (12.8,0);
\fill[black!75] (11.6,0) circle[radius=1.5pt];\fill[black!75] (12,0) circle[radius=1.5pt];\fill[black!75] (12.4,0) circle[radius=1.5pt];\fill[black!75] (12.8,0) circle[radius=1.5pt];
\node[font=\scriptsize] at (12.2,-1.15) {$5$};
\end{tikzpicture}
\caption{The $5$ decorated partitions of $4$ points, with the blocks of $\pi$ drawn above the points, in blue, and with the strings of $\nu$ drawn below the points, in gold. The first $2$ of them have $1$ block, and the last $3$ of them are the pairings, decorated by themselves.}\label{fde}
\end{figure}

In other words, $\xi_{\pi\nu}$ is obtained from the symplectic vector $\xi_\nu$ by keeping only the terms where the indices on each block of $\pi$ belong to the same pair. Observe that when the blocks of $\pi$ are the strings of $\nu$ we obtain the vector $\xi_\nu$ itself. The number of decorated partitions of $k$ points is given by the following formula, with the product being over the blocks of $\pi$, and with $C_j$ being the Catalan numbers:
$$M_k=\sum_{\pi\in P_{even}(k)}\prod_{b\in\pi}C_{|b|/2}$$

With these conventions, our result regarding the group $SU_2\wr S_m$ is as follows:

\begin{theorem}\label{t84}
The group $SU_2\wr S_m\subset U_N$, with $N=2m$, has the following properties:
\begin{enumerate}
\item The space $Fix(u^{\otimes k})$ is spanned by the vectors $\xi_{\pi\nu}$ associated to the decorated partitions of $k$ points, and its dimension is the number of decorated partitions $(\pi,\nu)$ with $\pi$ having at most $m$ blocks. In particular, for $m\geq k/2$ these vectors form a basis.

\item We have $<\xi_{\pi\nu},\xi_{\pi'\nu'}>=(-1)^{k/2}m^{|\pi\vee\pi'|}(-2)^{|\nu\vee\nu'|}$, and the Haar integration is given by the Weingarten formula, with respect to this Gram matrix.

\item The main character has the law of a sum of $p$ independent semicircular variables, of variance $1$, with $p$ being the number of fixed points of an independent uniform random permutation of $m$ points.

\item With $m\to\infty$ the law of the main character converges to a compound Poisson law, with the jumps following the semicircle law, whose classical cumulants of even order are the Catalan numbers, and whose moments of even order are the numbers $M_k$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Given a partition $\rho$ of the $k$ points, let $V_\rho$ be the span of the tensors $e_{i_1}\otimes\ldots\otimes e_{i_k}$ for which the kernel of the pairs $[i_1],\ldots,[i_k]$ is exactly $\rho$, and let $Q_\rho$ be the projection onto this space. These spaces are invariant under our group, which permutes the pairs, and they are nonzero precisely when $\rho$ has at most $m$ blocks. By choosing the pairs, we see that the fixed vectors in $V_\rho$ correspond to the tensor products of fixed vectors of $SU_2$, of orders given by the sizes of the blocks of $\rho$. Now since the fixed vectors of order $2j$ of $SU_2$ have as basis the vectors associated to the noncrossing pairings, whose number is $C_j$, we conclude that the fixed vectors in $V_\rho$ have as basis the vectors $Q_\rho\xi_{\rho\nu}$, with $(\rho,\nu)$ being decorated. This gives the dimension count. Regarding now the vectors $\xi_{\pi\nu}$, these are fixed by our group, because $\xi_\nu$ is fixed by $Sp_N$, and the projection onto the tensors whose pairs are constant on the blocks of $\pi$ commutes with the action of the group. This projection being the sum of the projections $Q_\rho$ with $\rho\geq\pi$, we have:
$$\xi_{\pi\nu}=Q_\pi\xi_{\pi\nu}+\sum_{\rho>\pi}Q_\rho\xi_{\pi\nu}$$

Since the terms in the sum on the right are fixed vectors in the spaces $V_\rho$, we obtain by recurrence, starting from the partition having 1 block, that the vectors $Q_\rho\xi_{\rho\nu}$ belong to the span of the vectors $\xi_{\pi\nu}$. Thus, these latter vectors span the fixed point space.

(2) The scalar product in the statement is a sum over the multi-indices whose pairs are constant on the blocks of $\rho=\pi\vee\pi'$. By choosing the pair of each block, we obtain a product over the blocks $B$ of $\rho$ of contributions of type $m<\omega,\omega'>$, with $\omega,\omega'$ being the vectors associated to the restrictions of $\nu,\nu'$ to $B$, without signs, at $N=2$. By Theorem \ref{t42} these scalar products are the numbers $(-1)^{|B|/2}(-2)^l$, with $l$ being the number of loops inside $B$, multiplied by the sign coming from the crossings of the restrictions of $\nu,\nu'$ to $B$. Thus, we obtain the formula in the statement, up to a sign, which is $(-1)^d$, with $d$ being the number of crossings between the strings of $\nu$ lying in different blocks of $\rho$, plus the similar number for $\nu'$. But, as in the proof of Theorem \ref{t52}, the number of such crossings for $\nu$ has the same parity as the sum of the numbers $n(B,B')$, over the pairs of distinct blocks of $\rho$, and the same holds for $\nu'$. Thus $d$ is even, as desired. The assertion about the Weingarten formula follows as in Theorem \ref{t14}, from (1).

(3) An element $g$ of our group consists of a permutation $\tau\in S_m$, and of matrices $g_1,\ldots,g_m\in SU_2$, with the matrix $g_a$ sitting, as a block of size 2, at the position $(\tau(a),a)$. Thus, only the blocks with $\tau(a)=a$ contribute to the trace, which is given by:
$$Tr(g)=\sum_{\tau(a)=a}Tr(g_a)$$

With respect to the Haar measure, which is the product of the uniform measure on $S_m$ and of the Haar measures of the $m$ copies of $SU_2$, the permutation $\tau$ and the traces $Tr(g_a)$ are independent, and each such trace follows the semicircle law of variance 1, the moments being the Catalan numbers.

(4) The number of fixed points of a uniform random permutation becomes with $m\to\infty$ a Poisson variable of parameter 1, and we obtain a compound Poisson law, as in the statement. The classical cumulants of such a law are the moments of the law of the jumps, which are here the Catalan numbers, in even orders, and by the moment-cumulant formula the moment of order $k$ is $M_k$. As an example, at $k=4$ the 3 pairings contribute each with $C_1^2=1$, and the partition having 1 block contributes with $C_2=2$, so that $M_4=5$. This is in agreement with (1), which shows in addition that the moments of the main character are stationary, for $m\geq k/2$.
\end{proof}

Let us mention that the description of the intertwiners of the classical wreath products in terms of decorated partitions, and the compound Poisson limit for their characters, appear as well in \cite{tar}. Observe also that the Gram formula in (2) can be understood as follows. By identifying $\mathbb C^N=\mathbb C^m\otimes\mathbb C^2$, the vector $\xi_{\pi\nu}$ is the tensor product of the usual vector associated to $\pi$, in dimension $m$, and of the symplectic vector associated to $\nu$, in dimension 2, and so the scalar products are the products of the numbers $m^{|\pi\vee\pi'|}$ and $(-1)^{k/2}(-2)^{|\nu\vee\nu'|}$. The computation of the law of the main character is illustrated in Figure \ref{fpo}.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small]
\draw[black!35,line width=.4pt,step=.5] (0,0) grid (3,3);
\draw[qgold,line width=.8pt,fill=qgold!25] (0.0,2.5) rectangle (0.5,3.0);
\draw[qblue,line width=.8pt,fill=qblue!25] (0.5,1.5) rectangle (1.0,2.0);
\draw[qblue,line width=.8pt,fill=qblue!25] (1.0,2.0) rectangle (1.5,2.5);
\draw[qgold,line width=.8pt,fill=qgold!25] (1.5,1.0) rectangle (2.0,1.5);
\draw[qblue,line width=.8pt,fill=qblue!25] (2.0,0.0) rectangle (2.5,0.5);
\draw[qblue,line width=.8pt,fill=qblue!25] (2.5,0.5) rectangle (3.0,1.0);
\node at (5.6,1.5) {$Tr(g)=Tr(g_1)+Tr(g_4)$};
\end{tikzpicture}
\caption{An element of the group $SU_2\wr S_m$, with $m=6$. Each cell is a block of size $2$, with the colored cells being elements of $SU_2$. The trace is the sum of the traces of the diagonal blocks, in gold, which correspond to the fixed points of the permutation, and these traces are independent semicircular variables.}\label{fpo}
\end{figure}

As an illustration, here are the Gram and Weingarten matrices for $k=4$, with respect to the 5 decorated partitions from Figure \ref{fde}, with the Gram matrix being given by the formula in (2):
$$G=\begin{pmatrix}4m&-2m&4m&-2m&-2m\\-2m&4m&-2m&4m&-2m\\4m&-2m&4m^2&-2m&-2m\\-2m&4m&-2m&4m^2&-2m\\-2m&-2m&-2m&-2m&4m^2\end{pmatrix}$$
$$W=\frac{1}{12m(m-1)}\begin{pmatrix}4m+2&2m+1&-3&0&3\\2m+1&4m+2&0&-3&3\\-3&0&3&0&0\\0&-3&0&3&0\\3&3&0&0&3\end{pmatrix}$$

Observe the pole at $m=1$, where the group is $SU_2$, and where only the first 2 vectors are needed. As a verification, the integral of $|u_{11}|^4$ is obtained from $\delta=(1,-1,1,-1,0)$, and is $1/(3m)$, in agreement with the fact that the first row of the matrix is supported on a block chosen at random, where the integral is $1/3$, as for the group $SU_2$. The program matrices.py checks the above formulae.

The first few moments of the limiting law are $M_2=1$, $M_4=5$, $M_6=50$, $M_8=819$ and $M_{10}=19467$, with the number $5$ being the one found in section 10. The program wreath.py checks the above results, by constructing the vectors $\xi_{\pi\nu}$ for $k\leq6$ and $m\leq3$, and by computing the moments of the main character, in an exact way.

Here is a table summarizing the situation, with the limiting laws of the main characters being described by their classical cumulants of orders $2,4,6,8,\ldots$:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|}
\hline
Quantum groups&Limiting law&Cumulants\\
\hline
$O_N,O_N',Sp_N,Sp_N'$&Gaussian&$1,0,0,0,\ldots$\\
\hline
$H_N$&Bessel&$1,1,1,1,\ldots$\\
\hline
$SU_2\wr S_m$&compound Poisson, semicircular jumps&$1,2,5,14,\ldots$\\
\hline
\end{tabular}
\end{center}

In the free case the situation is similar, with the free cumulants in the place of the classical ones. For $O_N^+,Sp_N^+$ we obtain the semicircle law, for $H_N^+$ we obtain the free Bessel law from \cite{bb+,bbc}, and for the free wreath product of $SU_2$ by $S_m^+$ the general results in \cite{lta,twa} lead to a free compound Poisson law, whose free cumulants are the Catalan numbers.

Observe that the Gram matrix in Theorem \ref{t84} depends on 2 parameters, namely the number $m$, which is the value of the loops formed by the blocks, and the number $-2$, which is the value of the loops formed by the strings. This is reminiscent of the Fuss-Catalan algebras of Bisch and Jones \cite{bjo}, which have 2 parameters as well. The determinant of this matrix can be computed by using the method in \cite{gra}, as follows:

\begin{proposition}\label{p85}
The determinant of the Gram matrix of the vectors $\xi_{\pi\nu}$, with $(\pi,\nu)$ ranging over the decorated partitions of $k$ points, is given by
$$\prod_{\pi\in P_{even}(k)}\left[(m)_{|\pi|}^{d_\pi}\prod_{b\in\pi}\Delta_{|b|/2}^{d_\pi/C_{|b|/2}}\right]$$
where $(m)_r=m(m-1)\ldots(m-r+1)$, where $d_\pi$ is the product of the numbers $C_{|b|/2}$ over the blocks of $\pi$, and where $\Delta_j$ is the meander determinant from Proposition \ref{p81} $(3)$, for $2j$ points, at $N=2$.
\end{proposition}

\begin{proof}
We use the vectors $F_{\rho\nu}=Q_\rho\xi_{\rho\nu}$ from the proof of Theorem \ref{t84}. The passage from these vectors to the vectors $\xi_{\pi\nu}$ is block triangular, with respect to the order relation on the partitions, with the identity on the diagonal, and so it preserves the Gram determinant. On the other hand, the vectors $F_{\rho\nu}$ with different $\rho$ are orthogonal, and for a fixed $\rho$ their Gram matrix is the tensor product of the Gram matrices of $SU_2$ over the blocks of $\rho$, multiplied by the number of choices for the pairs, which is the falling factorial in the statement. By Proposition \ref{p81} the Gram determinants of $SU_2$ are meander determinants, and this gives the formula.
\end{proof}

Since we have $U_h(2)=h+1$, the numbers $\Delta_j$ are products of integers, the first values being $\Delta_1=2$, $\Delta_2=12$ and $\Delta_3=5184$. As an illustration, for $k=4$ the above determinant is $[4m(m-1)]^3\cdot12m^2$, with the 3 pairings contributing each with $4m(m-1)$, and with the partition having 1 block contributing with $12m^2$. In general, the determinant vanishes precisely when $m<k/2$, in agreement with Theorem \ref{t84}. The program wreath.py checks the above formula, for $k\leq6$.

As in section 6, the above formula can be refined, by assigning to each decorated partition its own factor. Given a decorated partition $(\pi,\nu)$, each string $A$ of $\nu$ is an arch of the noncrossing pairing obtained by restricting $\nu$ to a block of $\pi$, and we denote by $d(A)$ its depth, inside this block. The contribution of $(\pi,\nu)$ is then as follows:
$$c_{\pi\nu}(m)=(m)_{|\pi|}\prod_{A\in\nu}\frac{d(A)+1}{d(A)}$$

Indeed, by the proof of Proposition \ref{p85} the determinant is the product of the falling factorials, and of the Gram determinants of $SU_2$ over the blocks, and by Theorem \ref{tco}, at $N=2$, where $U_d(2)=d+1$, these latter determinants are the products of the above quotients. For $k=4$ the pairings contribute each with $4m(m-1)$, as said above, and the partition having 1 block contributes with $4m$ when decorated with $\{1,2\},\{3,4\}$, and with $3m$ when decorated with $\{1,4\},\{2,3\}$. The program wreath.py checks this factorization too, for $k\leq6$.

Regarding now the orthogonal polynomials, in the sense of section 8, for the limiting law in Theorem \ref{t84} the first coefficients of the recurrence, computed by the program wreath.py, are $b_1=1$, $b_2=4$, $b_3=25/4$ and $b_4=1151/100$, so that the first polynomials are $P_1=x$, $P_2=x^2-1$ and $P_3=x^3-5x$. This is to be compared with the numbers $1,2,3,4$ for the Gaussian law, and with the numbers $1,3,5,8$ for the Bessel law. We do not know if there is a simple formula for these coefficients. At fixed $m$, by Theorem \ref{t84} the moment of order $k$ of the main character is the sum of the numbers $\prod_bC_{|b|/2}$ over the partitions $\pi\in P_{even}(k)$ having at most $m$ blocks. Here are these moments, in small orders, with the first row consisting of the Catalan numbers, the group being $SU_2$, and with the last row being valid in the limit $m\to\infty$ too:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|l|l|l|}
\hline
Group&Order 2&Order 4&Order 6&Order 8\\
\hline
$SU_2$&$1$&$2$&$5$&$14$\\
\hline
$SU_2\wr S_2$&$1$&$5$&$35$&$294$\\
\hline
$SU_2\wr S_3$&$1$&$5$&$50$&$714$\\
\hline
$SU_2\wr S_m$ with $m\geq4$&$1$&$5$&$50$&$819$\\
\hline
\end{tabular}
\end{center}

The above results suggest that the present formalism has an extension, covering the odd analogues of the reflection groups, with categories having 2 parameters. On the algebraic side, such categories are known. The interpolating categories of Deligne for the symmetric groups \cite{del} were extended to the wreath products by Knop \cite{kno} and Mori \cite{mor}, with the morphisms being described by partitions whose blocks are decorated by morphisms of a given category. In our case this given category should be the Temperley-Lieb category, with the loop being worth $-2$. Observe that such categories are linear, and are not categories of diagrams, because the decorations which appear when composing can have crossings, which must be then removed, by using linear relations of the type found in section 3, for the 3 vectors of order 4. On the quantum group side, we have the following question:

\begin{question}\label{q86}
What are the quantum groups associated to the subcategories of the category of decorated partitions, other than the one formed by the noncrossing decorated partitions?
\end{question}

In the noncrossing case the answer is known, at least for $m\geq4$, where by the results in \cite{lta} the noncrossing decorated partitions describe the free wreath product of $SU_2$ by $S_m^+$. See also \cite{twa}.

There are several other questions left. A first one concerns the other categories of pairings, and notably the half-liberations, where the twisting is known to be more subtle, see \cite{ba1,bdu}. A second one concerns the mixed case, where both parities are present, as for the orthosymplectic supergroups. Here the indices should be colored by their parity, and the loop should be worth the superdimension, but the positivity requirements suggest that the corresponding compact quantum groups are products.

\section{Gradings, bicharacters and twisting}

We discuss here the algebraic framework which is behind the constructions in sections 1-4, and which was not needed for our analytic results. There are 2 ingredients, namely the fiber functors on the categories of partitions, which generalize the categorical families of maps from section 1, and the twisting by bicharacters, which generalizes the twisting by signs from section 2.

Regarding the first ingredient, a categorical family in the sense of Definition \ref{d11} is a unitary fiber functor on the category of partitions $D$, with the loop being worth $\varepsilon N$, in the sense of Freslon \cite{fre}, see also \cite{fwe}, and the associated quantum group is a generalized partition quantum group, in the sense there. To be more precise, in the odd case the involution on the partitions must be taken to be $\pi\to(-1)^{b(\pi)}\pi^*$, the sign being needed in order to have a Hilbert space adjoint. The theory in \cite{fre} allows other values of the loop, and deals with the abstract properties of such functors, and of the associated quantum groups. In the present paper we have only used the loops $\pm N$, with explicit functors.

Regarding the second ingredient, the construction in section 2 is the simplest case of the twisting by a bicharacter of a diagonal group dual, which is well-known, and which appears in Tannakian form in \cite{gro}. Let us explain this, in the general case, with colors. Let us start with:

\begin{definition}\label{d21}
A grading of $\mathbb C^N$ by an abelian group $\Gamma$ is a map $i\to|i|$ from $\{1,\ldots,N\}$ to $\Gamma$. Given a colored integer $k$ and a multi-index $i=(i_1\ldots i_k)$, we set
$$|i|_k=\sum_r\varepsilon_r|i_r|$$
with $\varepsilon_r=1$ when the $r$-th symbol of $k$ is $\circ$, and $\varepsilon_r=-1$ otherwise. A linear map $T:(\mathbb C^N)^{\otimes k}\to(\mathbb C^N)^{\otimes l}$ is called graded when its matrix entries satisfy $T_{ji}=0$ unless $|j|_l=|i|_k$, and a Tannakian category is called graded when its elements are graded.
\end{definition}

In what follows we assume that the group $\Gamma$ is generated by the degrees $|1|,\ldots,|N|$ of the indices, which is not a restriction.

Here the group $\Gamma$ is written additively, and the minus signs for the symbols $\bullet$ come from the fact that these correspond to $\bar{u}$, which acts on the conjugate of $\mathbb C^N$. Observe that the vector $R$ is graded, with respect to any grading. In fact, we have:

\begin{proposition}\label{p22}
The Tannakian category of $G\subset U_N^+$ is graded, with respect to a given grading by $\Gamma$, precisely when for any character $\chi$ of $\Gamma$, the diagonal matrix
$$d_\chi=diag(\chi(|1|),\ldots,\chi(|N|))$$
belongs to $G$, in the sense that $u_{ij}\to\delta_{ij}\chi(|i|)$ defines a character of $C(G)$.
\end{proposition}

\begin{proof}
By Tannakian duality, a unitary matrix $g\in U_N$ belongs to $G$ precisely when we have $T\in Hom(g^{\otimes k},g^{\otimes l})$ for any $T\in C(k,l)$, with the conventions $g^\circ=g$, $g^\bullet=\bar{g}$. For $g=d_\chi$ the matrix $g^{\otimes k}$ is diagonal, with eigenvalues $\chi(|i|_k)$, so the intertwining condition reads $T_{ji}\chi(|i|_k)=\chi(|j|_l)T_{ji}$. Since the characters of $\Gamma$ separate its points, this condition holds for any $\chi$ precisely when $T$ is graded.
\end{proof}

In other words, the gradings of the Tannakian category of $G$ correspond to the abelian group duals $\widehat{\Gamma}\subset G$ which are diagonal, with respect to the standard basis of $\mathbb C^N$. Since any abelian subgroup of the classical version of $G$ can be diagonalized by a unitary, we obtain many gradings in this way, after a base change.

Let us construct now the twisting. Given a bicharacter $\sigma:\Gamma\times\Gamma\to\mathbb T$, which means a map which is a character in each variable, and a colored integer $k$, we denote by $E_k$ the diagonal unitary given by the following formula:
$$E_k(e_{i_1}\otimes\ldots\otimes e_{i_k})=\prod_{r<s}\sigma(\varepsilon_r|i_r|,\varepsilon_s|i_s|)\prod_{\varepsilon_r=-1}\sigma(|i_r|,|i_r|)\,e_{i_1}\otimes\ldots\otimes e_{i_k}$$

We denote by $E_k(i)$ the scalar on the right. Our main tool will be:

\begin{theorem}\label{t24}
Let $C$ be a graded Tannakian category, and $\sigma$ be a bicharacter of $\Gamma$.
\begin{enumerate}
\item The spaces $C^\sigma(k,l)=E_l^*C(k,l)E_k$ form a graded Tannakian category.

\item The maps $T\to E_l^*TE_k$ are compatible with the compositions, the tensor products and the adjoints, and they leave invariant the vector $R$.

\item If $C$ is generated by certain maps $T_1,\ldots,T_s$, then $C^\sigma$ is generated by their twists.
\end{enumerate}
\end{theorem}

\begin{proof}
The compatibility with the compositions and with the adjoints is clear, the matrices $E_k$ being unitary. Regarding the tensor products, let $T\in C(k,l)$ and $S\in C(k',l')$. Since $\sigma$ is a bicharacter, for any multi-indices $i,i'$ we have:
$$E_{kk'}(ii')=E_k(i)E_{k'}(i')\sigma(|i|_k,|i'|_{k'})$$

Now since $T,S$ are graded, on the nonzero entries of $T\otimes S$ the degrees of the upper and lower multi-indices coincide, so the last factor is the same for $E_{kk'}$ and for $E_{ll'}$, and it cancels. Thus $E_{ll'}^*(T\otimes S)E_{kk'}=E_l^*TE_k\otimes E_{l'}^*SE_{k'}$, as desired. Regarding now the vector $R$, with $k=\circ\bullet$ and $a=|i|$ we have $E_k(ii)=\sigma(a,-a)\sigma(a,a)=1$, and with $k=\bullet\circ$ we have $E_k(ii)=\sigma(-a,a)\sigma(a,a)=1$ too, so $R$ is invariant. This proves (2), and (1,3) follow from it, the twisted maps being graded, because the matrices $E_k$ are diagonal.
\end{proof}

By Tannakian duality, we can now formulate the following definition:

\begin{definition}\label{d25}
Given a closed subgroup $G\subset U_N^+$ whose Tannakian category $C$ is graded by $\Gamma$, and a bicharacter $\sigma$ of $\Gamma$, we denote by $G^\sigma\subset U_N^+$ the closed subgroup having $C^\sigma$ as Tannakian category, and we call it twist of $G$.
\end{definition}

At the level of the Hopf algebras, this is the twisting of the multiplication by the 2-cocycle induced by $\sigma$, via the quotient map $C(G)\to C^*(\Gamma)$ coming from Proposition \ref{p22}, in the sense of the general theory in \cite{asc,gna}, see also \cite{bny,gro} for more general twistings. We will not need this interpretation, and we will work with Definition \ref{d25} as it is. Here are the basic properties of the twisting operation:

\begin{proposition}\label{p26}
The twisting operation $G\to G^\sigma$ has the following properties:
\begin{enumerate}
\item We have $(G^\sigma)^\tau=G^{\sigma\tau}$, and in particular $(G^\sigma)^{\bar{\sigma}}=G$.

\item $G^\sigma$ contains the same diagonal subgroup $\widehat{\Gamma}$ as $G$ does.

\item $G,G^\sigma$ have the same fusion rules, with the corresponding corepresentations having the same dimensions.

\item The Haar integration over $G^\sigma$ is given by the following formula, for any colored integer $k$, with $e_1,\ldots,e_k$ being the corresponding exponents:
$$\int_{G^\sigma}u_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}=\overline{E_k(i)}\,E_k(j)\int_Gu_{i_1j_1}^{e_1}\ldots u_{i_kj_k}^{e_k}$$
\end{enumerate}
Moreover, $G^\sigma$ depends only on the commutation factor $\beta(a,b)=\sigma(a,b)\overline{\sigma(b,a)}$, up to a conjugation by a diagonal unitary.
\end{proposition}

\begin{proof}
(1) This is clear, the matrices $E_k$ being multiplicative in $\sigma$.

(2) This follows from Proposition \ref{p22}, the category $C^\sigma$ being graded.

(3) By Theorem \ref{t24} the maps $T\to E_l^*TE_k$ form an isomorphism between $C$ and $C^\sigma$, which is compatible with all the operations, and which preserves the traces. Thus the algebras $End(u^{\otimes k})$ for $G,G^\sigma$ are isomorphic, in a way which is compatible with the tensor products, and this gives the result.

(4) The matrix formed by the integrals on the left is the orthogonal projection onto the space $Fix(u^{\otimes k})$. Since the fixed point space for $G^\sigma$ is the image by $E_k^*$ of the fixed point space for $G$, the projections are related by $P^\sigma=E_k^*PE_k$, as claimed.

Regarding the last assertion, assume that $\sigma,\tau$ have the same commutation factor. Then $\sigma\bar{\tau}$ is a symmetric bicharacter, so it is of the form $\mu(a+b)\overline{\mu(a)\mu(b)}$, for a certain function $\mu:\Gamma\to\mathbb T$, and the corresponding matrices $E_k$ are, on the graded maps, implemented by the tensor powers of the diagonal unitary $D=diag(\mu(|i|))$, and its conjugate.
\end{proof}

Observe that in the formula (4) above, the phases cancel when $i=j$. Thus, the integrals of the products of diagonal coordinates $u_{ii}$ are the same for $G$ and for $G^\sigma$, and so not only the main character, but also the truncated characters, in the sense of \cite{bsp}, have the same laws for $G$ and for $G^\sigma$. Observe that when the bicharacter takes the values $\pm1$, as in section 2, the matrices $E_k$ are real, and the operation $T\to E_l^*TE_k$ is an involution. In general, the twisting by $\sigma$ is undone by the twisting by the conjugate bicharacter $\bar{\sigma}$, as shown by the formula $(G^\sigma)^{\bar{\sigma}}=G$ from Proposition \ref{p26}.

In relation now with our categorical families of maps, the above constructions, namely the conjugation by a unitary matrix, and the twisting by a bicharacter, can be both performed at the level of the maps. The result, which generalizes Theorem \ref{ttw} (4), is as follows:

\begin{theorem}\label{t27}
Let $G\subset U_N^+$ be the quantum group coming from a categorical family $(D,\dot{T},\varepsilon)$.
\begin{enumerate}
\item For any $Q\in U_N$, the maps $\dot{T}_\pi^Q=Q^{\otimes l}\dot{T}_\pi(Q^{\otimes k})^*$ form a categorical family, with the same parity, and the corresponding quantum group is $QGQ^*$.

\item If the maps $\dot{T}_\pi$ are graded, with respect to a grading of $\mathbb C^N$ by an abelian group $\Gamma$, then for any bicharacter $\sigma$ of $\Gamma$ the maps $\dot{T}_\pi^\sigma=E_l^*\dot{T}_\pi E_k$ form a categorical family, with the same parity, and the corresponding quantum group is $G^\sigma$.
\end{enumerate}
\end{theorem}

\begin{proof}
The assertion (1) is clear, the conjugation by the unitaries $Q^{\otimes k}$ being compatible with the compositions, the tensor products and the adjoints, and leaving invariant the vector $R$. The assertion (2) follows from Theorem \ref{t24}, for the same reasons.
\end{proof}

As a first illustration, when the group $\Gamma$ is trivial, or when $\sigma$ is symmetric, the twisting is trivial, up to a conjugation. Observe also that the matrices $E_k$ twist the standard flip map $\Sigma(e_i\otimes e_j)=e_j\otimes e_i$ into the following map, which is our basic object:
$$\Sigma^\sigma(e_i\otimes e_j)=\beta(|i|,|j|)\,e_j\otimes e_i$$

Thus, when $G$ is a classical group, the twist $G^\sigma$ is the quantum subgroup of $U_N^+$ obtained by replacing the commutation relations between the coordinates $u_{ij}$ by the twisted commutation relations coming from $\Sigma^\sigma\in End(u^{\otimes2})$, along with the similar relations involving the adjoints, the other relations defining $G$ being twisted as well.

In the case of the group $\Gamma=\mathbb Z_2^M$, with standard generators $g_1,\ldots,g_M$, with the grading being given by $|i|=g_{[i]}$, and with the bicharacter being given by $\sigma(g_a,g_b)=-1$ for $a<b$, and $\sigma(g_a,g_b)=1$ otherwise, we have $E_k(i)=(-1)^{n(i)}$, the graded maps are the balanced ones, and we recover the constructions from section 2. Observe that, the group $\Gamma$ being of exponent 2, and the numbers $\sigma(g_a,g_a)$ being trivial, the colors play no role here. The other bicharacters of $\mathbb Z_2^N$ produce in the same way twists of $O_N,U_N$ associated to the graphs with $N$ vertices, with the anticommutation rules being dictated by the edges, in the spirit of \cite{gro}. See also \cite{swe}, for another construction of quantum groups associated to graphs, involving freeness.

Summarizing, the correspondence between the constructions in section 2, and the general ones, is as follows:
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{|l|l|}
\hline
Section 2&General case\\
\hline
classes of indices&grading by an abelian group\\
\hline
signs $(-1)^{n(i)}$&phases coming from a bicharacter\\
\hline
balanced maps&graded maps\\
\hline
diagonal matrices with $\pm1$ entries&diagonal group dual\\
\hline
signs $\beta_{ab}=\pm1$&commutation factor\\
\hline
twist $G'$&twist $G^\sigma$\\
\hline
\end{tabular}
\end{center}

More generally, the above twisting method applies to many other situations, with other gradings and bicharacters. As an example, the quantum symmetry groups of the finite quantum spaces from \cite{wa2} taken with respect to their canonical traces, are known to be twists of quantum permutation groups, see \cite{bbu,beh}, and one can show that the quantum reflection groups from \cite{bs1}, which appear as quantum isometry groups of duals of free products of cyclic groups \cite{qis}, are twists of hyperoctahedral quantum groups too, in the abstract sense of the 2-cocycles. Such examples are no longer described by Kronecker symbols with values in $\{-1,0,1\}$, and fit into the general framework of \cite{fre}. It would be interesting to compare as well the present formalism with the linear categories of partitions from \cite{gwe,maa}, which also produce twists, and with the classification results for the easy quantum groups from \cite{rwe}.

\end{document}